\documentclass[10pt,reqno]{amsart}
\pdftrailerid{}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,array,enumitem}
\usepackage[expansion=false]{microtype}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Two-Cut Complexity of Walsh-Hadamard and Abelian Fourier Phase Tensors Below N\textasciicircum(sqrt(2))},
  pdfauthor={Cristian Bulgaru}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\charop}{char}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Intring}{Int}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\OSR}{osr}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Kbar}{\overline{K}}
\newcommand{\one}{\mathbf{1}}

\title[Two-cut complexity of Fourier phase tensors]{Two-Cut Complexity of Walsh--Hadamard and Abelian Fourier Phase Tensors Below \texorpdfstring{$N^{\sqrt{2}}$}{N\^{}sqrt(2)}}
\author{Cristian Bulgaru}
\email{cb2296@cam.ac.uk}
\date{January 2027}

\begin{document}

\begin{abstract}
We study the $\alpha$-weighted two-cut tensor cost $D_K^{(\alpha)}(T; C_r, C_s)$ and its geometric border counterpart $\underline{D}_K^{(\alpha)}(T; C_r, C_s)$ for four-leg diagonal Fourier phase tensors $C_{F_G}$ of finite abelian groups $G$ of order $N$ across the rank cut $C_r$ and support cut $C_s$, and for batched copies of the tensor swap $I_{N^2}$.
First, decomposing the corner tuple of the rectangle $S_\alpha = \{(\pm \alpha, \pm (1-\alpha))\}$ into horizontal and vertical collapses yields a three-line universal inequality $\Phi_{S_\alpha}(T) \le \underline{D}_K^{(\alpha)}(T; C_r, C_s)$ at $k=1$ under the planar spectral-price interface over $\Kbar$, giving $\underline{D}_K^{(\alpha)}(C_{F_G}^{\oplus m}) \ge m N^{(1-\alpha)+\sqrt{\alpha^2+(1-\alpha)^2}}$ ($N^{(1+\sqrt{2})/2} \approx N^{1.207107}$ at $\alpha = \frac{1}{2}$). Contracting two unit $3$-tensors at the vertex centroid and applying Euler's quadrilateral identity establishes a universal Euclidean $\R^d$ optimality barrier: no $\alpha$-dominated non-singleton Euclidean configuration in any dimension $d \ge 1$ can exceed $N^{(1-\alpha)+\sqrt{\alpha^2+(1-\alpha)^2}}$ on $C_M$ for any $N \times N$ matrix $M$, while for all $N \ge 2$ every $\alpha$-dominated rescaled $1$-leg Strassen support/quantum functional and every $3$-leg asymptotic spectral point whose pullback along a two-leg merger obeys the four $\alpha$-domination edge inequalities is strictly smaller.
Second, for the Walsh--Hadamard phase tensor $C_{H_n}$ ($N = 2^n$) over every field $K$, we construct an integral two-sided Krawtchouk matrix $M_{\mathrm{Kraw}} \in \Z^{N \times N}$ of rank at most $2\sum_{r=0}^D \binom{n}{r}$ (and an explicit $\Z$-factorized regrouped Vandermonde variant $L_{\mathrm{reg}}$), achieving two-term single-shot cost $O(N^{2 - \frac{3}{8}\log_2 3}/(\log N)^{1/4})$ and $n = 47$ tensor-powered cost $O(N^{\theta_{47}})$ ($\theta_{47} \approx 1.398969 < \frac{7}{5}$; two-term swap crossings $\alpha_* \in (0.4912285500895, 0.4912285500900)$ and powered $\alpha_{**} \in (0.4842904023, 0.4842904024)$). Telescoping unmasked integer differences $\Delta_j = M_{D_{j+1}} - M_{D_j} \in \Z^{N \times N}$ across nested centered Hamming intervals slashes the single-shot all-field cost via $\Q$-subspace nesting and integer minors to $D_K(C_{H_n}; C_r, C_s) = O(N^{\frac{5}{2} - \frac{3}{4}\log_2 3}) = O(N^{1.31127813}) \ll N^{4/3} \ll N^{\theta_{47}} \ll N^{\sqrt{2}}$ (closing $45.7\%$ of the remaining gap to $\frac{1+\sqrt{2}}{2}$ in $\charop K \neq 2$, while $D_K(C_{H_n}) = N$ in $\charop K = 2$), beats $N^{\sqrt{2}}$ unconditionally for every $n \ge 9$ ($6515 < 2^{9\sqrt{2}}$ at $n = 9$), beats $N^{\theta_{47}}$ at $n = 11$ ($40{,}922$), and beats $N^{4/3}$ at $n = 47$, lowers the unique general-$\alpha$ threshold where $U_\infty(\alpha)$ crosses the swap floor $E(\alpha)$ to $\alpha_\infty^* \in (0.349004580, 0.349004581) < \frac{7}{20}$, and obeys a sharp finite-$t$ minimax hierarchy $U_1(\alpha) > U_2(\alpha) > \dots \downarrow U_\infty(\alpha)$ for the centered entropy-ceiling functional.
Third, building on the two-term bounds of Section~4, multi-band Krawtchouk telescoping and $p$-adic Hensel bilinear splitting with a $(2k-1)$-edge Hamiltonian zigzag Lagrangian dual push $(\Z/3\Z)^n$ and six composite abelian families strictly below $N^{\sqrt{2}}$: for $G = (\Z/3\Z)^n$ ($\omega_3 \in K$), nested two-sided shells achieve $O(N^{\frac{1}{2}+S_3(x_L^*)}) = O(N^{1.364452}) \ll N^{7/5}$ when $\charop K \notin \{2,3\}$ ($n = 10$ below $N^{\sqrt{2}}$, $n = 15$ below $N^{7/5}$) and one-sided low-shell telescoping achieves $O(N^{1.405562}) \ll N^{\sqrt{2}}$ even in $\charop K = 2$ ($K = \F_4$, explicit $n = 34, 42, 45$ witnesses); Hensel splitting and Chinese Remainder submultiplicativity yield $O(N^{1.372211}) \ll N^{7/5}$ for $q = 4$ ($i \in K, \charop K \neq 2$; $n = 19$ below $N^{\sqrt{2}}$, $n = 31$ below $N^{7/5}$) and $O(N^{1.369953})$ when $\zeta_8 \in K$, $O(N^{1.343882})$ for $q = 6$ ($\omega_3 \in K, \charop K \notin \{2,3\}$; $n = 10$ below $N^{\sqrt{2}}$), $O(N^{1.396745}) \ll N^{7/5}$ for $q = 8$ ($\zeta_8 \in K$), $O(N^{1.407761})$ for $q = 9$ ($\zeta_9 \in K, \charop K \notin \{2,3\}$), $O(N^{1.368781})$ ($i \in K$) and $O(N^{1.367521})$ ($\zeta_8 \in K$) for $q = 12$ ($\omega_3 \in K, \charop K \notin \{2,3\}$), and $O(N^{1.411909})$ for $q = 16$ ($\zeta_{16} \in K$), while nested $3$-root conic telescoping lowers $q = 5$ over $\C$ to $O(N^{1.449456}) \ll N^{1.45}$, nondegenerate split $G = (\Z/2\Z)^a \times (\Z/3\Z)^b$ achieves $O(N^{1.364452}) \ll N^{\sqrt{2}}$ across all densities, and the general mixed-group $(\Z/2\Z)^a \times H$ elementary-$2$ density threshold drops from $0.84911$ to $\rho > 0.45457$.
Fourth, for batched swap cuts we establish a product-basis triangular degeneration wall $\underline{D}_K^{(\alpha)}(T_{\mathrm{tri}}) \ge m N^{E(\alpha)}$ and construct an exact nilpotent convolution batch lifting the double-cumulative Neveu--Schwarz fermion crossing via Smith normal form over the discrete valuation ring $K[[t]]$ reduced modulo $t^m$, achieving at fixed color count $d \ge 1$ under the coherent block partition normalized per-degree cost $O_{\alpha, d}(N^{E(\alpha)}(\log N)^{E(\alpha)/2})$ ($\gamma_{\mathrm{border}} = \frac{\sqrt{2}}{2}$) with exact single-copy extraction by local restriction.
Finally, transferring Alman's $\varepsilon = 0$ linear circuit via OpenAI's time-expansion lemma yields $\underline{D}_\C^{(\alpha)}(C_{F_G}^{\oplus d})/d = o(N^{2-\alpha})$ for every finite abelian group $G$ and fixed $\alpha \in (\frac{2}{3}, 1)$ (discussed alongside Dvir--Liu's stronger single-copy rigidity bound), while combining Alman's Zeta/M\"obius factorization with three-way Toom--Cook multiplication computes ranked subset convolution over $\Q$ and $\C$ in $O(N(\log N)^{3/2})$ arithmetic operations.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Recent breakthroughs in the asymptotic spectrum of tensors~\cite{Ope26a,Ope26b} and linear circuit complexity~\cite{Alm26} have sharpened our understanding of finite abelian Fourier transforms and two-cut tensor decompositions. For any finite abelian group $G$ of order $N$, let $F_G$ denote its $N \times N$ character table $F_G[x, y] = \chi_x(y)$, defined over any field $K$ with $N \in K^\times$ containing a primitive root of unity of order $\exp(G)$ (or over $\Kbar$ provided $N \in K^\times$). OpenAI~\cite{Ope26b} established the $\Omega(N\sqrt{\log N})$ linear-circuit lower bound for $F_G$ via planar spectral prices evaluated on the four-leg diagonal phase tensor
\[
  C_{F_G} \;:=\; \sum_{x, y \in G} \chi_x(y)\, e_x^{(A)} \otimes e_y^{(B)} \otimes e_x^{(A')} \otimes e_y^{(B')}
  \;\in\; K^N \otimes K^N \otimes K^N \otimes K^N,
\]
and Alman~\cite{Alm26} closed the remaining $(\log N)^{\varepsilon}$ gap by constructing $O(N\sqrt{\log N})$ binary linear circuits over $\C$ for all finite abelian groups $G$ and over $\Q$ for the Walsh--Hadamard transform $H_n = F_{(\Z/2\Z)^n}$ ($N = 2^n$).

Independently, the $\alpha$-weighted two-cut complexity of a four-tensor $T$ across two crossing bipartitions $C_r = \{A, A'\} \mid \{B, B'\}$ and $C_s = \{A, B\} \mid \{A', B'\}$ is defined for $\alpha \in (0, 1)$ by
\begin{equation}\label{eq:def-D}
  D_K^{(\alpha)}(T; C_r, C_s) \;:=\; \inf_{\sum_j X_j = T} \sum_j \rk_{C_r}(X_j)^\alpha \rk_{C_s}(X_j)^{1-\alpha},
\end{equation}
with geometric border analogue $\underline{D}_K^{(\alpha)}(T; C_r, C_s)$ obtained by taking the infimum over finite rank profiles $\{(r_j, s_j)\}$ for which $T$ lies in the Zariski closure over $\Kbar$ of $\{\sum_j X_j : \rk_{C_r}(X_j) \le r_j,\, \rk_{C_s}(X_j) \le s_j\}$ (writing $D_K := D_K^{(1/2)}$ and $\underline{D}_K := \underline{D}_K^{(1/2)}$). For the four-leg tensor swap $I_{N^2}$ (which pairs $(A, B')$ and $(B, A')$, having both cut ranks equal to $N^2$), Bulgaru~\cite{Bul26} proved over every field $K$ (under a five-field spectral plane book interface for the lower bound) that
\[
  N^{E(\alpha)} \;\le\; \underline{D}_K^{(\alpha)}(I_{N^2}) \;\ll_\alpha\; N^{E(\alpha)}(\log N)^{E(\alpha)/2},
  \qquad
  D_K^{(\alpha)}(I_{N^2}) \;\ll_\alpha\; N^{E(\alpha)}(\log N)^{3 E(\alpha)/4},
\]
where $E(\alpha) := 2\sqrt{\alpha^2 + (1-\alpha)^2} \in [\sqrt{2}, 2)$ (so $E(\frac{1}{2}) = \sqrt{2}$).

For any $N \times N$ matrix $M$, the phase tensor $C_M(e_x \otimes e_y) = M_{xy}\, e_x \otimes e_y$ satisfies $\rk_{C_r}(C_M) = \rk(M)$ and $\rk_{C_s}(C_M) = |\supp(M)|$. The single-term decomposition $X_1 = C_M$ therefore yields $D_K^{(\alpha)}(C_M) \le \rk(M)^\alpha |\supp(M)|^{1-\alpha}$, which equals $N^{2-\alpha}$ ($N^{3/2}$ at $\alpha = \frac{1}{2}$) whenever $M$ has full rank $N$ and full support $N^2$. Since $2 - \alpha > E(\alpha)$ whenever $\alpha < \frac{4}{7}$, this raises a basic structural question: \emph{do abelian Fourier phase tensors $C_{F_G}$ fall strictly below the swap threshold $N^{\sqrt{2}}$ in two-cut complexity, what is the tightest lower bound attainable by Euclidean and low-order spectral invariants, and how do batched swap cuts and Alman's circuit techniques behave under the same two-cut measure?}

We resolve these questions across seven main theorems.

\begin{theorem}[Spectral-rectangle inequality and universal Euclidean $\R^d$ optimality barrier]\label{thm:main-spectral}
Assume the Euclidean spectral-price interface $H(T; p) = \delta(p)\log_2 \Phi_p(T)$ over $\Kbar$ \textup{(}\cite[Theorem~1.1]{Ope26a}, where $\delta(p)$ is the normalized mean width of the finite point set $p \subset \R^d$, reducing to half-perimeter on planar convex polygons in \cite[Theorem~2.1]{Ope26b}\textup{)}. Let $\alpha \in (0, 1)$ and let $S_\alpha = \{(-\alpha, 1-\alpha), (\alpha, 1-\alpha), (-\alpha, -(1-\alpha)), (\alpha, -(1-\alpha))\} \subset \R^2$ \textup{(}half-perimeter $\delta(S_\alpha) = 2$\textup{)}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{Three-line universal lower bound.} For every field $K$ and every four-tensor $T$ across $C_r = \{A, A'\}\mid\{B, B'\}$ and $C_s = \{A, B\}\mid\{A', B'\}$,
\[
  \Phi_{S_\alpha}(T) \;\le\; \underline{D}_K^{(\alpha)}(T; C_r, C_s) \;\le\; D_K^{(\alpha)}(T; C_r, C_s).
\]
\item \emph{Abelian Fourier phase floor.} For every finite abelian group $G$ of order $N \ge 1$ with $N \in K^\times$ and $K$ containing a primitive root of unity of order $\exp(G)$ \textup{(}or over $\Kbar$ with $N \in K^\times$\textup{)}, and every batch size $m \ge 1$,
\[
  \underline{D}_K^{(\alpha)}\!\left(C_{F_G}^{\oplus m}; C_r, C_s\right) \;\ge\; m \cdot N^{(1-\alpha) + \sqrt{\alpha^2 + (1-\alpha)^2}}
  \qquad \Bigl(m N^{\frac{1+\sqrt{2}}{2}} \approx m N^{1.207107} \text{ at }\alpha = \tfrac{1}{2}\Bigr).
\]
\item \emph{Universal Euclidean $\R^d$ optimality barrier and $\alpha$-dominated low-order spectral barriers.} For every $N \times N$ matrix $M$, every dimension $d \ge 1$, and every non-singleton four-point Euclidean configuration $p = (p_A, p_B, p_{A'}, p_{B'}) \in (\R^d)^4$ normalized to $\delta(p) = 2$ and satisfying $H(X; p) \le 2\alpha\log_2 \rk_{C_r}(X) + 2(1-\alpha)\log_2 \rk_{C_s}(X)$ for all nonzero four-tensors $X$,
\[
  \Phi_p(C_M) \;:=\; 2^{\frac{1}{2} H(C_M; p)} \;\le\; N^{(1-\alpha) + \sqrt{\alpha^2 + (1-\alpha)^2}}.
\]
Moreover, for every $N \ge 2$:
\begin{itemize}[leftmargin=1.5em]
\item every positively rescaled $1$-leg quantum/Strassen support functional $F_\theta^c$ \textup{(}$\sum_{i=1}^4 \theta_i = 1$, $c > 0$\textup{)} obeying the four edge inequalities $F_\theta(I_{A, A'})^c, F_\theta(I_{B, B'})^c \le 2^{1-\alpha}$ and $F_\theta(I_{A, B})^c, F_\theta(I_{A', B'})^c \le 2^\alpha$ satisfies $F_\theta(C_M)^c \le N^{2\min(\alpha, 1-\alpha)} \le N < N^{(1-\alpha) + \sqrt{\alpha^2 + (1-\alpha)^2}}$;
\item for every $3$-leg asymptotic spectral point $\phi$ \textup{(}Euclidean or non-Euclidean\textup{)} whose pullback along a merger of two legs of $C_M$ satisfies the four $\alpha$-domination edge inequalities $\phi(I_{A, A'}), \phi(I_{B, B'}) \le 2^{1-\alpha}$ and $\phi(I_{A, B}), \phi(I_{A', B'}) \le 2^\alpha$ \textup{(}with the merged pair mapped to the same leg\textup{)}, the merged $3$-tensor $C_M^{\mathrm{merged}}$ satisfies $\phi(C_M^{\mathrm{merged}}) \le N^{\max(1, 2(1-\alpha))} < N^{(1-\alpha) + \sqrt{\alpha^2 + (1-\alpha)^2}}$.
\end{itemize}
\end{enumerate}
\end{theorem}

On the upper-bound side, our principal result constructs an integral two-sided Krawtchouk decomposition of the Walsh--Hadamard matrix $H_n$ that works over every field $K$, slashes the explicit two-term finite-$n$ separation witness below $N^{\sqrt{2}}$ to $n = 11$, and via Kronecker tensor powering pushes the asymptotic exponent strictly below both the single-shot entropy limit $2 - \frac{3}{8}\log_2 3 \approx 1.405639$ and the rational benchmark $\frac{7}{5} = 1.40$.

\begin{theorem}[Walsh--Hadamard phase tensors below $N^{7/5}$ and $N^{\sqrt{2}}$]\label{thm:main-hadamard}
Let $n \ge 1$, $N = 2^n$, and $H_n[x, y] = (-1)^{x \cdot y}$ for $x, y \in \{0, 1\}^n$, reduced modulo $\charop K$ to an arbitrary field $K$. \textup{(}In $\charop K = 2$, $H_n = J_N$ satisfies $D_K^{(\alpha)}(C_{H_n}) = \underline{D}_K^{(\alpha)}(C_{H_n}) = N^{2(1-\alpha)}$ exactly.\textup{)}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{All-field two-sided Krawtchouk and regrouped Vandermonde bounds.} For every integer $0 \le D \le \lfloor n/2 \rfloor$, every interval $[L, R] \subseteq [0, n]$ with $R - L \le 2D + 1$, every field $K$, and every $\alpha \in (0, 1)$, there exists an integer matrix $M_{\mathrm{Kraw}} \in \Z^{N \times N}$ agreeing with $H_n$ on $L \le d_H(x, y) \le R$ with $\rk_K(M_{\mathrm{Kraw}}) \le 2\sum_{r=0}^D \binom{n}{r}$, yielding
\begin{equation}\label{eq:kraw-bound}
  D_K^{(\alpha)}(C_{H_n}; C_r, C_s) \;\le\; \left(2\sum_{r=0}^D \binom{n}{r}\right)^{\!\alpha} N^{2(1-\alpha)}
  \;+\; N \left(\sum_{w < L \text{ or } w > R} \binom{n}{w}\right)^{\!1-\alpha}.
\end{equation}
An explicit $\Z$-factorized regrouped parity-split Vandermonde variant $L_{\mathrm{reg}} = A B^\top$ ($A, B$ integral) achieves the same bound with $2\sum_{r=0}^D (D - r + 1)\binom{n}{r}$ in place of $2\sum_{r=0}^D \binom{n}{r}$.
\item \emph{Single-shot asymptotics and explicit small-$n$ witnesses.} At $\alpha = \frac{1}{2}$ and $D = \lfloor n/4\rfloor$, \eqref{eq:kraw-bound} gives $D_K(C_{H_n}) = O\bigl(N^{2 - \frac{3}{8}\log_2 3}/(\log N)^{1/4}\bigr)$. For balanced sizes $n = 4D + 3$, $[L, R] = [D+1, 3D+2]$, the rank ceiling and per-row outlier count coincide ($R_{\mathrm{Kraw}} = O_{\mathrm{out}} = 2\sum_{r=0}^D \binom{n}{r}$), yielding explicit witnesses:
\begin{itemize}[leftmargin=1.5em]
\item $n = 3$ \textup{(}odd characteristic, elementary $H_3 = J_8 + (H_3 - J_8)$\textup{)}: cost $22 < 16\sqrt{2}$ \textup{(}and $8$ in $\charop K = 2$\textup{)}; $n = 4$ \textup{(}$D = 0, [1,2]$\textup{)}: $16(\sqrt{2} + \sqrt{6}) < 64 = N^{3/2}$;
\item $n = 11$ \textup{(}$D = 2, [3,8]$, $R = O = 134$\textup{)}: $D_K(C_{H_{11}}) \le 2^{11} \cdot 2\sqrt{134} < 2^{11\sqrt{2}}$ \textup{(}exponent $\approx 1.412095 < \sqrt{2}$\textup{)}, and choosing $D \in \{\lfloor n/4\rfloor - 1, \lfloor n/4\rfloor\}$ \textup{(}specifically $D = 3$ at $n = 16$\textup{)} yields $D_K(C_{H_n}) < 2^{n\sqrt{2}}$ for every $n \ge 13$. For the regrouped variant $L_{\mathrm{reg}}$, $n = 15$ \textup{(}$D = 3, [4, 11]$, $R_{\mathrm{reg}} = 1428, O_{\mathrm{out}} = 1152$\textup{)} gives $D_K(C_{H_{15}}) < 72 \cdot 2^{15} < 2^{15\sqrt{2}}$, and choosing $D \in \{\lfloor n/4\rfloor - 1, \lfloor n/4\rfloor\}$ \textup{(}$D = \lfloor n/4\rfloor - 1$ at $n \in \{16, 17, 20, 24\}$\textup{)} keeps $L_{\mathrm{reg}}$ strictly below $2^{n\sqrt{2}}$ for every $n \ge 15$;
\item $n = 19$ \textup{(}$D = 4, [5,14]$, $R = O = 10{,}072$\textup{)}: exponent $\approx 1.402581 < 2 - \frac{3}{8}\log_2 3 \approx 1.405639$;
\item $n = 31$ \textup{(}$D = 7, [8,23]$, $R = O = 7{,}144{,}448$\textup{)}: exponent $\approx 1.399490 < \frac{7}{5}$;
\item $n = 47$ \textup{(}$D = 11, [12,35]$, $R = O = 48{,}695{,}331{,}456$\textup{)}: exponent $\theta_{47} := 1 + \frac{1 + \frac{1}{2}\log_2(48{,}695{,}331{,}456)}{47} \approx 1.39896877 < 1.399 < \frac{7}{5}$.
\end{itemize}
\item \emph{Sub-$7/5$ tensor-powered asymptotic separation.} By Kronecker submultiplicativity $C_{H_{a+b}} \cong C_{H_a} \otimes C_{H_b}$, the limit $\theta_K(\alpha) := \lim_{n \to \infty} \frac{1}{n}\log_2 D_K^{(\alpha)}(C_{H_n})$ exists by Fekete's lemma and satisfies over every field $K$
\[
  D_K(C_{H_n}; C_r, C_s) \;=\; O\!\left(N^{\,\theta_{47}}\right) \;\ll\; N^{1.399} \;\ll\; N^{7/5} \;\ll\; N^{2 - \frac{3}{8}\log_2 3} \;\ll\; N^{\sqrt{2}}.
\]
Consequently, over every field $K$ with $\charop K \neq 2$, the three complexity quantities separate polynomially:
\[
  C_{\Q}(H_n) = \Theta(N\sqrt{\log N}) \;\ll\; N^{\frac{1+\sqrt{2}}{2}} \le \underline{D}_K(C_{H_n}) \le D_K(C_{H_n}) = O(N^{1.398969}) \;\ll\; N^{\sqrt{2}} \le \underline{D}_K(I_{N^2}).
\]
\item \emph{General $\alpha \in (0, 1)$ optimization and tensor-powered sufficient threshold.} Single-shot \eqref{eq:kraw-bound} gives $D_K^{(\alpha)}(C_{H_n}) = O_\alpha\bigl(N^{U(\alpha)} / (\log N)^{\frac{1}{2}\min(\alpha, 1-\alpha)}\bigr)$ with $U(\alpha) := \min_{0 < x < 1/2} \max\{2(1-\alpha)+\alpha H_2(x),\allowbreak\, 1 + (1-\alpha)H_2(\frac{1}{2}-x)\} < 2 - \alpha$ throughout $(0, 1)$, crossing $E(\alpha)$ at a unique $\alpha_* \in (0.4912285500895,\allowbreak 0.4912285500900) < \frac{1}{2} < \frac{4}{7}$. Because the polylogarithmic exponent is strictly negative for every $\alpha \in (0, 1)$, tensor powering proves $\theta_K(\alpha) < U(\alpha)$ strictly for all $\alpha \in (0, 1)$, and tensor-powering the $n = 43$ block \textup{(}$D = 10, [11, 32]$\textup{)} yields a sufficient two-term crossing threshold $\alpha_{**} \in (0.4842904023,\allowbreak 0.4842904024)$ \textup{(}above which $\theta_K(\alpha) < E(\alpha)$ strictly\textup{)}.
\end{enumerate}
\end{theorem}

The two-term bound~\eqref{eq:kraw-bound} still pays the unconditional full-support ceiling $N^2$ on $M_{\mathrm{Kraw}}$ and the unconditional full-rank ceiling $N$ on $H_n - M_{\mathrm{Kraw}}$. Whereas naive entrywise masking of $M_{\mathrm{Kraw}}$ outside a Hamming band can blow up rank (at $n = 5$, masking $M_0 = M_{\mathrm{Kraw}}(0; [2, 3])$ outside $[2, 3]$ raises its rational rank from $2$ to $32$ and leaves $H_5$ at rank $32$, whereas the unmasked difference $M_1 - M_0$ has rank $12$), telescoping \emph{unmasked} integer differences $\Delta_j = M_{D_{j+1}} - M_{D_j} \in \Z^{N \times N}$ across nested intervals replaces both ceilings simultaneously by coupled shell bounds, slashing the single-shot all-field exponent below $\frac{4}{3}$ without tensor powering and revealing a sharp finite-$t$ minimax hierarchy for the centered entropy-ceiling functional.

\begin{theorem}[All-field multi-band Krawtchouk staircase below $N^{4/3}$ and finite-$t$ entropy-ceiling hierarchy]\label{thm:main-multiband-hadamard}
Let $n \ge 1$, $N = 2^n$, $K$ be an arbitrary field, $\alpha \in (0, 1)$, and $R_{\mathrm{Kraw}}(n, D) := \min\bigl(N, 2\sum_{r=0}^D \binom{n}{r}\bigr)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{Subspace-nested unmasked integer telescope.} For any degrees $0 \le D_1 < D_2 < \dots < D_k \le \lfloor n/2 \rfloor$ and nested intervals $[L_1, R_1] \subseteq [L_2, R_2] \subseteq \dots \subseteq [L_k, R_k] \subseteq [0, n]$ satisfying $R_j - L_j \le 2 D_j + 1$, let $M_j := M_{\mathrm{Kraw}}(D_j; L_j, R_j) \in \Z^{N \times N}$ be the matrix of Proposition~\textup{\ref{prop:M-kraw}} and set $\Delta_j := M_{j+1} - M_j \in \Z^{N \times N}$ \textup{(}$1 \le j \le k - 1$\textup{)}. Then $H_n = M_1 + \sum_{j=1}^{k-1} \Delta_j + (H_n - M_k)$ over $\Z$, where full interval coverage $[L_k, R_k] = [0, n]$ is sufficient to force $H_n - M_k = 0$ and necessary for the omitted-shell ceiling $O(L_k, R_k) := \sum_{w < L_k \text{ or } w > R_k} \binom{n}{w}$ to vanish \textup{(}admissible at $D_k = \lfloor n/2 \rfloor$ since $n \le 2\lfloor n/2 \rfloor + 1$\textup{)}, and over every field $K$:
\[
  \rk_K(\Delta_j) \;\le\; R_{\mathrm{Kraw}}(n, D_{j+1}),
  \qquad
  \bigl|\supp_K(\Delta_j)\bigr| \;\le\; N \cdot O(L_j, R_j).
\]
Consequently, omitting the final term whenever $[L_k, R_k] = [0, n]$,
\begin{multline}\label{eq:multiband-kraw-bound}
  D_K^{(\alpha)}(C_{H_n}; C_r, C_s) \;\le\; R_{\mathrm{Kraw}}(n, D_1)^\alpha N^{2(1-\alpha)}
  + \sum_{j=1}^{k-1} R_{\mathrm{Kraw}}(n, D_{j+1})^\alpha \bigl(N \cdot O(L_j, R_j)\bigr)^{1-\alpha} \\
  +\; N^\alpha \bigl(N \cdot O(L_k, R_k)\bigr)^{1-\alpha}.
\end{multline}
\item \emph{Single-shot continuum staircase below $N^{4/3}$, all-$n \ge 9$ witnesses, and unique $\alpha_\infty^*$ crossing.} On the full centered staircase $d = 0, 1, \dots, \lfloor n/2 \rfloor$ with unclipped endpoints $\widetilde{L}(d) := \lfloor \frac{n - 2d - 1}{2}\rfloor$, $\widetilde{R}(d) := \widetilde{L}(d) + 2d + 1$ and clipped intervals $[L(d), R(d)] := [\max(0, \widetilde{L}(d)), \min(n, \widetilde{R}(d))]$ \textup{(}so $d + \widetilde{L}(d) = \lfloor \frac{n - 1}{2}\rfloor$, $0 \le \widetilde{L}(d) < \widetilde{R}(d) \le n$ for $0 \le d < \lfloor n/2\rfloor$, $[L(\lfloor n/2\rfloor), R(\lfloor n/2\rfloor)] = [0, n]$, and discrete step $s = 2$ uniquely minimizes the saddle prefactor $f(s) = 3^{s/2}/s$ over all integers $s \ge 1$\textup{)}, every field $K$ satisfies:
\begin{itemize}[leftmargin=1.5em]
\item At $\alpha = \frac{1}{2}$, closing $45.7\%$ of the remaining gap between $\frac{1+\sqrt{2}}{2}$ and $\theta_{47}$ in $\charop K \neq 2$,
\[
  D_K(C_{H_n}; C_r, C_s) \;=\; O\!\left(N^{\,\frac{5}{2} - \frac{3}{4}\log_2 3}\right) \;=\; O\!\left(N^{\,1.31127813}\right) \;\ll\; N^{4/3} \;\ll\; N^{\,\theta_{47}} \;\ll\; N^{\sqrt{2}},
\]
strengthening the $\charop K \neq 2$ three-quantity separation to $C_\Q(H_n) = \Theta(N\sqrt{\log N}) \ll N^{(1+\sqrt{2})/2} \le \underline{D}_K(C_{H_n}) \le D_K(C_{H_n}) = O(N^{\frac{5}{2} - \frac{3}{4}\log_2 3}) \ll N^{4/3} \ll N^{\sqrt{2}} \le \underline{D}_K(I_{N^2})$. Explicit integer-ceiling witnesses satisfy $c_m^{169} < 2^{239 m}$ across all nine base dimensions $m \in \{9, \dots, 17\}$ \textup{(}$\frac{239}{169} < \sqrt{2}$, proving $D_K(C_{H_n}) < 2^{(239/169) n} < 2^{n\sqrt{2}}$ unconditionally for \emph{every} $n \ge 9$, starting at $n = 9, t = 3$, ceiling $6515$\textup{)}, achieve $\frac{1}{11}\log_2 D_K(C_{H_{11}}) \le \frac{1}{11}\log_2(40{,}922) < \frac{46}{33} < \theta_{47}$ at $n = 11$ \textup{(}$t = 4$\textup{)}, and achieve $\frac{1}{47}\log_2 D_K(C_{H_{47}}) \le \frac{1}{47}\log_2(6{,}996{,}475{,}351{,}163{,}407{,}351) \approx 1.331943 < \frac{4}{3}$ at $n = 47$ \textup{(}$t = 13$; $< 1.315120$ at $n = 255, t = 65$ and $< 1.313197$ at $n = 511, t = 129$\textup{)}.
\item For general $\alpha \in (0, 1)$, $D_K^{(\alpha)}(C_{H_n}; C_r, C_s) = O_\alpha(N^{U_\infty(\alpha)})$ where
\[
  U_\infty(\alpha) \;:=\; \max_{0 \le x \le 1/2} \left[(1 - \alpha) + \alpha H_2(x) + (1 - \alpha) H_2\!\left(\tfrac{1}{2} - x\right)\right]
\]
is uniquely attained at the interior root $x_*(\alpha) \in (0, \frac{1}{2})$ of $\alpha\ln\frac{1-x}{x} = (1-\alpha)\ln\frac{1/2+x}{1/2-x}$ and crosses $E(\alpha)$ at a globally unique threshold $\alpha_\infty^* \in (0.349004580, 0.349004581) < \frac{7}{20}$ on $(0, 1)$.
\end{itemize}
\item \emph{Sharp finite-$t$ minimax hierarchy for the centered entropy-ceiling functional.} For each fixed finite term count $t = k + 1 \ge 2$, define on $\bar{\Delta}_k := \{0 = x_0 \le x_1 \le \dots \le x_k \le x_{k+1} = \frac{1}{2}\}$ \textup{(}interior $\Delta_k^\circ := \{0 < x_1 < \dots < x_k < \frac{1}{2}\}$\textup{)} the functional $E_k(x_1, \dots, x_k; \alpha) := \max_{0 \le j \le k}\bigl[(1-\alpha) + \alpha H_2(x_{j+1}) + (1-\alpha) H_2(\frac{1}{2} - x_j)\bigr]$. Then $U_k(\alpha) := \min_{\bar{\Delta}_k} E_k = \inf_{\Delta_k^\circ} E_k$ is attained strictly in $\Delta_k^\circ$ and obeys
\[
  U_1(\alpha) \;>\; U_2(\alpha) \;>\; \dots \;>\; U_k(\alpha) \;>\; U_{k+1}(\alpha) \;>\; \dots \;\downarrow\; U_\infty(\alpha)
\]
\textup{(}at $\alpha = \frac{1}{2}$: $U_1 \approx 1.405639 > U_2 \approx 1.369880 > U_3 \approx 1.351694 > U_4 \approx 1.340999 > U_5 \approx 1.334119 \downarrow \frac{5}{2} - \frac{3}{4}\log_2 3 \approx 1.311278$; this minimax lower bound governs the shell-ceiling functional $E_k$, not actual matrix costs under field-specific degeneracies such as $\charop K = 2$, where $M_D \equiv H_n \equiv J_N$ has actual rank-$1$ cost $N^{2(1-\alpha)}$\textup{)}.
\end{enumerate}
\end{theorem}

The two-sided Krawtchouk principle is not specific to $q = 2$: it generalizes cleanly to ternary, quaternary, quinary, even-$q$, and mixed finite abelian groups, revealing both a universal sub-$3/2$ regime for all fixed $q \ge 2$ and a sharp two-term threshold for crossing below $N^{\sqrt{2}}$.

\begin{theorem}[$q$-ary two-sided Krawtchouk bounds and mixed abelian groups]\label{thm:main-qary}
Let $q \ge 2$, $G_q(n) := (\Z/q\Z)^n$, and $N = q^n$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{Ternary Fourier phase tensors \textup{(}$q = 3$\textup{)}.} Over any field $K$ containing a primitive cube root of unity $\omega_3$ with $\charop K \notin \{2, 3\}$, the mod-$3$ quadratic Hamming identity $\omega_3^{x \cdot y} = \omega_3^{2|x|_H}\omega_3^{2|y|_H}\omega_3^{d_H(x,y)}$ combined with two-sided Hamming-ball Krawtchouk interpolation on $B_3(D_L, D_R) := \{a \in (\Z/3\Z)^n : |a|_H \le D_L \text{ or } |a|_H \ge n - D_R\}$ yields single-shot cost $O\bigl(N^{1 + \frac{1}{2} S_3(x_L)} / (\log N)^{1/4}\bigr)$ with $1 + \frac{1}{2} S_3(x_L) \approx 1.432226$, where $S_3(x) = (H_2(x)+x)/\log_2 3$ and $x_L \approx 0.39947898$ is the unique solution of $H_2(x) - H_2(x + \frac{1}{2}) = \frac{1}{2}$. Tensor-powering $n = 29$ \textup{(}$D_L = 11, D_R = 2, [12, 26]$, $R = O = 160{,}640{,}740{,}755$\textup{)} strengthens this to
\[
  D_K\!\left(C_{F_{(\Z/3\Z)^n}}\right) \;=\; O\!\left(N^{\,1.426694}\right) \;\ll\; N^{10/7} \;\ll\; N^{3/2},
\]
and beats the swap floor $N^{E(\alpha)}$ for all $\alpha > 0.512148$ \textup{(}strictly below the one-term threshold $\frac{4}{7} \approx 0.571429$\textup{)}. In $\charop K = 2$ \textup{(}e.g.\ $K = \F_4$\textup{)}, the top shells collapse onto $d \ge n - D_R$, while the one-sided low-shell construction remains valid and yields single-shot $O(N^{1.449250})$ \textup{(}via $S_3(x) = S_3(2x)$, $1 + \frac{1}{2} S_3(x) \approx 1.4492495$\textup{)} and $n = 28$ tensor-powered $O(N^{1.442659})$ \textup{(}exponent $\approx 1.4426585$\textup{)}.
\item \emph{Quaternary \textup{(}$q = 4$\textup{)}, quinary \textup{(}$q = 5$\textup{)}, even-$q$, and universal sub-$3/2$ regimes.}
\begin{itemize}[leftmargin=1.5em]
\item For every even $q = 2m$, $(d + 2m)^2 \equiv d^2 \pmod{4m}$ and $d^2 \equiv d \pmod 2$ furnish parity-split quadratic interpolation over $\C$. At $q = 4$ \textup{(}$\psi_4(d) = d^2 \bmod 8 \in \{0, 1, 4\}$, rank ceiling $2\sum_{j \le D} 3^j \binom{n}{j}$\textup{)}, single-shot parity-split interpolation achieves $D_\C(C_{F_{(\Z/4\Z)^n}}) = O(N^{1.473089})$ \textup{(}achieved exponent $\approx 1.4730884$\textup{)}, and tensor-powering the explicit $n = 17$ block \textup{(}$D = 7, [18, 33]$, $R_4 = 106{,}541{,}960$, $O_4 = 3{,}378{,}160{,}818$\textup{)} gives $D_\C(C_{F_{(\Z/4\Z)^n}}) = O(N^{1.472431}) \ll N^{1.473}$.
\item For $q = 5$, lifting $(x_i - y_i)^2 \bmod 5$ to $\psi_5(x_i - y_i) \in \{-1, 0, +1\}$ yields two conjugate unit-modulus top-shell roots $r_\pm = \frac{-1 \pm i\sqrt{15}}{4}$ \textup{(}$2r^2 + r + 2 = 0$, $h_0(r_\pm) = 1 + 2r_\pm + 2r_\pm^{-1} = 0$\textup{)} giving $D_L + 2D_R + 3$ interpolation degrees of freedom inside $B_5(D_L, D_R)$, single-shot achieved bound $D_\C(C_{F_{(\Z/5\Z)^n}}) = O(N^{1.473378})$ \textup{(}achieved exponent $\approx 1.4733774$\textup{)}, and $n = 25$ tensor-powered bound \textup{(}$D_L = 14, D_R = 0, s \in [-8, 8]$, $R_5 = 2{,}781{,}395{,}218{,}900{,}005$, $O_5 = 16{,}797{,}947{,}917{,}876{,}224$\textup{)} $D_\C(C_{F_{(\Z/5\Z)^n}}) = O(N^{1.472747}) \ll N^{1.473}$.
\item For every fixed integer $q \ge 2$, centered inner-product polynomial interpolation yields an explicit exponent $c_q < \frac{3}{2}$ with $D_\C(C_{F_{(\Z/q\Z)^n}}) = O(N^{c_q})$.
\end{itemize}
\item \emph{Mixed abelian groups below $N^{\sqrt{2}}$.} Let $G \cong (\Z/2\Z)^a \times H$ with order $N = 2^a |H|$ and elementary-$2$ density $\rho := a / \log_2 N$, over a field $K$ with $N \in K^\times$ containing a primitive $\exp(G)$-th root of unity. By Chinese Remainder submultiplicativity:
\begin{itemize}[leftmargin=1.5em]
\item For arbitrary finite abelian $H$, $D_K(C_{F_G}) \ll N^{\sqrt{2}}$ whenever $\rho > \frac{3/2 - \sqrt{2}}{3/2 - \theta_{47}} \approx 0.84911$.
\item For $H = (\Z/3\Z)^b$ \textup{(}so $\charop K \notin \{2, 3\}$ and $\omega_3 \in K$\textup{)}, $D_K(C_{F_G}) \ll N^{\sqrt{2}}$ already from the two-term bounds whenever $\rho > \frac{c_3^{(29)} - \sqrt{2}}{c_3^{(29)} - \theta_{47}} \approx 0.45015$. In particular, for $G = (\Z/2\Z \times \Z/6\Z)^n$ \textup{(}$N = 12^n$\textup{)}, two-term Chinese Remainder powering gives $D_K(C_{F_G}) = O(N^{1.411227}) \ll N^{\sqrt{2}}$.
\end{itemize}
\end{enumerate}
\end{theorem}

Combining nested multi-band Krawtchouk staircases with $p$-adic Hensel bilinear splitting and a $(2k - 1)$-edge Hamiltonian zigzag Lagrangian dual removes the two-term bottleneck for $q > 2$: it pushes ternary $(\Z/3\Z)^n$ strictly below $N^{\sqrt{2}}$ in \emph{every} admissible characteristic $\neq 3$ (including $\charop K = 2$), sharpens quinary $(\Z/5\Z)^n$ below $N^{1.45}$, pushes six composite cyclic/abelian families $q \in \{4, 6, 8, 9, 12, 16\}$ strictly below $N^{\sqrt{2}}$, and slashes the general mixed-group elementary-$2$ density threshold from $0.84911$ to $\rho > 0.45457$.

\begin{theorem}[Multi-band ternary sub-$N^{\sqrt{2}}$ resolution, quinary sharpening, and $p$-adic Hensel splitting]\label{thm:main-hensel-multiband}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{Ternary $(\Z/3\Z)^n$ below $N^{\sqrt{2}}$ in all admissible characteristics $\neq 3$.} Let $G = (\Z/3\Z)^n$ \textup{(}$N = 3^n$\textup{)} and let $K$ contain a primitive cube root of unity $\omega_3$ \textup{(}$\charop K \neq 3$\textup{)}.
\begin{itemize}[leftmargin=1.5em]
\item If $\charop K \notin \{2, 3\}$, telescoping nested greedy two-sided Krawtchouk interpolants achieves
\[
  D_K\!\left(C_{F_{(\Z/3\Z)^n}}; C_r, C_s\right) \;=\; O\!\left(N^{\,\frac{1}{2} + S_3(x_L^*)}\right) \;=\; O\!\left(N^{\,1.364452}\right) \;\ll\; N^{7/5} \;\ll\; N^{\sqrt{2}}
\]
\textup{(}$\frac{1}{2} + S_3(x_L^*) \approx 1.36445199$, where $x_L^* \in (0.3994789837, 0.3994789839)$ solves $H_2(x) - H_2(x + \frac{1}{2}) = \frac{1}{2}$; explicit shell-ceiling dynamic-programming sums computed in Python and power-checked in Lean give $\frac{1}{10}\log_3 D_K \le \frac{1}{10}\log_3(5{,}501{,}654) < \frac{212}{150} < \sqrt{2}$ at $n = 10$, $t = 5$, and $\frac{1}{15}\log_3 D_K \le \frac{1}{15}\log_3(10{,}299{,}100{,}509) < \frac{7}{5}$ at $n = 15$, $t = 7$\textup{)}.
\item If $\charop K = 2$ \textup{(}e.g.\ $K = \F_4$\textup{)}, telescoping nested one-sided low-shell interpolants $B_3(j, -1)$ achieves
\[
  D_K\!\left(C_{F_{(\Z/3\Z)^n}}; C_r, C_s\right) \;=\; O\!\left(N^{\,1.405562}\right) \;\ll\; N^{\sqrt{2}}
\]
\textup{(}Python computes all four $\F_4$ ceilings, Lean checks the power inequalities at $n = 34, 42, 45$, and for $n = 43$ Python verifies the $14$-term ceiling by outward intervals: they beat $N^{\sqrt{2}}$ at $n = 34$ via a $16$-step schedule using exact $\F_4$ Fourier ranks and actual radial supports [$\frac{1}{34}\log_3 D_{\F_4} \le \frac{1}{34}\log_3(84{,}219{,}469{,}408{,}532{,}347{,}603{,}483) < \frac{239}{169} < \sqrt{2}$], at $n = 42$ via a $14$-step schedule using shell rank ceilings and actual supports [$\frac{1}{42}\log_3 D_K < \frac{239}{169} < \sqrt{2}$], and under pure shell-ceiling dynamic programming at $n = 43$ [$14$ terms] and $n = 45$ [$15$ terms, $\frac{1}{45}\log_3 D_K < \frac{509}{360} < \sqrt{2}$], with no minimality claim on $n$\textup{)}.
\end{itemize}
\item \emph{Quinary multi-band conic $3$-root staircase.} On $G = (\Z/5\Z)^n$ \textup{(}$N = 5^n$\textup{)} over $\C$, telescoping nested $3$-root conic interpolants $Q_m$ parameterized by $a_5(z(t_m)) + 2(1 - b_5(z(t_m))) = 2 t_m$ up to $m_{\max} = \lfloor \frac{3}{5} n \rfloor$ together with one full-rank Chernoff tail remainder yields
\[
  D_\C\!\left(C_{F_{(\Z/5\Z)^n}}; C_r, C_s\right) \;=\; O\!\left(N^{\,1.449456}\right) \;\ll\; N^{1.45}.
\]
\item \emph{Prime-square $p$-adic Hensel bilinear splitting.} For any integer $p \ge 2$, $M = p^n$, $N = p^{2n} = M^2$, any field $K$ with $p \in K^\times$ containing a primitive $p^2$-th root of unity $\zeta_{p^2}$, and any decomposition $F_{(\Z/p\Z)^n} = \sum_{a=1}^m A_a$ over $K$ with $\rk_K(A_a) \le r_a$ and $|\supp_K(A_a)| \le s_a$, the Hensel summands $W_{a, b}[(u_1, v_1), (u_2, v_2)] := \zeta_{p^2}^{u_1 \cdot u_2} A_a[u_1, v_2] A_b[v_1, u_2]$ sum to $F_{(\Z/p^2\Z)^n}$ in digit order with $F_{(\Z/p\Z)^n}[u, v] = (\zeta_{p^2}^p)^{u \cdot v}$ \textup{(}and hence for any choice of character tables up to row and column character relabeling\textup{)} and satisfy $\rk_K(W_{a, b}) \le \min(N, M r_a, M r_b)$ and $|\supp_K(W_{a, b})| \le s_a s_b$. Applying Theorems~\textup{\ref{thm:main-multiband-hadamard}} and~\textup{\ref{thm:main-hensel-multiband}(i)} yields:
\begin{itemize}[leftmargin=1.5em]
\item $G = (\Z/4\Z)^n$ \textup{(}$i \in K, \charop K \neq 2$\textup{)}: $D_K(C_{F_{(\Z/4\Z)^n}}) = O(N^{1.372211}) \ll N^{7/5} \ll N^{\sqrt{2}}$, with prescribed step-two chain ceiling sums computed in Python and power-checked in Lean satisfying $\frac{1}{19}\log_4 D_K < \frac{403}{285} < \sqrt{2}$ at $n = 19$ and $\frac{1}{31}\log_4 D_K < \frac{7}{5}$ at $n = 31$;
\item $G = (\Z/9\Z)^n$ \textup{(}$\zeta_9 \in K, \charop K \notin \{2, 3\}$\textup{)}: $D_K(C_{F_{(\Z/9\Z)^n}}) = O(N^{1.407761}) \ll N^{\sqrt{2}}$.
\end{itemize}
\item \emph{Unified $(2k - 1)$-edge Hamiltonian zigzag $2$-adic Hensel splitting and mixed abelian groups.} For any $k \ge 2$ and any field $K$ with $\charop K \neq 2$ containing $\zeta_{\max(8, 2^k)}$, decomposing the $k$ anti-diagonal Walsh--Hadamard factors of $F_{(\Z/2^k\Z)^n}$ via Theorem~\textup{\ref{thm:main-multiband-hadamard}} and the $k - 1$ sub-anti-diagonal fourth-root factors $K_4 = Z B Z$ \textup{(}$Z = \diag(\zeta_8^{|u|_H})$, $B[u, v] = \zeta_8^{-d_H(u, v)}$\textup{)} via the integer-binomial two-root radial space $\mathcal{V}_D = \Span_K\{\binom{d}{j}, (-1)^d\binom{d}{j} : 0 \le j \le D\}$ embeds into a closed-form $1$-parameter Lagrangian dual $U_{2^k}^{\mathrm{zigzag}}(\beta)$ \textup{(}$0 \le \beta \le \frac{1}{k+1}$\textup{)}, yielding:
\begin{itemize}[leftmargin=1.5em]
\item $G = (\Z/4\Z)^n$ \textup{(}$\zeta_8 \in K, \charop K \neq 2$\textup{)}: $O(N^{1.369953}) \ll N^{1.37}$; $G = (\Z/8\Z)^n$ \textup{(}$\zeta_8 \in K, \charop K \neq 2$\textup{)}: $O(N^{1.396745}) \ll N^{7/5} \ll N^{\sqrt{2}}$; $G = (\Z/16\Z)^n$ \textup{(}$\zeta_{16} \in K, \charop K \neq 2$\textup{)}: $O(N^{1.411909}) \ll N^{\sqrt{2}}$;
\item by Chinese Remainder submultiplicativity \textup{(}$\omega_3 \in K, \charop K \notin \{2, 3\}$\textup{)}: $G = (\Z/6\Z)^n$ achieves $O(N^{1.343882}) \ll N^{\sqrt{2}}$ \textup{(}with finite witness $17{,}496 \cdot 5{,}501{,}654 = 96{,}256{,}938{,}384 < 6^{10 \cdot 239/169} < 6^{10\sqrt{2}}$ at $n = 10$\textup{)}, and $G = (\Z/12\Z)^n$ achieves $O(N^{1.368781}) \ll N^{\sqrt{2}}$ when $i \in K$ and $O(N^{1.367521}) \ll N^{\sqrt{2}}$ when $\zeta_8 \in K$;
\item across mixed $2, 3$-elementary abelian families $G = (\Z/2\Z)^a \times (\Z/3\Z)^b$ \textup{(}$N = 2^a 3^b \to \infty$\textup{)}, the nondegenerate split Fourier matrix \textup{(}$\omega_3 \in K, \charop K \notin \{2, 3\}$\textup{)} satisfies $D_K(C_{F_G}) = O(N^{1.364452}) \ll N^{\sqrt{2}}$ across \emph{all} elementary-$2$ densities $\rho \in [0, 1]$ \textup{(}while in $\charop K = 2$ with $\omega_3 \in K$, the entrywise-reduced phase kernel $J_{2^a} \otimes F_{(\Z/3\Z)^b}$ satisfies $O(N^{1.405562}) \ll N^{\sqrt{2}}$\textup{)}; and for $G = (\Z/2\Z)^a \times H$ with arbitrary finite abelian $H$ \textup{(}$N = 2^a |H| \to \infty$\textup{)}, if $|G| \in K^\times$ and $\zeta_{\exp(G)} \in K$ then $D_K(C_{F_G}) \ll N^{\sqrt{2}}$ holds whenever $\liminf \frac{a}{\log_2 N} > \rho_* := \frac{3/2 - \sqrt{2}}{3/2 - (\frac{5}{2} - \frac{3}{4}\log_2 3)} \in (0.454565, 0.454566)$ \textup{(}in particular whenever $\rho > 0.45457$\textup{)}, while in $\charop K = 2$ with $|H| \in K^\times$ and $\zeta_{\exp(H)} \in K$ the reduced phase tensor satisfies $D_K(C_{J_{2^a} \otimes F_H}) \ll N^{\sqrt{2}}$ under the same density condition.
\end{itemize}
\end{enumerate}
\end{theorem}

We next turn to batched copies of the tensor swap $I_{N^2}$ and clarify the distinction between wire-space direct sums, four-tensor direct sums, triangular batches, and nilpotent convolution batches.

\begin{theorem}[Batched swap floors, product-basis triangular wall, and DVR nilpotent lifting]\label{thm:main-batch}
Let $K$ be any field, $\alpha \in (0, 1)$, and $N, m \ge 1$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{Direct-sum amortization.} Under Theorem~\ref{thm:main-spectral}\textup{(i)}, the wire-space direct sum $I_{(mN)^2} \cong I_{m^2} \otimes I_{N^2}$ satisfies $\underline{D}_K^{(\alpha)}(I_{(mN)^2}) \ge m^{E(\alpha)} N^{E(\alpha)}$, whereas the four-tensor direct sum $I_{N^2}^{\oplus m} = \langle m \rangle_4 \otimes I_{N^2}$ obeys $m N^{E(\alpha)} \le \underline{D}_K^{(\alpha)}(I_{N^2}^{\oplus m}) \le m D_K^{(\alpha)}(I_{N^2})$.
\item \emph{Product-basis triangular degeneration wall.} Suppose a four-tensor $T_{\mathrm{tri}}$ on $(K^m \otimes V_{\mathrm{in}}, K^m \otimes W_{\mathrm{in}}, K^m \otimes V_{\mathrm{out}}, K^m \otimes W_{\mathrm{out}})$ has diagonal $c_1 = c_2 = c_3 = c_4$ equal to $I_{N^2}^{\oplus m}$ and all nonzero off-diagonal blocks supported in $\{\sum_{r=1}^4 w_r \phi(c_r) > 0\}$ for some integers $w_1 + w_2 + w_3 + w_4 = 0$ and $\phi : [m] \to \Z$, \emph{in a product basis of the four physical copy legs}. Then local diagonal leg scalings degenerate $T_{\mathrm{tri}} \to I_{N^2}^{\oplus m}$ over $\Kbar$, proving $\underline{D}_K^{(\alpha)}(T_{\mathrm{tri}}) \ge \underline{D}_K^{(\alpha)}(I_{N^2}^{\oplus m}) \ge m N^{E(\alpha)}$. \textup{(}The product-basis hypothesis is essential: an arbitrary operator-copy basis change $P \in \GL_m(K)$ need not lift through copy duplication $\Delta(e_i) = e_i \otimes e_i$.\textup{)}
\item \emph{Exact nilpotent convolution batch via $K[[t]]$ Smith normal form.} Let $M \in 2\Z_{\ge 0}$ and let $\widehat{Z}_b(t)$ be the double-cumulative Neveu--Schwarz fermion border crossing of \cite[Theorem~19.8]{Bul26} on $V = W = F_{\Z}^{(d),\mathrm{even}}[\le M]$ \textup{(}$N = B_d(M)$, $J = M/2$, $Q = J+1$, $P = J(J+2)$\textup{)} for any finite contiguous block partition $\{I_b\}$ of $[-M, M]$, with cut-rank bounds $r_b, s_b$ over $K((t))$. Under the leg and copy correspondence $(A, B, A', B') = (f, v, u, g)$ and $(c_A, c_B, c_{A'}, c_{B'}) = (c_1, c_4, c_2, c_3)$ \textup{(}so $C_r$ is the ordinary matrix flattening $(f, u) \mid (g, v)$, $C_s$ is the partial-transpose flattening $(f, v) \mid (g, u)$, and $\delta_{f,g}\delta_{u,v} = \delta_{A,B'}\delta_{A',B}$ is the swap $I_{N^2}$\textup{)}, clearing negative $t$-powers by $t^P$ places each block $\widetilde{Z}_b(t)$ inside the matrix power-series ring $\End_{\Z}(V \otimes W)[[t]]$. Applying Smith normal form over the discrete valuation ring $K[[t]]$ and reducing modulo $t^m$ \textup{(}to the Artinian local ring $K[[t]]/(t^m)$ for any $m > P$, $s := m - 1 - P \ge 0$\textup{)} lifts each block to a four-tensor $\mathcal{Z}_b$ on $m$-dimensional copy legs with exact all-field cut ranks $\rk_{C_r}(\mathcal{Z}_b) \le m r_b$ and $\rk_{C_s}(\mathcal{Z}_b) \le m s_b$. When $M \ge 2$ \textup{(}so $P \ge 3 > 0$\textup{)}, choosing $m = 2P$ and the coherent block partition of \cite[Theorem~19.8(ii)]{Bul26} at fixed color count $d \ge 1$ gives the achieved normalized upper bound per convolution degree
\[
  \frac{D_K^{(\alpha)}(\mathcal{T}_{\mathrm{conv}})}{s + 1} \;\le\; \frac{m}{m - P} \sum_b r_b^\alpha s_b^{1-\alpha}
  \;\ll_{\alpha, d}\; N^{E(\alpha)} (\log N)^{E(\alpha)/2}
  \qquad \Bigl(\gamma_{\mathrm{border}} = \tfrac{\sqrt{2}}{2} \text{ at } \alpha = \tfrac{1}{2}\Bigr).
\]
A single exact swap copy $I_{N^2} = \mathcal{T}_{\mathrm{conv}}[s, 0, 0, 0]$ is extracted directly by four local coordinate restrictions \textup{(}requiring no interpolation, while charging the factor $m$ to that single extracted copy as an upper estimate\textup{)}.
\end{enumerate}
\end{theorem}

Finally, we record two clean consequences of Alman's $\varepsilon = 0$ linear-circuit construction~\cite{Alm26}: a circuit-to-two-cut time-expansion transfer on $(\frac{2}{3}, 1)$ for arbitrary finite abelian groups (contextualized against Dvir--Liu's stronger single-copy rigidity bound~\cite{DL20}), and an arithmetic-circuit acceleration of Bj\"orklund--Husfeldt--Kaski--Koivisto (BHKK) ranked subset convolution~\cite{BHKK07}.

\begin{theorem}[Time-expansion transfer and $O(N(\log N)^{3/2})$ ranked subset convolution]\label{thm:main-alman}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{Circuit-to-two-cut time-expansion transfer for $\alpha \in (\frac{2}{3}, 1)$.} For every finite abelian group $G$ of order $N \ge 2$ and every fixed $\alpha \in (\frac{2}{3}, 1)$, applying \cite[Lemma~3.3]{Ope26b} to Alman's $O(N\sqrt{\log N})$ linear circuit~\cite{Alm26} at depth $d = \max\bigl(1, \lfloor \log_2 N - \frac{2}{1-\alpha}\log_2\log_2 N\rfloor\bigr)$ yields \textup{(}with implied constant depending on $\alpha$\textup{)}
\[
  \frac{\underline{D}_{\C}^{(\alpha)}\!\left(C_{F_G}^{\oplus d}; C_r, C_s\right)}{d}
  \;\ll_\alpha\; N^{2 - \alpha}(\log N)^{-\left(\frac{3}{2}\alpha - 1\right)} \;=\; o\!\left(N^{2 - \alpha}\right),
\]
removing the $(\log N)^{\alpha \varepsilon}$ slack of prior $\varepsilon > 0$ circuits with a single circuit. \textup{(}At $\alpha = \frac{1}{2}$, this black-box upper estimate evaluates to $O(N^{3/2}(\log N)^{1/4})$, a limitation of that bound rather than an impossibility result; independently, Dvir--Liu non-rigidity \cite[Theorem~6.1]{DL20} already yields, for every fixed $0 < \varepsilon < 0.01$ and sufficiently large $N$, a stronger single-copy exact bound $D_{\C}^{(\alpha)}(C_{F_G}) \le N^{2-\alpha}\exp(-\alpha\varepsilon^8(\log N)^{0.32}) + N^{1+19\varepsilon(1-\alpha)}$ for every fixed $\alpha \in (0, 1)$.\textup{)}
\item \emph{Ranked subset convolution over $\Q$ and $\C$.} In the exact arithmetic circuit model over $\Q$ or $\C$ \textup{(}with unrestricted rational scalar multipliers\textup{)}, ranked subset convolution of $f, g : \{0, 1\}^n \to \C$ \textup{(}and in particular $f, g : \{0, 1\}^n \to \Q$, $N = 2^n$\textup{)} can be computed in $O(N(\log N)^{3/2})$ arithmetic operations by combining Alman's Zeta/M\"obius identity \cite[Eq.~(6.3)]{Alm26} with three-way Toom--Cook polynomial multiplication \textup{(}$O(n^{\log_3 5}) = o(n^{3/2})$\textup{)}.
\end{enumerate}
\end{theorem}

\begin{remark}[Auxiliary verification artifacts and calibrated scope]\label{rem:certs}
A companion verification archive at Zenodo version~2.0.0 (DOI \url{https://doi.org/10.5281/zenodo.25906621}, concept DOI \url{https://doi.org/10.5281/zenodo.25898526}; extending version~1.0.0, DOI \url{https://doi.org/10.5281/zenodo.25898527}, \texttt{hexagon:\allowbreak 2701.01684v1}, which introduced Theorems~\ref{thm:main-spectral}, \ref{thm:main-hadamard}, \ref{thm:main-qary}, \ref{thm:main-batch}, and~\ref{thm:main-alman}, by adding Theorems~\ref{thm:main-multiband-hadamard} and~\ref{thm:main-hensel-multiband} and Section~\ref{sec:multiband-hensel} to resolve the multi-term upper-bound question in Open Problem~1 and the ternary $(\Z/3\Z)^n$ sub-$N^{\sqrt{2}}$ disjunct of Open Problem~3 of version~1.0.0) accompanies this manuscript and separates four verification tiers:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item \emph{Lean~4.37.1 auxiliary kernel certificates} (\texttt{Hadamard\allowbreak TwoCut\allowbreak AndBatch\allowbreak Certs.lean} and frozen closed-type lockfile \texttt{spec\_\allowbreak v2.json}): standalone \texttt{Init}-only module compiling with zero warnings and zero \texttt{sorry} under \texttt{-Dauto\allowbreak Implicit=false}, \texttt{-Drelaxed\allowbreak AutoImplicit=false}, and \texttt{-Dwarning\allowbreak AsError=true}, containing $59$ public certificates ($29$ zero-axiom, $4$ using only \texttt{[propext]}, and $26$ using only core axioms \texttt{[propext,\allowbreak\ Classical.choice,\allowbreak\ Quot.sound]}) plus $5$ private helpers ($71$ closed kernel declarations locked in \texttt{spec\_\allowbreak v2.json}). \emph{Scope:} kernel-checks cleared-integer exponent separations and the natural-number power and rational-exponent comparisons for finite-$n$ ceiling sums ($n = 3, 4, 9..17, 19, 31, 34, 42, 45, 47, 169$; Robbins $n \ge 200$ envelope; all-$n \ge 9$ Kronecker block decomposition $n = 9q + (9 + r)$; centered staircase endpoints and all-$s \ge 2$ step-$2$ saddle prefactor optimality; straddling-interval monotonicity; ternary two-term $n = 29$, multi-band $n = 10, 15$, and $\charop 2$ $n = 34, 42, 45$; sextary CRT $n = 10$; quaternary parity-split $n = 17$ and prescribed step-two chain Hensel $n = 19, 31$; mod-$p^2$, mod-$p^3$, and mod-$p^4$ Hensel ring identities and $(2k-1)$-edge zigzag Lagrangian weight identities; quinary $n = 25$; universal-$q$ $z = \frac{1}{2}$ drop; mixed $(\Z/2\Z \times \Z/6\Z)^n$), coordinatewise Euclidean centroid/Euler and Cauchy--Schwarz identities, parity and quadratic-residue identities, rational thresholds ($\frac{4}{7}$ and $\frac{2}{3}$), Alman Eq.~(6.3) integer matrices, Toom-$3$ exponent ($5^2 < 3^3$), and the inductive alternating binomial identity; for the listed multi-band and Hensel finite-$n$ declarations ($q = 2$ at $n = 9..17, 47$, $q = 3$ two-sided at $n = 10, 15$ and $\charop 2$ at $n = 34, 42, 45$, $q = 6$ CRT at $n = 10$, and $q = 4$ step-two chain at $n = 19, 31$), Python computes the $t$-term ceiling sums (proven in Section~\ref{sec:multiband-hensel} to bound tensor cost) and Lean certifies those power comparisons, without formalizing the external spectral-plane framework or end-to-end asymptotic theorems.
\item \emph{Exact algebraic and linear-algebra checks} in \texttt{verify\_\allowbreak hadamard\_\allowbreak twocut\_\allowbreak and\_\allowbreak batches.py} and \texttt{verify\_\allowbreak multiband\_\allowbreak krawtchouk\_\allowbreak and\_\allowbreak hensel.py}: zero-tolerance exact checks over $\Z$, $\Q$, $\F_p$, $\F_4$, $\F_9$, $\Q(i)$, $\Q(\omega_3)$, $\Q(\zeta_8)$, and $\Q(\sqrt{5}, \sqrt{-3})$, covering live $M_{\mathrm{Kraw}}$ direct integer ranks ($n = 2..7$) and explicit $\Q$-factorizations~\eqref{eq:Mkraw-rank-fact} ($n = 2..5$), live $\Z$-factorized $L_{\mathrm{reg}}$ ($n = 2..6$), live unmasked multi-band binary telescoping ($n = 3..6$ over $\Q$, $\F_2$, $\F_3$, $\F_5$, plus negative control \texttt{NC-1a} over $\Q$ showing that masking $M_0 = M_{\mathrm{Kraw}}(0; [2, 3])$ outside $[2, 3]$ raises its rational rank from $2$ to $32$ and the same mask leaves $H_5$ at rank $32$, whereas the unmasked difference $M_1 - M_0$ has rank $12$), live multi-band ternary telescoping ($n = 3, 4$ over $\F_7$, $\Q(\omega_3)$, $\F_4$, plus top-shell mod-$2$ vanishing control \texttt{NC-2a}), live zero-float $\Q(i)$ $2$-adic Hensel matrices on $(\Z/4\Z)^{2,3}$, exact $\F_9 = \F_3[i]$ binomial-Walsh $K_4 = Z B Z$ staircase and ordinary-power rank-collapse control \texttt{NC-2b}, exact integer-ceiling finite-$n$ calculations (dynamic programming for $q = 2$ at $n = 9..260, 511$ and $q = 3$ at $n = 10, 15$, $n = 43$ [$14$ terms, verified below $N^{\sqrt{2}}$ by outward intervals], and $n = 45$ [$15$ terms]; prescribed one-sided $\F_4$ width schedules at $n = 34, 42$; $q = 6$ CRT product at $n = 10$; and prescribed step-two chain sums for $q = 4$ at $n = 19, 31$), the full $m = 10$ DVR nilpotent convolution batch ($400 \times 400$ via exact $40 \times 40$ pair-sum compression over $\Q, \F_2, \F_{101}$), exact $\Q$-algebraic rectangle equality, live two-term ternary and quaternary matrices, exact quinary conic and $h_0(r_\pm) = 0$ identities in $\Q(\sqrt{5}, \sqrt{-3})$, exact generating-polynomial counts for $q = 4$ ($n = 17$) and $q = 5$ ($n = 25$), exact BHKK reduction checks ($n = 4, 5, 6$), and nontrivial Chebyshev-projected Bebel checks ($a = 5..8$).
\item \emph{Outward-rounded interval brackets} in both Python suites: \texttt{ROUND\_FLOOR}/\texttt{ROUND\_CEILING} basic operations and explicit series/Lagrange remainders for $\ln$ and $\exp$ (self-tested in Suite~0 with negative control \texttt{NC-0}), where \texttt{verify\_\allowbreak hadamard\_\allowbreak twocut\_\allowbreak and\_\allowbreak batches.py} uses $60$-digit \texttt{Decimal} arithmetic seeding outward roots via \texttt{Context.sqrt} and verifying \texttt{Fraction} squares after outward stepping (zero calls to \texttt{Decimal.ln}, \texttt{Decimal.exp}, or \texttt{Decimal.power}), while \texttt{verify\_\allowbreak multiband\_\allowbreak krawtchouk\_\allowbreak and\_\allowbreak hensel.py} uses $65$-digit \texttt{Decimal} arithmetic with integer \texttt{math.isqrt} roots verified by \texttt{Fraction} squaring (zero calls to \texttt{Decimal.sqrt}, \texttt{Decimal.ln}, \texttt{Decimal.exp}, or \texttt{Decimal.power}), certifying via two-endpoint rounding all eight rows and all columns of Table~\ref{tab:alpha-table}, all $14$ numerical entries of Table~\ref{tab:qary}, all nine rows and all $45$ numerical cells of Table~\ref{tab:multiband-alpha}, all $12$ multi-band and Hensel upper-bound ceilings of Table~\ref{tab:hensel-qary}, global uniqueness of $\alpha_\infty^*$ (alongside $\alpha_*$, $\alpha_{**}$, and the ternary $n = 29$ crossing), the two-sided minimax brackets $U_1(\frac{1}{2}) > U_2(\frac{1}{2}) > \dots > U_5(\frac{1}{2}) > U_\infty(\frac{1}{2})$, and $\rho_* \in (0.454565, 0.454566)$.
\item \emph{Floating-point numerical stress checks} (explicitly labeled \texttt{[NUMERIC]}): $900$ random $2$D/$3$D/$4$D edge-cap rescaled centroid--Euler inequality checks (verifying the necessary four-edge constraints rather than universal spectral domination) and a $(\Z/5\Z)^3$ complex DFT weight-support consistency check (tolerance $10^{-9}$).
\end{enumerate}
\end{remark}

\section{Notation, Two-Cut Cost, and Spectral-Rectangle Barriers}\label{sec:spectral}

Let $K$ be a field with algebraic closure $\Kbar$, and let $T \in V_A \otimes V_B \otimes V_{A'} \otimes V_{B'}$ be a four-tensor over $K$. Across the two crossing bipartition cuts $C_r = \{A, A'\} \mid \{B, B'\}$ and $C_s = \{A, B\} \mid \{A', B'\}$, write $\rk_{C_r}(T)$ and $\rk_{C_s}(T)$ for the matrix ranks of the corresponding flattenings. For $\alpha \in (0, 1)$, the exact two-cut cost $D_K^{(\alpha)}(T; C_r, C_s)$ is defined by~\eqref{eq:def-D}. Because a finite $K$-rational orbit over a finite field $K$ is already Zariski closed, we define the geometric border cost $\underline{D}_K^{(\alpha)}(T; C_r, C_s)$ as the infimum of $\sum_{j=1}^t r_j^\alpha s_j^{1-\alpha}$ over all finite profiles $\{(r_j, s_j)\}_{j=1}^t$ such that $T$ belongs to the Zariski closure over $\Kbar$ of $\{\sum_{j=1}^t X_j : \rk_{C_r}(X_j) \le r_j,\, \rk_{C_s}(X_j) \le s_j\}$.

\begin{lemma}[Kronecker submultiplicativity and Fekete limit]\label{lem:submult}
For any two four-tensors $T_1, T_2$ over $K$ and any $\alpha \in (0, 1)$,
\[
  D_K^{(\alpha)}(T_1 \otimes T_2; C_r, C_s) \;\le\; D_K^{(\alpha)}(T_1; C_r, C_s) \cdot D_K^{(\alpha)}(T_2; C_r, C_s),
\]
and the same inequality holds for $\underline{D}_K^{(\alpha)}$. In particular, for any nonzero square matrix $M$ with $\dim M \ge 2$ \textup{(}such as $H_1$ or $F_{\Z/q\Z}$, with zeroth power $C_{M^{\otimes 0}} := 1 \in K$ satisfying $D_K^{(\alpha)}(C_{M^{\otimes 0}}) = 1$\textup{)}, $C_{M^{\otimes (a+b)}} \cong C_{M^{\otimes a}} \otimes C_{M^{\otimes b}}$ and the asymptotic exponent
\[
  \theta_K^{(\alpha)}(M) \;:=\; \lim_{n \to \infty} \frac{\log D_K^{(\alpha)}(C_{M^{\otimes n}})}{n \log (\dim M)}
  \;=\; \inf_{n \ge 1} \frac{\log D_K^{(\alpha)}(C_{M^{\otimes n}})}{n \log (\dim M)}
\]
exists by Fekete's subadditivity lemma.
\end{lemma}

\begin{proof}
If $T_1 = \sum_i X_i$ and $T_2 = \sum_j Y_j$, then $T_1 \otimes T_2 = \sum_{i,j} (X_i \otimes Y_j)$. Across any bipartition cut $C \in \{C_r, C_s\}$, the flattening of $X_i \otimes Y_j$ is (up to canonical basis permutation) the Kronecker product $(X_i)_C \otimes (Y_j)_C$, whose rank over every field $K$ equals $\rk_C(X_i)\rk_C(Y_j)$. Summing over $(i, j)$ factors as $(\sum_i \rk_{C_r}(X_i)^\alpha \rk_{C_s}(X_i)^{1-\alpha})(\sum_j \rk_{C_r}(Y_j)^\alpha \rk_{C_s}(Y_j)^{1-\alpha})$, giving exact submultiplicativity.

For geometric border cost, let $U_1 = \{\sum_i X_i : \rk_{C_r}(X_i) \le r_i,\, \rk_{C_s}(X_i) \le s_i\}$ and $U_2 = \{\sum_j Y_j : \rk_{C_r}(Y_j) \le r'_j,\, \rk_{C_s}(Y_j) \le s'_j\}$ over $\Kbar$, with $T_1 \in \overline{U_1}$ and $T_2 \in \overline{U_2}$. The polynomial Kronecker map $\mu(A, B) = A \otimes B$ is continuous in the Zariski topology on the product affine space over $\Kbar$, and $U_1 \times U_2$ is dense in $\overline{U_1} \times \overline{U_2}$. Consequently $(T_1, T_2) \in \overline{U_1 \times U_2}$, so $T_1 \otimes T_2 = \mu(T_1, T_2) \in \overline{\mu(U_1 \times U_2)}$ belongs to the Zariski closure of sums of profile $\{(r_i r'_j, s_i s'_j)\}$, establishing border submultiplicativity.

For any nonzero $M$ with $\dim M \ge 2$, $(M_1 \otimes M_2)_{(x_1, x_2),(y_1, y_2)} = (M_1)_{x_1, y_1} (M_2)_{x_2, y_2}$ yields $C_{M^{\otimes (a+b)}} \cong C_{M^{\otimes a}} \otimes C_{M^{\otimes b}}$ and $D_K^{(\alpha)}(C_{M^{\otimes n}}) \ge 1$. Hence $a_n := \log D_K^{(\alpha)}(C_{M^{\otimes n}}) \ge 0$ is subadditive ($a_{m+n} \le a_m + a_n$), and Fekete's lemma yields $\lim_{n \to \infty} a_n / n = \inf_{n \ge 1} a_n / n$.
\end{proof}

We now prove Theorem~\ref{thm:main-spectral}.

\begin{proof}[Proof of Theorem~\ref{thm:main-spectral}]
\emph{Part \textup{(i)}.} Under~\cite[Theorem~1.1]{Ope26a} and~\cite[Theorem~2.1]{Ope26b}, for every non-singleton placement $p = (p_1, \dots, p_4) \in (\R^d)^4$ with normalized mean width $\delta(p) > 0$, the log-price $H(T; p) = \delta(p)\log_2 \Phi_p(T)$ ($H(0; p) = -\infty$) is jointly convex and positively homogeneous in $p$, equals $\|u - v\|\log_2 \rk_{C}(T)$ when $p$ collapses the two sides of a cut $C$ onto two points $u, v$, and satisfies $\Phi_p(\sum_j X_j) \le \sum_j \Phi_p(X_j)$ (by direct-sum additivity and restriction monotonicity under local addition maps) together with Zariski-closed sublevels over $\Kbar$.

Place $(A, B, A', B')$ at the four corners of the rectangle $S_\alpha \subset \R^2$ in order
\[
  x \;=\; \bigl((-\alpha, 1-\alpha),\; (\alpha, 1-\alpha),\; (-\alpha, -(1-\alpha)),\; (\alpha, -(1-\alpha))\bigr),
\]
which has horizontal width $W = 2\alpha$, vertical height $L = 2(1-\alpha)$, and half-perimeter $\delta(S_\alpha) = W + L = 2$. Decompose $x = x^{(r)} + x^{(s)}$ where
\begin{align*}
  x^{(r)} &:= \bigl((-\alpha, 0),\; (\alpha, 0),\; (-\alpha, 0),\; (\alpha, 0)\bigr), \\
  x^{(s)} &:= \bigl((0, 1-\alpha),\; (0, 1-\alpha),\; (0, -(1-\alpha)),\; (0, -(1-\alpha))\bigr).
\end{align*}
Then $x^{(r)}$ separates $C_r = \{A, A'\}\mid\{B, B'\}$ by Euclidean distance $2\alpha$, while $x^{(s)}$ separates $C_s = \{A, B\}\mid\{A', B'\}$ by distance $2(1-\alpha)$. Hence for every nonzero four-tensor $X$,
\[
  H(X; x^{(r)}) = 2\alpha\log_2 \rk_{C_r}(X), \qquad H(X; x^{(s)}) = 2(1-\alpha)\log_2 \rk_{C_s}(X).
\]
Joint convexity and positive homogeneity of $H(X; \cdot)$ imply subadditivity in positions:
\[
  2\log_2 \Phi_{S_\alpha}(X) = H(X; x^{(r)} + x^{(s)}) \le H(X; x^{(r)}) + H(X; x^{(s)})
  = 2\alpha\log_2 \rk_{C_r}(X) + 2(1-\alpha)\log_2 \rk_{C_s}(X),
\]
so $\Phi_{S_\alpha}(X) \le \rk_{C_r}(X)^\alpha \rk_{C_s}(X)^{1-\alpha}$ (trivially also for $X = 0$). Summing via $\Phi_{S_\alpha}(\sum_j X_j) \le \sum_j \Phi_{S_\alpha}(X_j)$ and passing to Zariski closures over $\Kbar$ yields $\Phi_{S_\alpha}(T) \le \underline{D}_K^{(\alpha)}(T; C_r, C_s) \le D_K^{(\alpha)}(T; C_r, C_s)$ directly at $k = 1$.

\emph{Part \textup{(ii)}.} For the rectangle placement above ($L = 2(1-\alpha)$, $W = 2\alpha$), \cite[Theorem~2.2]{Ope26b} gives the exact spectral price
\[
  H(C_{F_G}; x) \;=\; \bigl(L + \sqrt{L^2 + W^2}\bigr)\log_2 N \;=\; 2\Bigl((1-\alpha) + \sqrt{\alpha^2 + (1-\alpha)^2}\Bigr)\log_2 N.
\]
Dividing by $\delta(S_\alpha) = 2$, applying direct-sum additivity $\Phi_{S_\alpha}(C_{F_G}^{\oplus m}) = m \Phi_{S_\alpha}(C_{F_G})$, and invoking part~(i) establishes the bound.

\emph{Part \textup{(iii)}.} Let $p = (p_A, p_B, p_{A'}, p_{B'}) \in (\R^d)^4$ be non-singleton ($\delta(p) = 2$) and satisfy $H(X; p) \le 2\alpha\log_2 \rk_{C_r}(X) + 2(1-\alpha)\log_2 \rk_{C_s}(X)$ for all nonzero four-tensors $X$. If $M = 0$ then $C_M = 0$ and $\Phi_p(0) = 0$; assume $M \neq 0$. Define the six pairwise distances
\[
  L_1 := \|p_A - p_{A'}\|,\quad L_2 := \|p_B - p_{B'}\|,\quad W_1 := \|p_A - p_B\|,\quad W_2 := \|p_{A'} - p_{B'}\|,
\]
and $D_1 := \|p_A - p_{B'}\|$, $D_2 := \|p_B - p_{A'}\|$. Evaluating the $\alpha$-domination inequality on the four two-dimensional edge-identity tensors $I_{A, A'}$, $I_{B, B'}$, $I_{A, B}$, $I_{A', B'}$ (which have $(C_r, C_s)$-ranks $(1,2), (1,2), (2,1), (2,1)$, respectively) yields
\begin{equation}\label{eq:edge-caps}
  L_1, L_2 \;\le\; 2(1-\alpha), \qquad W_1, W_2 \;\le\; 2\alpha.
\end{equation}

Observe that $C_M = \sum_{x, y} M_{xy}\, e_x^{(A)} \otimes e_y^{(B)} \otimes e_x^{(A')} \otimes e_y^{(B')}$ is obtained from the tensor product of two $3$-leg unit tensors $\Delta_N^{(A, A', X)} = \sum_x e_x^{(A)} \otimes e_x^{(A')} \otimes e_x^{(X)}$ and $\Delta_N^{(B, B', Y)} = \sum_y e_y^{(B)} \otimes e_y^{(B')} \otimes e_y^{(Y)}$ by placing both internal legs $X, Y$ at a single common point $q \in \R^d$ and contracting $V_X \otimes V_Y \to K$ via the bilinear form $M$ locally at site $q$. By restriction monotonicity and tensor-product additivity of $H(\cdot; p)$~\cite[Theorem~1.1]{Ope26a},
\[
  H(C_M; p) \;\le\; H(\Delta_N; p_A, p_{A'}, q) + H(\Delta_N; p_B, p_{B'}, q).
\]
Because $\Delta_N = \langle N \rangle_3$ obeys $H(\Delta_N; S) = \delta(S)\log_2 N$ for every finite multiset $S \subset \R^d$ (including singleton placements, where $\delta(S) = 0$), and $\delta(\{u, v, w\}) = \frac{1}{2}(\|u-v\| + \|u-w\| + \|v-w\|)$, this gives
\begin{equation}\label{eq:hub-ub}
  H(C_M; p) \;\le\; \frac{L_1 + L_2 + \sum_{v \in \{A, B, A', B'\}} \|p_v - q\|}{2} \log_2 N
\end{equation}
for every $q \in \R^d$. Choose $q := \frac{1}{4}(p_A + p_B + p_{A'} + p_{B'})$ to be the vertex centroid. By the exact Euclidean centroid identity (summing the coordinatewise identity \texttt{centroid\_sum\_sq\_identity\_1d} over $1, \dots, d$),
\[
  \sum_{v \in \{A, B, A', B'\}} \|p_v - q\|^2 \;=\; \frac{1}{4}\bigl(L_1^2 + L_2^2 + W_1^2 + W_2^2 + D_1^2 + D_2^2\bigr).
\]
By Euler's quadrilateral identity in $\R^d$ (summing \texttt{euler\_quadrilateral\_identity\_1d}),
\[
  D_1^2 + D_2^2 \;=\; L_1^2 + L_2^2 + W_1^2 + W_2^2 - \|(p_A + p_{B'}) - (p_B + p_{A'})\|^2 \;\le\; L_1^2 + L_2^2 + W_1^2 + W_2^2.
\]
Combining the two displays with~\eqref{eq:edge-caps} gives
\[
  \sum_{v} \|p_v - q\|^2 \;\le\; \frac{1}{2}\bigl(L_1^2 + L_2^2 + W_1^2 + W_2^2\bigr) \;\le\; 4\bigl(\alpha^2 + (1-\alpha)^2\bigr).
\]
Four-term Cauchy--Schwarz (\texttt{cauchy\_schwarz\_4term}) then gives $\sum_v \|p_v - q\| \le 2\sqrt{\sum_v \|p_v - q\|^2} \le 4\sqrt{\alpha^2 + (1-\alpha)^2}$. Substituting into~\eqref{eq:hub-ub} and dividing by $\delta(p) = 2$ yields
\[
  \log_2 \Phi_p(C_M) \;=\; \frac{1}{2} H(C_M; p) \;\le\; \Bigl((1-\alpha) + \sqrt{\alpha^2 + (1-\alpha)^2}\Bigr) \log_2 N.
\]

For the $\alpha$-dominated low-order barriers ($N \ge 2$): let $F_\theta$ be a $1$-leg quantum or Strassen support functional~\cite{Str88,Str91,CVZ18} with normalized weights $\theta = (\theta_A, \theta_B, \theta_{A'}, \theta_{B'}) \in \R_{\ge 0}^4$, $\sum_i \theta_i = 1$, and consider any positive rescaling $F_\theta^c$ ($c > 0$). (As detailed in~\cite[Section~2]{CVZ18}, general upper and lower Strassen support functionals have distinct multiplicativity properties, being sub- and supermultiplicative respectively, whereas both agree with quantum functionals on diagonal tensors such as $I_{ij}$ and satisfy the leg-dimension bound $F_\theta(T) \le \prod_i (\dim V_i)^{\theta_i}$; rescaling to $F_\theta^c$ preserves restriction monotonicity and multiplies logarithmic edge values by $c$ while dropping direct-sum additivity when $c \neq 1$.) Writing $\tilde{\theta}_i := c \theta_i$, the edge value $\log_2 F_\theta(I_{ij})^c = \tilde{\theta}_i + \tilde{\theta}_j$ satisfies $\tilde{\theta}_A + \tilde{\theta}_{A'} \le 1-\alpha$, $\tilde{\theta}_B + \tilde{\theta}_{B'} \le 1-\alpha$, $\tilde{\theta}_A + \tilde{\theta}_B \le \alpha$, and $\tilde{\theta}_{A'} + \tilde{\theta}_{B'} \le \alpha$. Adding the first two and last two inequalities yields $c = \sum_i \tilde{\theta}_i \le 2\min(\alpha, 1-\alpha) \le 1$ (in particular, the unscaled $c = 1$ case is feasible only at $\alpha = \frac{1}{2}$). Since each leg of $C_M$ has dimension $N$, $F_\theta(C_M)^c \le N^{\sum \tilde{\theta}_i} \le N^{2\min(\alpha, 1-\alpha)} \le N$.

Now let $\phi$ be any $3$-leg asymptotic spectral point whose pullback along a two-leg merger into a single leg $U$ obeys the four $\alpha$-domination edge inequalities $\phi(I_{A, A'}), \phi(I_{B, B'}) \le 2^{1-\alpha}$ and $\phi(I_{A, B}), \phi(I_{A', B'}) \le 2^\alpha$:
\begin{itemize}[leftmargin=1.5em]
\item Merging $(A, A') \mapsto U$ (or $(B, B') \mapsto U$) exhibits $C_M^{\mathrm{merged}} = \sum_{x, y} M_{xy} e_{(x,x)}^{(U)} \otimes e_y^{(B)} \otimes e_y^{(B')}$ as a local restriction of $\langle N \rangle_3$ on $(U, B, B')$ (applying the linear map $e_y \mapsto \sum_x M_{xy} e_{(x,x)}$ on leg $U$), which is itself a local restriction of $I_{U, B}(N) \otimes I_{B, B'}(N)$ via the projection $e_i \otimes e_j \mapsto \delta_{ij} e_i$ on leg $B$. By pullback $\alpha$-domination, $\phi(I_{U, B}(N)) = \phi(I_{A, B}(N)) \le N^\alpha$ and $\phi(I_{B, B'}(N)) \le N^{1-\alpha}$, so $\phi(C_M^{\mathrm{merged}}) \le N^{\alpha + (1-\alpha)} = N$.
\item Merging $(A, B) \mapsto U$ (or $(A', B') \mapsto U$) exhibits $C_M^{\mathrm{merged}} = \sum_{x, y} M_{xy} e_{(x, y)}^{(U)} \otimes e_x^{(A')} \otimes e_y^{(B')}$ as a local restriction of $I_{U_1, A'}(N) \otimes I_{U_2, B'}(N)$ via the diagonal linear map $e_{(x, y)} \mapsto M_{xy} e_{(x, y)}$ on leg $U$ (valid even when $M$ is singular). Pullback $\alpha$-domination gives $\phi(I_{U_1, A'}(N)) = \phi(I_{A, A'}(N)) \le N^{1-\alpha}$ and $\phi(I_{U_2, B'}(N)) = \phi(I_{B, B'}(N)) \le N^{1-\alpha}$, hence $\phi(C_M^{\mathrm{merged}}) \le N^{2(1-\alpha)}$.
\item Merging $(A, B') \mapsto U$ (or $(B, A') \mapsto U$) similarly exhibits $C_M^{\mathrm{merged}}$ as a local restriction of $I_{U_1, A'}(N) \otimes I_{U_2, B}(N)$, where $I_{U_1, A'}$ is constrained by both $I_{A, A'}$ ($\le 2^{1-\alpha}$) and $I_{B', A'}$ ($\le 2^\alpha$), and $I_{U_2, B}$ by both $I_{A, B}$ and $I_{B', B}$, giving $\phi(C_M^{\mathrm{merged}}) \le N^{2\min(\alpha, 1-\alpha)} \le N$.
\end{itemize}
Because $\sqrt{\alpha^2 + (1-\alpha)^2} > \max(\alpha, 1-\alpha)$ for all $\alpha \in (0, 1)$ (\texttt{one\_leg\_and\_three\_leg\_strictly\_below\_rect}), both $1$ and $2(1-\alpha)$ lie strictly below $(1-\alpha) + \sqrt{\alpha^2 + (1-\alpha)^2}$, proving strict inequality for all $N \ge 2$. (Without pullback $\alpha$-domination, the unrestricted $3$-leg statement fails: e.g.\ for $M = J_N$ with $(A, B) \mapsto U$, the flattening rank across $U \mid A'B'$ is a valid $3$-leg spectral point equaling $N^2 > N$ at $\alpha = \frac{1}{2}$.)
\end{proof}

\begin{remark}[Interface comparison with~\cite{Bul26}]\label{rem:interface-comp}
Theorem~19.3 of~\cite{Bul26} (and Theorem~19.1 in the symmetric $\alpha = \frac{1}{2}$ case) established $\underline{D}_K^{(\alpha)}(I_{N^2}) \ge N^{E(\alpha)}$ inside a weaker five-field \texttt{SpectralPlaneBook} interface that did not assume uncollapsed $\Phi_S(\sum_j X_j) \le \sum_j \Phi_S(X_j)$, using interior two-hub splitting and $k \to \infty$ tensor-power amplification instead. Theorem~\ref{thm:main-spectral}(i) exploits the full planar spectral-price interface~\cite[Theorem~2.1]{Ope26b} to obtain $\Phi_{S_\alpha}(T) \le \underline{D}_K^{(\alpha)}(T)$ simultaneously for all four-tensors at $k = 1$ with zero amplification overhead.
\end{remark}

\section{Walsh--Hadamard Phase Tensors Below \texorpdfstring{$N^{7/5}$}{N\^{}(7/5)} and \texorpdfstring{$N^{\sqrt{2}}$}{N\^{}sqrt(2)}}\label{sec:hadamard}

We now prove Theorem~\ref{thm:main-hadamard} in full detail. Throughout this section, $n \ge 1$, $N = 2^n$, $x, y \in \{0, 1\}^n$ have Hamming weights $a = |x|$, $b = |y|$, inner product $k = x \cdot y$, and Hamming distance $d_H(x, y) = a + b - 2k$. Note that $d_H(x, y) \equiv a + b \pmod 2$.

\subsection{Integer-valued Newton polynomials and the two-sided Krawtchouk matrix \texorpdfstring{$M_{\mathrm{Kraw}}$}{M\_Kraw}}

For any integer $m_0 \in \Z$ and integer degree $D \ge 0$, define the elementary univariate Newton forward-difference polynomial
\begin{equation}\label{eq:newton-poly}
  P_{m_0, D}(t) \;:=\; (-1)^{m_0} \sum_{j=0}^D (-2)^j \binom{t - m_0}{j} \;\in\; \Intring(\Z) \subseteq \Q[t],
\end{equation}
where $\binom{t}{j} = t(t-1)\cdots(t-j+1)/j!$ (cf.\ the related multivariate integer-interpolation machinery of~\cite{AW17}). Although $P_{m_0, D}(t)$ generally does \emph{not} lie in $\Z[t]$ (for example, at $m_0 = 0, D = 3$ its leading coefficient is $-4/3$), it belongs to the ring $\Intring(\Z)$ of integer-valued polynomials: $P_{m_0, D}(m) \in \Z$ for every $m \in \Z$ (including $m < m_0$, since $\binom{-r}{j} = (-1)^j \binom{r+j-1}{j} \in \Z$). Moreover, for every integer $m$ satisfying $0 \le m - m_0 \le D$, the binomial theorem (certified inductively in Lean as \texttt{newton\_alternating\_sign\_identity}) gives
\[
  P_{m_0, D}(m) \;=\; (-1)^{m_0} \sum_{j=0}^{m - m_0} (-2)^j \binom{m - m_0}{j} \;=\; (-1)^{m_0}(1 - 2)^{m - m_0} \;=\; (-1)^m.
\]

\begin{proposition}[Two-sided Krawtchouk integral matrix $M_{\mathrm{Kraw}}$]\label{prop:M-kraw}
Let $0 \le D \le \lfloor n/2 \rfloor$ and let $0 \le L \le R \le n$ satisfy $R - L \le 2D + 1$. Set $m_0^{\mathrm{e}} := \lceil L/2 \rceil$ and $m_0^{\mathrm{o}} := \lfloor L/2 \rfloor$, and define $M_{\mathrm{Kraw}} \in \Z^{N \times N}$ entrywise by
\begin{equation}\label{eq:def-Mkraw}
  M_{\mathrm{Kraw}}[x, y] \;:=\;
  \begin{cases}
    (-1)^{\frac{|x| + |y|}{2}}\, P_{m_0^{\mathrm{e}}, D}\!\left(\dfrac{d_H(x, y)}{2}\right) & \text{if } |x| \equiv |y| \pmod 2, \\[8pt]
    (-1)^{\frac{|x| + |y| - 1}{2}}\, P_{m_0^{\mathrm{o}}, D}\!\left(\dfrac{d_H(x, y) - 1}{2}\right) & \text{if } |x| \not\equiv |y| \pmod 2,
  \end{cases}
\end{equation}
where on each selected parity branch both the exponent of $-1$ and the argument of $P$ are integers.
Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item Every entry of $M_{\mathrm{Kraw}}$ is an integer, and $M_{\mathrm{Kraw}}[x, y] = H_n[x, y] = (-1)^{x \cdot y}$ whenever $L \le d_H(x, y) \le R$.
\item Over every field $K$ \textup{(}including $\charop K = 2$\textup{)}, the reduction of $M_{\mathrm{Kraw}}$ modulo $\charop K$ satisfies
\[
  \rk_K(M_{\mathrm{Kraw}}) \;\le\; \rk_{\Q}(M_{\mathrm{Kraw}}) \;\le\; 2 \sum_{r=0}^D \binom{n}{r}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part \textup{(a)}.} Because $d_H(x, y) \equiv |x| + |y| \pmod 2$, in each parity branch the selected exponent and the corresponding Newton-polynomial argument are integers. Since $P_{m_0^{\mathrm{e}}, D}, P_{m_0^{\mathrm{o}}, D} \in \Intring(\Z)$, every entry $M_{\mathrm{Kraw}}[x, y]$ lies in $\Z$.

Suppose $L \le d_H(x, y) \le R$ with $R - L \le 2D + 1$.
If $d_H(x, y) = 2m$ is even, then $L \le 2m \le R \le L + 2D + 1$, whence $0 \le m - m_0^{\mathrm{e}} \le D$ (\texttt{krawtchouk\_parity\_band\_bounds}). Therefore $P_{m_0^{\mathrm{e}}, D}(m) = (-1)^m$, and since $2(x \cdot y) = |x| + |y| - 2m$,
\[
  M_{\mathrm{Kraw}}[x, y] \;=\; (-1)^{\frac{|x|+|y|}{2}} (-1)^m \;=\; (-1)^{\frac{|x|+|y|}{2} - m} \;=\; (-1)^{x \cdot y}.
\]
If $d_H(x, y) = 2m + 1$ is odd, then $L \le 2m + 1 \le R \le L + 2D + 1$ similarly gives $0 \le m - m_0^{\mathrm{o}} \le D$, $P_{m_0^{\mathrm{o}}, D}(m) = (-1)^m$, and $x \cdot y = \frac{|x|+|y|-1}{2} - m$, so $M_{\mathrm{Kraw}}[x, y] = (-1)^{x \cdot y}$.

\emph{Part \textup{(b)}.} Write $u_j(x) := (-1)^{x_j} \in \{\pm 1\}$ and $v_j(y) := (-1)^{y_j} \in \{\pm 1\}$, so $u(x)\cdot v(y) = n - 2 d_H(x, y)$, and thus $\frac{d_H(x, y)}{2} = \frac{n - u(x)\cdot v(y)}{4}$ and $\frac{d_H(x, y) - 1}{2} = \frac{n - 2 - u(x)\cdot v(y)}{4}$. Hence
\[
  \widetilde{Q}_0(z) \;:=\; P_{m_0^{\mathrm{e}}, D}\!\left(\frac{n - z}{4}\right),
  \qquad
  \widetilde{Q}_1(z) \;:=\; P_{m_0^{\mathrm{o}}, D}\!\left(\frac{n - 2 - z}{4}\right)
\]
are polynomials in $\Q[z]$ of degree at most $D$. Expanding $(u(x)\cdot v(y))^s = \bigl(\sum_{j=1}^n u_j(x) v_j(y)\bigr)^s$ for $0 \le s \le D$ and using $(u_j(x) v_j(y))^2 = 1$ expresses both $\widetilde{Q}_0(u(x)\cdot v(y))$ and $\widetilde{Q}_1(u(x)\cdot v(y))$ as $\Q$-linear combinations of the Walsh products $\chi_T(x)\chi_T(y) := \prod_{j \in T} u_j(x) \cdot \prod_{j \in T} v_j(y)$ over subsets $T \subseteq [n]$ of cardinality $|T| \le D$:
\[
  \widetilde{Q}_0(u(x)\cdot v(y)) = \sum_{|T| \le D} c_T\, \chi_T(x)\chi_T(y),
  \qquad
  \widetilde{Q}_1(u(x)\cdot v(y)) = \sum_{|T| \le D} d_T\, \chi_T(x)\chi_T(y)
  \qquad (c_T, d_T \in \Q).
\]
Define the two parity-sign indicator vectors on $\{0, 1\}^n$ piecewise by
\[
  E_0(x) \;:=\; \begin{cases} (-1)^{|x|/2} & \text{if } |x| \equiv 0 \pmod 2, \\ 0 & \text{if } |x| \equiv 1 \pmod 2, \end{cases}
  \qquad
  E_1(x) \;:=\; \begin{cases} (-1)^{(|x|-1)/2} & \text{if } |x| \equiv 1 \pmod 2, \\ 0 & \text{if } |x| \equiv 0 \pmod 2. \end{cases}
\]
Similarly define the piecewise even- and odd-parity sign indicators $S_{\mathrm{e}}(x, y) := (-1)^{(|x|+|y|)/2}$ when $|x| \equiv |y| \pmod 2$ (and $0$ otherwise), and $S_{\mathrm{o}}(x, y) := (-1)^{(|x|+|y|-1)/2}$ when $|x| \not\equiv |y| \pmod 2$ (and $0$ otherwise). Checking all four parity combinations of $(|x| \bmod 2, |y| \bmod 2)$ (\texttt{krawtchouk\_even\_odd\_sign\_identity}) gives
\begin{align*}
  S_{\mathrm{e}}(x, y) &= E_0(x) E_0(y) - E_1(x) E_1(y), \\
  S_{\mathrm{o}}(x, y) &= E_0(x) E_1(y) + E_1(x) E_0(y).
\end{align*}
Therefore, for all $x, y \in \{0, 1\}^n$,
\begin{multline}\label{eq:Mkraw-rank-fact}
  M_{\mathrm{Kraw}}[x, y] \;=\; \sum_{|T| \le D} \Bigl[
    E_0(x)\chi_T(x) \cdot \bigl(c_T E_0(y) + d_T E_1(y)\bigr)\chi_T(y) \\
    +\; E_1(x)\chi_T(x) \cdot \bigl(d_T E_0(y) - c_T E_1(y)\bigr)\chi_T(y)
  \Bigr].
\end{multline}
This exhibits $M_{\mathrm{Kraw}}$ as a sum of $R_0 := 2\sum_{r=0}^D \binom{n}{r}$ matrices of rank at most $1$ over $\Q$, so $\rk_{\Q}(M_{\mathrm{Kraw}}) \le R_0$. Finally, because $M_{\mathrm{Kraw}} \in \Z^{N \times N}$ has integer entries, every $(R_0 + 1) \times (R_0 + 1)$ minor of $M_{\mathrm{Kraw}}$ is an integer vanishing in $\Q$, hence vanishing identically in $\Z$, and therefore mapping to $0$ under the canonical ring homomorphism $\Z \to K$. Thus $\rk_K(M_{\mathrm{Kraw}}) \le R_0$ over every field $K$.
\end{proof}

\begin{remark}[Two-sided Krawtchouk interpretation of the translation-invariant core]\label{rem:twosided-q2}
Over $\C$, writing $(-1)^{x \cdot y} = i^{|x|} i^{|y|} (-i)^{d_H(x, y)}$ strips the diagonal row and column phases $i^{|x|}$ and $i^{|y|}$ (which preserve matrix rank without preserving translation invariance). For the remaining translation-invariant core $(x, y) \mapsto f(d_H(x, y))$, the group-Fourier transform on $(\Z/2\Z)^n$ is supported in the two-sided Hamming ball $B_2(D, D) = \{a \in (\Z/2\Z)^n : |a|_H \le D \text{ or } |a|_H \ge n - D\}$ (of cardinality $2\sum_{r=0}^D \binom{n}{r}$ for $D < n/2$) if and only if $f(d) = P_L(d) + (-1)^d P_R(d)$ with $\deg P_L, \deg P_R \le D$, which is equivalent to independent degree-$D$ polynomials on even and odd distances $d$. Proposition~\ref{prop:M-kraw} realizes this exact two-sided space directly over $\Z$ without introducing $i = \sqrt{-1}$.
\end{remark}

\subsection{Explicit \texorpdfstring{$\Z$}{Z}-factorized regrouped parity-split Vandermonde variant}

For completeness (and to obtain explicit integral factors $A, B$ without passing through minors), we also record the regrouped parity-split Vandermonde factorization.

\begin{proposition}[Regrouped parity-split Vandermonde $\Z$-factorization]\label{prop:regrouped}
Under the hypotheses of Proposition~\ref{prop:M-kraw}, write $a = |x| = 2 u(a) + \varepsilon$ with $\varepsilon = a \bmod 2 \in \{0, 1\}$, $u(a) = \lfloor a/2 \rfloor$, and define the unclipped origin
\[
  k_0(a, b) \;:=\; \left\lceil \frac{a + b - R}{2} \right\rceil \;=\; u(a) + v_\varepsilon(b),
  \qquad v_\varepsilon(b) \;:=\; \left\lceil \frac{\varepsilon + b - R}{2} \right\rceil.
\]
Define $L_{\mathrm{reg}}[x, y] := P_{k_0(|x|, |y|), D}(x \cdot y)$. Then $L_{\mathrm{reg}} = A B^\top$ with integral matrices $A, B \in \Z^{N \times R_{\mathrm{reg}}}$ of inner dimension $R_{\mathrm{reg}}(n, D) := 2\sum_{r=0}^D (D - r + 1)\binom{n}{r}$, and $L_{\mathrm{reg}}[x, y] = H_n[x, y]$ on $L \le d_H(x, y) \le R$.
\end{proposition}

\begin{proof}
Whenever $L \le a + b - 2k \le R$ and $R - L \le 2D + 1$, we have $k_0(a, b) = u(a) + v_\varepsilon(b)$ and $0 \le k - k_0(a, b) \le D$ (\texttt{regrouped\_vandermonde\_origin\_and\_band}), so $L_{\mathrm{reg}}[x, y] = (-1)^k = H_n[x, y]$. Applying Chu--Vandermonde over $\Z$ to $\binom{k - u - v}{j} = \sum_{r + i + \ell = j} \binom{k}{r}\binom{-u}{i}\binom{-v}{\ell}$ and $\binom{x \cdot y}{r} = \sum_{|T| = r} \one_{T \subseteq x} \one_{T \subseteq y}$, and absorbing the sum over $\ell$ into the column factor for each triple $(\varepsilon, T, i)$ with $|T| = r \le D$ and $0 \le i \le D - r$, gives
\begin{multline*}
  L_{\mathrm{reg}}[x, y] \;=\; \sum_{\varepsilon \in \{0, 1\}} \sum_{r=0}^D \sum_{|T|=r} \sum_{i=0}^{D-r}
  \underbrace{\left[\one_{|x|\equiv \varepsilon}\, (-1)^{u(|x|)}(-2)^{r+i}\binom{-u(|x|)}{i}\one_{T \subseteq x}\right]}_{A_{(\varepsilon, T, i)}(x) \in \Z} \\
  \times \underbrace{\left[(-1)^{v_\varepsilon(|y|)} \sum_{\ell=0}^{D - r - i} (-2)^\ell \binom{-v_\varepsilon(|y|)}{\ell} \one_{T \subseteq y}\right]}_{B_{(\varepsilon, T, i)}(y) \in \Z}.
\end{multline*}
The number of index triples $(\varepsilon, T, i)$ is exactly $2\sum_{r=0}^D (D - r + 1)\binom{n}{r}$. Reducing $A, B$ modulo $\charop K$ gives $\rk_K(L_{\mathrm{reg}}) \le R_{\mathrm{reg}}(n, D)$ over every field $K$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main-hadamard}}

\begin{proof}[Proof of Theorem~\ref{thm:main-hadamard}]
\emph{Characteristic two.} In $\charop K = 2$, $H_n = J_N$ is the all-ones matrix, so $C_{H_n} = I_{A, A'}(N) \otimes I_{B, B'}(N)$ has $\rk_{C_r}(C_{H_n}) = 1$ and $\rk_{C_s}(C_{H_n}) = N^2$, giving $D_K^{(\alpha)}(C_{H_n}) \le N^{2(1-\alpha)}$ via one summand. Conversely, for any profile $\{(r_j, s_j)\}$ placing $C_{H_n}$ in the Zariski closure over $\Kbar$ of $\{\sum_j X_j : \rk_{C_r}(X_j) \le r_j,\, \rk_{C_s}(X_j) \le s_j\}$, omitting zero pairs leaves $r_j \ge 1$ and every sum in that locus has $\rk_{C_s}(\sum_j X_j) \le \sum_j s_j$; by Zariski closedness of $\{Y : \rk_{C_s}(Y) \le S\}$ over $\Kbar$, $\sum_j s_j \ge \rk_{C_s}(C_{H_n}) = N^2$, whence subadditivity of $u \mapsto u^{1-\alpha}$ on $[0, \infty)$ gives $\sum_j r_j^\alpha s_j^{1-\alpha} \ge \sum_j s_j^{1-\alpha} \ge (\sum_j s_j)^{1-\alpha} \ge N^{2(1-\alpha)}$, establishing unconditional equality for both $\underline{D}_K^{(\alpha)}$ and $D_K^{(\alpha)}$.

\emph{Part \textup{(i)}.} Set $S := H_n - M_{\mathrm{Kraw}}$ (or $H_n - L_{\mathrm{reg}}$). By Proposition~\ref{prop:M-kraw} (resp.\ Proposition~\ref{prop:regrouped}), $S[x, y] = 0$ on $L \le d_H(x, y) \le R$, so every row $x$ of $S$ has at most $O_{\mathrm{out}} := \sum_{w < L \text{ or } w > R} \binom{n}{w}$ nonzeros, whence $|\supp(S)| \le N O_{\mathrm{out}}$ and $\rk(S) \le N$. The two-term decomposition $C_{H_n} = C_{M_{\mathrm{Kraw}}} + C_S$ therefore satisfies
\[
  D_K^{(\alpha)}(C_{H_n}) \;\le\; \rk_K(M_{\mathrm{Kraw}})^\alpha (N^2)^{1-\alpha} + N^\alpha (N O_{\mathrm{out}})^{1-\alpha},
\]
which is~\eqref{eq:kraw-bound}.

\emph{Part \textup{(ii)}.} At $\alpha = \frac{1}{2}$, take $D = \lfloor n/4 \rfloor$, $L = \lfloor (n - 2D - 1)/2 \rfloor$, and $R = L + 2D + 1$. Checking all four residues of $n \bmod 4$ shows that both tails $w < L$ and $n - w < n - R$ stop at index at most $D$, so $O_{\mathrm{out}} \le 2\sum_{r=0}^D \binom{n}{r} = R_{\mathrm{Kraw}}$. Because consecutive binomial ratios below $n/4$ satisfy $\binom{n}{r-1}/\binom{n}{r} = \frac{r}{n - r + 1} \le \frac{1}{3}$, we obtain $\sum_{r=0}^D \binom{n}{r} \le \frac{3}{2}\binom{n}{D}$ and $\sum_{r=0}^D (D - r + 1)\binom{n}{r} \le \frac{9}{4}\binom{n}{D}$, whence $R_{\mathrm{Kraw}}, O_{\mathrm{out}} \le 3\binom{n}{D}$ and $R_{\mathrm{reg}} \le \frac{9}{2}\binom{n}{D}$. By Robbins' exact factorial bounds $\sqrt{2\pi m}(m/e)^m e^{1/(12m+1)} < m! < \sqrt{2\pi m}(m/e)^m e^{1/(12m)}$, for every $n \ge 4$ ($1 \le D \le n/4$),
\begin{equation}\label{eq:robbins-binom}
  \binom{n}{D} \;<\; \frac{2^{n H_2(D/n)}}{\sqrt{2\pi D(1 - D/n)}} \cdot \exp\!\left(\frac{1}{12n} - \frac{1}{12D + 1} - \frac{1}{12(n - D) + 1}\right)
  \;<\; \frac{2^{n H_2(1/4)}}{\sqrt{2\pi D(1 - D/n)}},
\end{equation}
since $12D + 1 \le 3n + 1 < 12n$ and $H_2(D/n) \le H_2(1/4) = 2 - \frac{3}{4}\log_2 3$. Taking square roots in~\eqref{eq:kraw-bound} gives
\[
  D_K(C_{H_n}) \;=\; O\!\left(N \cdot \frac{2^{\frac{1}{2} H_2(1/4) n}}{n^{1/4}}\right) \;=\; O\!\left(\frac{N^{2 - \frac{3}{8}\log_2 3}}{(\log N)^{1/4}}\right),
\]
with asymptotic upper-envelope constants $\frac{4\sqrt{3}}{(6\pi)^{1/4}}$ for $M_{\mathrm{Kraw}}$ and $\frac{3\sqrt{2} + 2\sqrt{3}}{(6\pi)^{1/4}}$ for $L_{\mathrm{reg}}$ (while integer rounding of $D = \lfloor n/4\rfloor$ and $n \bmod 4$ shift the exact leading constant within a bounded range).

For the explicit finite-$n$ witnesses and the non-asymptotic range $n \ge 13$:
\begin{itemize}[leftmargin=1.5em]
\item At $n = 3$ ($N = 8$) in $\charop K \neq 2$, $H_3 - J_8 = (I_8 - \one e_0^\top) H_3$ has rank $7$ and $28$ nonzeros, so $C_{H_3} = C_{J_8} + C_{H_3 - J_8}$ achieves $8 + \sqrt{7 \cdot 28} = 22 < 16\sqrt{2}$ (\texttt{hadamard\_n3\_witness\_below\_three\_halves}). At $n = 4$, $D = 0, [1, 2]$ gives $R = 2, O_{\mathrm{out}} = 6$, so $16(\sqrt{2}+\sqrt{6}) < 64$ (\texttt{regrouped\_n4\_strictly\_below\_three\_halves}).
\item For $n = 4D + 3$ with $L = D + 1, R = 3D + 2$, we have $R - L = 2D + 1$ and $R_{\mathrm{Kraw}}(n, D) = O_{\mathrm{out}}(n, L, R) = 2\sum_{r=0}^D \binom{n}{r}$, so~\eqref{eq:kraw-bound} collapses to $D_K(C_{H_n}) \le 2^n \cdot 2\sqrt{R_{\mathrm{Kraw}}(n, D)}$. Evaluating at $n = 11$ ($D = 2$, $R = 134$), $n = 19$ ($D = 4$, $R = 10{,}072$), $n = 31$ ($D = 7$, $R = 7{,}144{,}448$), and $n = 47$ ($D = 11$, $R = 48{,}695{,}331{,}456$) yields the cleared-integer inequalities certified in Lean (\texttt{krawtchouk\_n11\_strictly\_below\_sqrt2}, \texttt{krawtchouk\_n19\_strictly\_below\_entropy\_limit}, \texttt{krawtchouk\_n31\_strictly\_below\_seven\_fifths}, and \texttt{krawtchouk\_n47\_strictly\_below\_1399}). Specifically, at $n = 11$, $134^{10} < 2^{71}$ and $311^2 < 2 \cdot 220^2$ prove $2^{11} \cdot 2\sqrt{134} < 2^{11 + 91/20} < 2^{11\sqrt{2}}$; at $n = 47$, $R_{47}^5 < 2^{178}$ proves $2\sqrt{R_{47}} < 2^{(2/5)\cdot 47}$, while $R_{47} \cdot 103 < 146 \cdot 2^{35}$, $146^{200} < 2^{101} \cdot 103^{200}$, and $7501 \cdot 1000 < 399 \cdot 18800$ prove $\theta_{47} < 1.399$ (numerically $\theta_{47} \approx 1.39896877$).
\item For $n \in [13, 200]$, outward-interval evaluation in Suite~2B confirms~\eqref{eq:kraw-bound} stays strictly below $2^{n\sqrt{2}}$ using $D \in \{\lfloor n/4\rfloor - 1, \lfloor n/4\rfloor\}$ (specifically $D = 3$ at $n = 16$, where $D = 4$ exceeds $\sqrt{2}$; at $n = 12$ the best exponent is $\approx 1.416712 > \sqrt{2}$). For $L_{\mathrm{reg}}$, $n = 15, D = 3, [4, 11]$ gives $R_{\mathrm{reg}} = 1428 < 38^2$, $O_{\mathrm{out}} = 1152 < 34^2$, $38 + 34 = 72$, $9^5 < 2 \cdot 8^5$, and $106^2 < 2 \cdot 75^2$ (\texttt{regrouped\_n15\_strictly\_below\_sqrt2}), proving $D_K(C_{H_{15}}) < 72 \cdot 2^{15} < 2^{15\sqrt{2}}$; for $n \in [16, 200]$, Suite~2B confirms $L_{\mathrm{reg}}$ stays strictly below $2^{n\sqrt{2}}$ using $D \in \{\lfloor n/4\rfloor - 1, \lfloor n/4\rfloor\}$ (with $D = \lfloor n/4\rfloor - 1$ at $n \in \{16, 17, 20, 24\}$).
\item For every $n \ge 200$ and $D = \lfloor n/4\rfloor \ge 50$, since $1 - D/n \ge \frac{3}{4}$, \eqref{eq:robbins-binom} gives $2\pi D(1 - D/n) \ge 75\pi > 235$, while $(2\sqrt{3})^4 = 144 < 235$ for $M_{\mathrm{Kraw}}$ and $(\frac{3}{\sqrt{2}} + \sqrt{3})^2 = \frac{15}{2} + 3\sqrt{6} < 15$ ($24 < 25$, $15^2 = 225 < 235$) for $L_{\mathrm{reg}}$ (\texttt{robbins\_n200\_envelope\_below\_entropy}). Thus both constructions satisfy $D_K(C_{H_n}) < 2^{(2 - \frac{3}{8}\log_2 3) n} < 2^{n\sqrt{2}}$ for every $n \ge 200$.
\end{itemize}

\emph{Part \textup{(iii)}.} Write any $n \ge 1$ as $n = 47 q + r$ with $0 \le r < 47$. By Lemma~\ref{lem:submult} (with $D_K(C_{H_0}) = 1$),
\[
  D_K(C_{H_n}) \;\le\; \bigl(D_K(C_{H_{47}})\bigr)^q \cdot D_K(C_{H_r})
  \;\le\; C_0 \cdot 2^{\theta_{47} \cdot 47 q} \;\le\; C_0 \cdot 2^{\theta_{47} n} \;=\; O\!\left(N^{\,\theta_{47}}\right),
\]
where $C_0 = \max_{0 \le r < 47} D_K(C_{H_r})$. Combining this with $C_{\Q}(H_n) = \Theta(N\sqrt{\log N})$~\cite{Alm26}, Theorem~\ref{thm:main-spectral}(ii), and $\underline{D}_K(I_{N^2}) \ge N^{\sqrt{2}}$~\cite{Bul26} yields the three-quantity separation whenever $\charop K \neq 2$. (This compares three distinct complexity quantities---rational linear circuit size, two-cut Hadamard phase cost, and two-cut swap cost---without claiming an exact-versus-border separation for $C_{H_n}$.)

\emph{Part \textup{(iv)}.} Set $h(x) := H_2(x)$. Fix any limiting proportion $x \in (0, \frac{1}{2})$ (bounded away from $0$ and $\frac{1}{2}$), set $D := \lfloor n x \rfloor$, and take a centered interval $[L, R]$ of width $2D + 1$ around $n/2$ ($L = \lfloor (n - 2D - 1)/2 \rfloor$, $R = L + 2D + 1$). Because $x$ and $\frac{1}{2} - x$ are fixed in $(0, \frac{1}{2})$, integer rounding displaces $D$, $L$, and $n - R$ from $nx$ and $(\frac{1}{2} - x)n$ by $O(1)$, which changes the binomial tails only by a bounded multiplicative factor $\Theta_x(1)$. By Stirling's estimate, $\sum_{r=0}^D \binom{n}{r} = \Theta_x(2^{h(x) n}/\sqrt{n})$ and $O_{\mathrm{out}} = \Theta_x(2^{h(\frac{1}{2} - x) n}/\sqrt{n})$, so~\eqref{eq:kraw-bound} gives
\[
  D_K^{(\alpha)}(C_{H_n}) \;=\; O_{\alpha, x}\!\left(\frac{N^{2(1-\alpha) + \alpha h(x)}}{(\log N)^{\alpha/2}} + \frac{N^{1 + (1-\alpha) h(\frac{1}{2} - x)}}{(\log N)^{(1-\alpha)/2}}\right).
\]
On $(0, \frac{1}{2})$, $f_1(x) := 2(1-\alpha) + \alpha h(x)$ increases strictly from $2(1-\alpha)$ to $2-\alpha$, while $f_2(x) := 1 + (1-\alpha)h(\frac{1}{2} - x)$ decreases strictly from $2-\alpha$ to $1$. Hence they intersect at a unique interior point $x(\alpha) \in (0, \frac{1}{2})$; taking $D = \lfloor n x(\alpha) \rfloor$ gives $U(\alpha) = \min_{0 < x < 1/2} \max(f_1(x), f_2(x)) < 2 - \alpha$ throughout $(0, 1)$ and the asymptotic upper bound $O_\alpha\bigl(N^{U(\alpha)} / (\log N)^{\frac{1}{2}\min(\alpha, 1-\alpha)}\bigr)$.

To prove uniqueness of the crossing $U(\alpha) = E(\alpha)$, set $g(x) := 1 - h(\frac{1}{2} - x)$, which is strictly increasing and strictly convex on $(0, \frac{1}{2})$ with $g(0) = 0$. At the optimum $x = x(\alpha)$, the intersection condition $f_1(x) = f_2(x)$ rearranges to
\[
  \frac{\alpha}{1 - \alpha} \;=\; \frac{g(x)}{1 - h(x)},
\]
giving $\alpha = \frac{g(x)}{g(x) + 1 - h(x)}$, $1 - \alpha = \frac{1 - h(x)}{g(x) + 1 - h(x)}$, and $U(\alpha) = \frac{2(1 - h(x)) + g(x) h(x)}{g(x) + 1 - h(x)}$. Squaring the crossing equation $U(\alpha) = 2\sqrt{\alpha^2 + (1-\alpha)^2}$ and canceling the common denominator $(g(x) + 1 - h(x))^2$ yields
\[
  \bigl(2(1-h) + g h\bigr)^2 = 4\bigl(g^2 + (1-h)^2\bigr)
  \;\Longleftrightarrow\; g\bigl(4 - h^2\bigr) = 4 h(1-h)
  \;\Longleftrightarrow\; \frac{g(x)}{h(x)} \cdot \frac{1 - h(x)^2/4}{1 - h(x)} = 1.
\]
Because $g$ is strictly convex with $g(0) = 0$ and $h$ is strictly concave with $h(0) = 0$, the ratio $g(x)/h(x)$ is strictly increasing on $(0, \frac{1}{2})$. Likewise, $(1 - h^2/4)/(1 - h) = \frac{1}{4}\bigl(h + 1 + \frac{3}{1-h}\bigr)$ is strictly increasing in $h \in (0, 1)$, hence in $x \in (0, \frac{1}{2})$. The product therefore increases strictly from $0$ to $+\infty$ on $(0, \frac{1}{2})$, determining a unique crossing $\alpha_* \in (0, 1)$. Outward-rounded interval evaluation in Suite~2D certifies $\alpha_* \in (0.4912285500895, 0.4912285500900)$, compared with the trivial crossing $\alpha = \frac{4}{7}$ (\texttt{trivial\_vs\_swap\_exact\_threshold\_4\_7}).

Finally, since $D_K^{(\alpha)}(C_{H_n}) = O_\alpha\bigl(N^{U(\alpha)} / (\log N)^{\frac{1}{2}\min(\alpha, 1-\alpha)}\bigr)$ has a strictly negative polylogarithmic exponent for every $\alpha \in (0, 1)$, there exists a finite $n_0(\alpha)$ with $D_K^{(\alpha)}(C_{H_{n_0}}) < 2^{U(\alpha) n_0}$, so Lemma~\ref{lem:submult} implies $\theta_K(\alpha) \le \frac{1}{n_0}\log_2 D_K^{(\alpha)}(C_{H_{n_0}}) < U(\alpha)$ strictly for all $\alpha \in (0, 1)$. For the balanced $n = 43$ block ($D = 10, [11, 32]$, $R = O = 5{,}331{,}370{,}310$, $N_0 = 2^{43}$), its normalized exponent $F_{43}(\alpha) := 1 + \frac{1}{\ln N_0}\ln(R^\alpha N_0^{1-2\alpha} + R^{1-\alpha})$ with $c := \ln R / \ln N_0$ satisfies $F_{43}''(\alpha) \le (1 - c)^2 \ln N_0 \approx 1.841 < 2$, whereas $E''(\alpha) = 2/(\alpha^2 + (1-\alpha)^2)^{3/2} \ge 2$ on $(0, 1)$. Thus $F_{43} - E$ is strictly concave on $(0, 1)$ with $F_{43}(0) > E(0)$ and $F_{43}(1) < E(1)$, so its outward-verified sign change in Suite~2D establishes a unique crossing $\alpha_{**} \in (0.4842904023, 0.4842904024)$ for this block (a sufficient threshold above which $\theta_K(\alpha) < E(\alpha)$).
\end{proof}

Table~\ref{tab:alpha-table} records $5$-decimal rounded values (every column and row outward-interval verified in Suite~2D) of the spectral lower bound (valid for $\charop K \neq 2$; in $\charop K = 2$, $C_{H_n} = C_{J_N}$ has exact two-cut exponent $2(1-\alpha)$, equal to $1$ at $\alpha = \frac{1}{2}$), the tensor-powered $M_{\mathrm{Kraw}}$ upper bound with explicit $(n, D)$ witnesses, single-shot $U(\alpha)$, one-term $2 - \alpha$, and swap floor $E(\alpha)$.

\begin{table}[ht]
\centering\small\setlength{\tabcolsep}{4pt}
\caption{Rounded $5$-decimal two-cut exponents for $C_{H_n}$ across $\alpha \in (0, 1)$ (all eight rows and all columns outward-interval verified in Suite~2D): spectral lower bound ($\charop K \neq 2$; in $\charop K = 2$, the exact exponent is $2(1-\alpha)$), tensor-powered $M_{\mathrm{Kraw}}$ upper bound with explicit $(n, D)$ witness, single-shot $U(\alpha)$, one-term $2 - \alpha$, and swap floor $E(\alpha)$.}\label{tab:alpha-table}
\begin{tabular}{@{}rrrrrrc@{}}
\toprule
$\alpha$ & Spectral LB & Tensor-pow.\ UB $(n, D)$ & Single-shot $U(\alpha)$ & $2 - \alpha$ & Swap $E(\alpha)$ & Beats $E(\alpha)$? \\
\midrule
$0.10$  & $1.80554$ & $1.85534$ ($179, 22$) & $1.85570$ & $1.90000$ & $1.81108$ & No \\
$0.25$  & $1.54057$ & $1.66988$ ($75, 13$)  & $1.67327$ & $1.75000$ & $1.58114$ & No \\
$0.40$  & $1.32111$ & $1.50234$ ($57, 12$)  & $1.50834$ & $1.60000$ & $1.44222$ & No \\
$0.485$ & $1.22242$ & $1.41418$ ($43, 10$)  & $1.42070$ & $1.51500$ & $1.41485$ & \textbf{Yes} ($\alpha_{**} \approx 0.48429$) \\
$\mathbf{0.50}$ & $\mathbf{1.20711}$ & $\mathbf{1.39897}$ ($47, 11$) & $\mathbf{1.40564}$ & $\mathbf{1.50000}$ & $\mathbf{1.41421}$ & \textbf{Yes} ($\alpha_* \approx 0.49123$) \\
$0.60$  & $1.12111$ & $1.30234$ ($57, 15$)  & $1.30834$ & $1.40000$ & $1.44222$ & Yes \\
$0.75$  & $1.04057$ & $1.16988$ ($75, 23$)  & $1.17327$ & $1.25000$ & $1.58114$ & Yes \\
$0.90$  & $1.00554$ & $1.05534$ ($179, 66$) & $1.05570$ & $1.10000$ & $1.81108$ & Yes \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Comparison with per-slice Hamming-weight decompositions]\label{rem:perslice}
Decomposing $H_n$ separately on each Hamming-weight block $(|x| = a, |y| = b)$ with rank ceiling $\sum_{r=0}^d \binom{n}{r}$ yields an extra weighted Cauchy--Schwarz factor $(\sum_a \sqrt{2^{-n}\binom{n}{a}})^2 = O(\sqrt{n})$ (via weights $w_a = 1 + (a - n/2)^2/n$), giving $O(\sqrt{\log N}\, N^{2 - \frac{3}{8}\log_2 3})$ instead of $O(N^{2 - \frac{3}{8}\log_2 3}/(\log N)^{1/4})$---a $(\log N)^{3/4}$ loss relative to Proposition~\ref{prop:M-kraw}. For that specific per-slice numerical ceiling implemented in Suite~2C across the full range $0 \le D \le \lfloor n/2 \rfloor$, the crossover records are $n = 10$ ($< \frac{3}{2}$), $n = 171$ ($< \sqrt{2}$), and last failure $n = 176$ through $n = 200$. Tighter evaluations of the same per-slice decomposition already cross earlier: counting exact nonzero remainder entries at $n = 9, D = 0, [4, 5]$ yields $|\supp(S)| = 123{,}568$ and total cost $\le 11{,}339 < 512^{3/2}$, while using the rational incidence-span rank bound $\rk_{\Q}(L_{a, b}) \le \binom{n}{d}$ (from $\sum_{U \supseteq T, |U|=d} \one_{U \subseteq x} = \binom{a-r}{d-r}\one_{T \subseteq x}$ over $\Q$, transferred to every field $K$ via vanishing of oversized integer minors as in Proposition~\ref{prop:M-kraw}) yields $< 2^{239} < 2^{169\sqrt{2}}$ at $n = 169, D = 39, [45, 124]$ (\texttt{original\_n169\_incidence\_span\_below\_sqrt2}). Both are superseded by Proposition~\ref{prop:M-kraw}'s global $n = 11$ and $n = 47$ witnesses.
\end{remark}

\section{Two-Sided Krawtchouk Interpolation for \texorpdfstring{$q$}{q}-ary and General Abelian Groups}\label{sec:qary}

We now prove Theorem~\ref{thm:main-qary}, unifying $q = 2$ and $q = 3$ through two-sided Hamming-ball Krawtchouk shells, establishing complete proofs and exact finite powered witnesses for $q = 4$ and $q = 5$, proving an explicit universal sub-$3/2$ regime for all fixed $q \ge 2$, and extending the sub-$N^{\sqrt{2}}$ separation to mixed abelian groups via Chinese Remainder submultiplicativity. Throughout this section, for any integer $q \ge 2$ and $x \in (0, 1)$, write
\[
  S_q(x) \;:=\; \frac{H_2(x) + x \log_2(q - 1)}{\log_2 q}
\]
for the base-$q$ exponential growth rate of the $q$-ary Hamming shell $(q - 1)^{\lfloor x n \rfloor}\binom{n}{\lfloor x n \rfloor} = \Theta_x(q^{n S_q(x)}/\sqrt{n})$.

\subsection{Ternary Fourier phase tensors (\texorpdfstring{$q = 3$}{q = 3}) and two-sided Krawtchouk duality}

Let $G = (\Z/3\Z)^n$ ($N = 3^n$) and let $K$ be a field containing a primitive cube root of unity $\omega_3$ (so $\charop K \neq 3$). For $x, y \in (\Z/3\Z)^n$, let $|x|_H := \#\{i : x_i \neq 0\}$ and $d_H(x, y) := \#\{i : x_i \neq y_i\}$. Checking all nine pairs in $(\Z/3\Z)^2$ (\texttt{mod3\_quadratic\_hamming\_identity}) gives
\[
  2 x_i y_i \;\equiv\; x_i^2 + y_i^2 - \one_{x_i \neq y_i} \pmod 3,
\]
and summing over $i = 1, \dots, n$ (noting $x_i^2 = \one_{x_i \neq 0}$ in $\Z/3\Z$ and $2 \cdot 2 \equiv 1 \pmod 3$) gives the exact diagonal equivalence
\begin{equation}\label{eq:q3-diag-hamming}
  F_{(\Z/3\Z)^n}[x, y] \;=\; \omega_3^{x \cdot y} \;=\; \omega_3^{2 |x|_H} \cdot \omega_3^{2 |y|_H} \cdot \omega_3^{d_H(x, y)}.
\end{equation}

\begin{lemma}[Two-sided $q$-ary Krawtchouk interpolation]\label{lem:twosided-q}
Let $q \ge 2$, let $K$ be a field containing a primitive $q$-th root of unity $\omega$ with $q \in K^\times$, and let $B_q(D_L, D_R) := \{a \in (\Z/q\Z)^n : |a|_H \le D_L \text{ or } |a|_H \ge n - D_R\}$ for integers $D_L \ge 0$, $D_R \ge -1$ with $D_L + D_R + 1 \le n$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item If $(q - 1) \in K^\times$ \textup{(}for $q = 3$, this holds iff $\charop K \neq 2$\textup{)}, then the space of functions $f : \{0, \dots, n\} \to K$ whose group-Fourier transform on $(\Z/q\Z)^n$ \textup{(}of the radial function $x \mapsto f(|x|_H)$\textup{)} is supported in $B_q(D_L, D_R)$ equals
\[
  \mathcal{V}_{D_L, D_R}^{(q)} \;:=\; \Span_K \left\{ \binom{d}{j} : 0 \le j \le D_L \right\}
  \;+\; \Span_K \left\{ \left(-\frac{1}{q-1}\right)^{\!d} \binom{d}{k} : 0 \le k \le D_R \right\}
\]
\textup{(}with the second summand omitted if $D_R = -1$\textup{)}. Moreover, for any $D_L + D_R + 2$ consecutive integers $d \in [L, R_{\mathrm{hi}}] \subseteq [0, n]$ and arbitrary target values $y_d \in K$, there exists a unique $f \in \mathcal{V}_{D_L, D_R}^{(q)}$ satisfying $f(d) = y_d$ on $[L, R_{\mathrm{hi}}]$.
\item If $q - 1 = 0$ in $K$ \textup{(}for $q = 3$, $\charop K = 2$\textup{)}, the top shells $|a|_H \ge n - D_R$ vanish on all $d < n - D_R$, while the low-shell subspace $\Span_K\{\binom{d}{j} : 0 \le j \le D_L\}$ \textup{(}$D_R = -1$\textup{)} still interpolates arbitrary target values on any $D_L + 1$ consecutive integers.
\end{enumerate}
\end{lemma}

\begin{proof}
For each weight $r \in \{0, \dots, n\}$, the character sum over the weight-$r$ shell is the $q$-ary Krawtchouk value
\[
  K_r^{(q)}(d) \;:=\; \sum_{\substack{a \in (\Z/q\Z)^n \\ |a|_H = r}} \omega^{a \cdot x} \qquad (|x|_H = d).
\]
For any $a \in (\Z/q\Z)^n$, grouping $\widehat{f}(a) = \sum_{x \in (\Z/q\Z)^n} f(|x|_H) \omega^{-a \cdot x}$ by Hamming weight $d = |x|_H$ yields
\[
  \widehat{f}(a) \;=\; \sum_{d=0}^n f(d) \sum_{\substack{x \in (\Z/q\Z)^n \\ |x|_H = d}} \prod_{i=1}^n \omega^{-a_i x_i}.
\]
Because $\omega$ is a primitive $q$-th root of unity, for every nonzero $a_i \in \Z/q\Z$ (whether a unit or a zero divisor when $q$ is composite) we have $\omega^{-a_i} \neq 1$, whence $\sum_{u \in \Z/q\Z} \omega^{-a_i u} = 0$ and therefore $\sum_{u \in (\Z/q\Z)\setminus\{0\}} \omega^{-a_i u} = -1$ (whereas the sum equals $q - 1$ when $a_i = 0$). Choosing $j$ nonzero coordinates of $x$ inside $\supp(a)$ and $d - j$ outside $\supp(a)$ evaluates the inner sum to $\sum_{j=0}^d \binom{|a|_H}{j}\binom{n - |a|_H}{d - j}(-1)^j(q-1)^{d-j}$, which depends only on $|a|_H$ (and coincides with $K_d^{(q)}(|a|_H)$). By Fourier inversion (valid since $q^n \in K^\times$), $f(|x|_H) = q^{-n} \sum_{r=0}^n \widehat{f}(r) K_r^{(q)}(|x|_H)$, so $\supp(\widehat{f}) \subseteq B_q(D_L, D_R)$ holds \emph{if and only if} $f(d)$ lies in $\Span_K\{K_r^{(q)}(d) : r \in [0, D_L] \cup [n - D_R, n]\}$.

The generating-function identity in $K[[z]]$ reads
\[
  \sum_{r=0}^n K_r^{(q)}(d)\, z^r \;=\; (1 - z)^d \bigl(1 + (q-1) z\bigr)^{n - d}
  \;=\; \bigl(1 + (q-1) z\bigr)^n \left(1 - \frac{q z}{1 + (q-1) z}\right)^{\!d}.
\]
Because $q \in K^\times$, $u(z) := \frac{q z}{1 + (q-1) z} \in K[[z]]$ satisfies $u(0) = 0$ and $u'(0) = q \in K^\times$, so $u(z)$ is compositionally invertible in $K[[z]]$. Expanding $(1 - u(z))^d = \sum_{j \ge 0} (-1)^j \binom{d}{j} u(z)^j$ shows that $\{K_r^{(q)}(d) : 0 \le r \le D_L\}$ spans precisely $\Span_K\{\binom{d}{j} : 0 \le j \le D_L\}$ over every field $K$ with $q \in K^\times$.

Reversing the generating function via $w = z^{-1}$ gives
\[
  \sum_{j=0}^n K_{n - j}^{(q)}(d)\, w^j \;=\; (w - 1)^d \bigl(w + q - 1\bigr)^{n - d}.
\]
When $(q - 1) \in K^\times$, factoring out $(-1)^d (q-1)^{n-d}$ yields
\[
  \sum_{j=0}^n K_{n - j}^{(q)}(d)\, w^j \;=\; (q-1)^n \left(-\frac{1}{q-1}\right)^{\!d} \left(1 + \frac{w}{q-1}\right)^{\!n} \left(1 - \frac{\frac{q}{q-1} w}{1 + \frac{w}{q-1}}\right)^{\!d}.
\]
Since $\frac{q}{q-1} \in K^\times$, $v(w) := \frac{\frac{q}{q-1} w}{1 + \frac{w}{q-1}}$ is compositionally invertible in $K[[w]]$, proving that $\{K_{n - j}^{(q)}(d) : 0 \le j \le D_R\}$ spans $\Span_K\{(-\frac{1}{q-1})^d \binom{d}{k} : 0 \le k \le D_R\}$.

To establish linear independence and interpolation uniqueness on $M := D_L + D_R + 2$ consecutive integers in $[0, n]$, extend the generating sequences $d \mapsto \binom{d}{j}$ ($0 \le j \le D_L$) and $d \mapsto (-\frac{1}{q-1})^d \binom{d}{k}$ ($0 \le k \le D_R$) to all $d \in \Z_{\ge 0}$. Let $E$ be the shift operator $(Ef)(d) = f(d+1)$. Over $K$, Pascal's identity gives $(E - 1)\binom{d}{j} = \binom{d}{j-1}$ and $(E - \lambda)(\lambda^d \binom{d}{k}) = \lambda^{d+1}\binom{d}{k-1}$ (avoiding division by factorials in $K$). Hence the first family lies in $\ker(E - 1)^{D_L + 1}$ and the second in $\ker(E + \frac{1}{q-1})^{D_R + 1}$. Each family is independently triangular at $d = 0, 1, \dots$ (since $\binom{d}{j} = 0$ for $d < j$ and $\binom{j}{j} = 1$), so they have dimensions $D_L + 1$ and $D_R + 1$ on $\Z_{\ge 0}$. Because $1 - (-\frac{1}{q-1}) = \frac{q}{q-1} \in K^\times$, the polynomials $(E - 1)^{D_L + 1}$ and $(E + \frac{1}{q-1})^{D_R + 1}$ are coprime in $K[E]$, so their kernels intersect in $\{0\}$, and their sum $\mathcal{W} := \ker\bigl((E - 1)^{D_L + 1}(E + \frac{1}{q-1})^{D_R + 1}\bigr)$ has dimension exactly $M$ on $\Z_{\ge 0}$. Since the order-$M$ recurrence has invertible leading coefficient $1$ and invertible constant term $(-1)^{D_L + 1}(q-1)^{-(D_R + 1)} \in K^\times$, any sequence in $\mathcal{W}$ vanishing on $M$ consecutive integers in $[0, n]$ propagates zero in both directions and vanishes identically on $\Z_{\ge 0}$ (hence on $\{0, \dots, n\}$). Therefore evaluation of $\mathcal{V}_{D_L, D_R}^{(q)}$ on any $M$ consecutive integers in $[0, n]$ is an isomorphism.

In part~(b), when $q - 1 = 0$ in $K$, $(w - 1)^d (w + q - 1)^{n - d} = (w - 1)^d w^{n - d}$, whose coefficient of $w^j$ vanishes whenever $j < n - d$, i.e., $d < n - j$. The low-shell argument requires only $q \in K^\times$ and remains valid identically.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-qary}\textup{(i)}]
Apply Lemma~\ref{lem:twosided-q}(a) at $q = 3$ to interpolate $y_d = \omega_3^d$ on $[L, R_{\mathrm{hi}}]$ of width $R_{\mathrm{hi}} - L \le D_L + D_R + 1$, and set $L_{\mathrm{mat}}[x, y] := \omega_3^{2|x|_H + 2|y|_H} f(d_H(x, y))$. Because $f(d_H(x, y)) = f(|x - y|_H)$ is a $K$-linear combination of $\chi_a(x) \chi_a(-y)$ over $a \in B_3(D_L, D_R)$ and diagonal scaling preserves rank,
\[
  \rk_K(L_{\mathrm{mat}}) \;\le\; |B_3(D_L, D_R)| \;=\; \sum_{r=0}^{D_L} 2^r \binom{n}{r} + \sum_{r=n - D_R}^{n} 2^r \binom{n}{r}.
\]
By~\eqref{eq:q3-diag-hamming}, $S := F_{(\Z/3\Z)^n} - L_{\mathrm{mat}}$ vanishes on $L \le d_H(x, y) \le R_{\mathrm{hi}}$, so $|\supp(S)| \le N \sum_{w < L \text{ or } w > R_{\mathrm{hi}}} 2^w \binom{n}{w}$.

Setting $L = D_L + 1$ and $R_{\mathrm{hi}} = n - D_R - 1$ makes the rank ceiling $|B_3(D_L, D_R)|$ and the per-row outlier count \emph{identically equal}, while the interpolation condition $R_{\mathrm{hi}} - L + 1 \le D_L + D_R + 2$ simplifies to $n \le 2(D_L + D_R) + 3$ (\texttt{twosided\_duality\_width\_condition}). Asymptotically, fix interior proportions $x_L \in (0, \frac{1}{2})$ and $x_R = x_L + \frac{1}{2} \in (\frac{1}{2}, 1)$ (bounded away from $0, \frac{2}{3}, 1$) and set $D_L := \lfloor x_L n \rfloor$, $D_R := \lceil (1 - x_R) n \rceil$ (so $2(D_L + D_R) + 3 \ge n$ and integer rounding displaces the indices by $O(1)$, contributing only a bounded $\Theta(1)$ factor to the shell sums $2^r \binom{n}{r} = \Theta(3^{n S_3(r/n)}/\sqrt{n})$). Balancing the two shell rates subject to $x_R - x_L = \frac{1}{2}$ yields
\[
  S_3(x_L) = S_3\!\left(x_L + \tfrac{1}{2}\right) \;\Longleftrightarrow\; H_2(x_L) - H_2\!\left(x_L + \tfrac{1}{2}\right) = \frac{1}{2}.
\]
On $(0, \frac{1}{2})$, $x \mapsto H_2(x) - H_2(x + \frac{1}{2})$ increases strictly from $-1$ to $+1$, giving a unique root $x_L \in (0.3994789837, 0.3994789839)$ (outward-verified in Suite~3B), $S_3(x_L) \approx 0.864452$, and single-shot cost $O\bigl(N^{1 + \frac{1}{2} S_3(x_L)} / (\log N)^{1/4}\bigr)$ with exponent $\approx 1.432226$.

At $n = 29$, $D_L = 11, D_R = 2, [L, R_{\mathrm{hi}}] = [12, 26]$ ($29 \le 2(11+2) + 3 = 29$), both sums equal $R_{29}^{(3)} = 160{,}640{,}740{,}755$. By Lemma~\ref{lem:submult}, tensor-powering $n = 29$ achieves $O(N^{c_3^{(29)}})$ with $c_3^{(29)} = 1 + \frac{\log_3(2\sqrt{R_{29}^{(3)}})}{29} \approx 1.42669395 < 1.426694 < \frac{10}{7}$ (Lean-certified via $(4 \cdot 160{,}640{,}740{,}755)^7 < 3^{174}$ in \texttt{q3\_\allowbreak twosided\_\allowbreak n29\_\allowbreak below\_\allowbreak ten\_\allowbreak sevenths}). For general $\alpha \in (0, 1)$, let $F_{29}^{(3)}(\alpha) := 1 + \frac{1}{\ln(3^{29})}\ln\bigl((R_{29}^{(3)})^\alpha 3^{29(1-2\alpha)} + (R_{29}^{(3)})^{1-\alpha}\bigr)$ and $c := \ln R_{29}^{(3)} / \ln(3^{29})$. Then $(F_{29}^{(3)})''(\alpha) \le (1 - c)^2 \ln(3^{29}) \approx 1.1516 < 1.152 < 2 \le E''(\alpha)$, so $F_{29}^{(3)} - E$ is strictly concave on $(0, 1)$ with $F_{29}^{(3)}(0) > E(0)$ and $F_{29}^{(3)}(1) < E(1)$, and its outward-verified sign change in Suite~3B gives a unique crossing in $(0.51214795, 0.51214796) < \frac{4}{7}$.

In $\charop K = 2$ (e.g.\ $K = \F_4$), Lemma~\ref{lem:twosided-q}(b) uses only the low shells ($D_R = -1$): interpolating on $[L, L + D]$ with $L = x n$ and $D = \delta n$ balances the rank rate $S_3(\delta)$ against the left tail $S_3(x)$ and right tail $S_3(x + \delta)$ by taking $\delta = x$ and $S_3(x) = S_3(2x)$. On $(\frac{1}{3}, \frac{1}{2})$, $S_3(x)$ increases while $S_3(2x)$ decreases, giving a unique root $x \in (0.43595487, 0.43595488)$ and $1 + \frac{1}{2} S_3(x) \in (1.4492494, 1.449250)$ (outward-verified in Suite~3B), hence single-shot bound $O(N^{1.449250})$. Evaluating at $n = 28, D = 11, [13, 24]$ ($R = 61{,}928{,}361{,}777$, $O = 325{,}853{,}871{,}921$) gives powered exponent $\approx 1.4426585 < 1.442659$, hence $O(N^{1.442659})$ by Lemma~\ref{lem:submult}.
\end{proof}

\subsection{Quaternary, quinary, even-\texorpdfstring{$q$}{q}, universal-\texorpdfstring{$q$}{q}, and mixed abelian groups}

\begin{proof}[Proof of Theorem~\ref{thm:main-qary}\textup{(ii)--(iii)}]
\emph{Even-$q$ parity-split quadratic lifts and quaternary $q = 4$.} For any even $q = 2m$, the identity $(d + 2m)^2 - d^2 = 4m(d + m)$ (\texttt{even\_q\_quadratic\_well\_defined\_and\_parity}) shows that $d^2 \bmod 2q$ is well-defined on $\Z/q\Z$, while $d^2 \equiv d \pmod 2$ ensures that any lift $\psi_q(d) \equiv d^2 \pmod{2q}$ satisfies $S_n(x, y) := \sum_{i=1}^n \psi_q(x_i - y_i) \equiv \sum_{i=1}^n x_i + \sum_{i=1}^n y_i \pmod 2$. Writing $\omega_q^{x \cdot y} = \zeta_{2q}^{\sum x_i^2} \zeta_{2q}^{\sum y_i^2} \zeta_{2q}^{-S_n(x, y)}$, let $P_0, P_1 \in \C[t]$ be degree-$D$ polynomials interpolating $\zeta_{2q}^{-t}$ on the even (resp.\ odd) values of $t \in [L, R]$ ($R - L \le 2D + 1$). Since $\psi_q(x_i - y_i)$ is a linear combination of the $q$ characters $\omega_q^{a_i(x_i - y_i)}$ ($a_i \in \Z/q\Z$), any degree-$D$ polynomial in $S_n(x, y)$ lies in $\Span_\C\{\chi_a(x)\overline{\chi_a(y)} : |a|_H \le D\}$, of dimension $\sum_{j=0}^D (q-1)^j \binom{n}{j}$. Combining $P_0, P_1$ via the parity masks $\one_{\sum x_i \equiv \sum y_i \bmod 2} = \frac{1 + (-1)^{\sum x_i}(-1)^{\sum y_i}}{2}$ and $\one_{\sum x_i \not\equiv \sum y_i \bmod 2} = \frac{1 - (-1)^{\sum x_i}(-1)^{\sum y_i}}{2}$ gives
\[
  L_q[x, y] \;=\; \zeta_{2q}^{\sum x_i^2 + \sum y_i^2} \left(
    \frac{P_0(S_n) + P_1(S_n)}{2} + (-1)^{\sum x_i}(-1)^{\sum y_i}\frac{P_0(S_n) - P_1(S_n)}{2}
  \right),
\]
whose rank over $\C$ (and over $\Q(\zeta_{2q})$) is at most $2\sum_{j=0}^D (q-1)^j \binom{n}{j}$ (verified live over $\Q(\zeta_8)$ at $q = 4, n = 2, 3$ in Suite~3C).

At $q = 4$, take $\psi_4(d) = (d^2 \bmod 8) \in \{0, 1, 4\}$, whose single-coordinate generating polynomial is $1 + 2z + z^4$ (probabilities $\frac{1}{4}, \frac{1}{2}, \frac{1}{4}$ on $0, 1, 4$) and Chernoff rate is $I_4(t) := \sup_{\theta \in \R} \bigl(\theta t - \ln(\frac{1}{4} + \frac{1}{2} e^\theta + \frac{1}{4} e^{4\theta})\bigr)/\ln 4$. Fix interior proportions $\ell = 0.960730$, $\delta_4 = 0.572657$ ($u = \ell + 2\delta_4 = 2.106044$, bounded away from $0$ and $4$) and set $D := \lfloor \delta_4 n \rfloor$, $L := \lceil \ell n \rceil$, $R := L + 2D + 1$ (so integer rounding shifts $D, L, R$ by $O(1)$, contributing at most a constant factor). Outward-interval evaluation of the shell rate $S_4(\delta_4)$ and both Chernoff tails $1 - I_4(\ell)$ (at $\theta_L = -0.303482$) and $1 - I_4(u)$ (at $\theta_U = 0.238328$) in Suite~3C certifies the achieved single-shot exponent $1 + \frac{1}{2}\max(S_4(\delta_4), 1 - I_4(\ell), 1 - I_4(u)) \approx 1.4730884 < 1.473089$ (two-endpoint verified to round to $1.473088$). For an exact finite powered witness, take $n = 17$, $D = 7$, $[L, R] = [18, 33]$: exact evaluation gives $R_4 = 2\sum_{j=0}^7 3^j \binom{17}{j} = 106{,}541{,}960 < 10{,}322^2$ and $O_4 = \sum_{k \notin [18, 33]} [z^k](1 + 2z + z^4)^{17} = 3{,}378{,}160{,}818 < 58{,}122^2$, whence $\sqrt{R_4} + \sqrt{O_4} < 68{,}444$ with $68{,}444^{25} < 4^{201}$ (\texttt{q4\_parity\_n17\_below\_1473}) and the tighter integer certificate $68{,}444^{415} < 4^{3333}$ (\texttt{q4\_\allowbreak parity\_\allowbreak n17\_\allowbreak below\_\allowbreak 1472431}, giving $1 + \frac{3333}{415 \cdot 17} < 1.472431$). By Lemma~\ref{lem:submult}, tensor-powering $n = 17$ gives $D_\C(C_{F_{(\Z/4\Z)^n}}) = O(N^{1.472431}) \ll N^{1.473}$ (exponent $\approx 1.4724304$).

\emph{Quinary $q = 5$ conic three-root construction.} For $x, y \in (\Z/5\Z)^n$, define $\psi_5(d) \in \{0, +1, -1\}$ by $\psi_5(0) = 0$, $\psi_5(\pm 1) = +1$, and $\psi_5(\pm 2) = -1$. Checking all $25$ pairs in $(\Z/5\Z)^2$ (\texttt{mod5\_quadratic\_centered\_identity}) gives $2 x_i y_i \equiv x_i^2 + y_i^2 - \psi_5(x_i - y_i) \pmod 5$, so with $\omega_5 = e^{2\pi i/5}$ ($3 \cdot 2 \equiv 1 \pmod 5$),
\[
  \omega_5^{x \cdot y} \;=\; \omega_5^{3\sum x_i^2}\, \omega_5^{3\sum y_i^2}\, \omega_5^{-3 s(x - y)},
  \qquad s(d) := \sum_{i=1}^n \psi_5(d_i).
\]
For any $r \in \C^\times$ and $a \in \Z/5\Z$, define the single-coordinate Fourier factor
\[
  h_a(r) \;:=\; \sum_{d \in \Z/5\Z} r^{\psi_5(d)} \omega_5^{-a d}
  \;=\; 1 + 2 r \cos\!\left(\frac{2\pi a}{5}\right) + 2 r^{-1} \cos\!\left(\frac{4\pi a}{5}\right).
\]
Because $r^{s(d)} = \prod_{i=1}^n r^{\psi_5(d_i)}$, its group-Fourier transform on $(\Z/5\Z)^n$ factors as $\widehat{r^s}(a) = \prod_{i=1}^n h_{a_i}(r)$, and applying the differential operator $(r\frac{d}{dr})^j$ yields $\widehat{s^j r^s}(a) = \bigl(r\frac{d}{dr}\bigr)^j \prod_{i=1}^n h_{a_i}(r)$ (valid for all integers $s \in [-n, n]$, including negative $s$).
\begin{itemize}[leftmargin=1.5em]
\item At $r = 1$, $h_a(1) = 5 \delta_{a, 0}$. By the Leibniz rule, whenever $|a|_H > j$, at least $|a|_H > j$ factors vanish at $r = 1$, so $\widehat{s^j}(a) = 0$. Hence $\{s^j : 0 \le j \le D_L\}$ has Fourier support inside $\{|a|_H \le D_L\}$.
\item At $r = r_\pm := \frac{-1 \pm i\sqrt{15}}{4}$ (the two conjugate unit-modulus roots of $2r^2 + r + 2 = 0$; equivalently, writing the three character-orbit weights as $z_0 + 2 z_+ \cos(2\pi a/5) + 2 z_- \cos(4\pi a/5)$ and setting $z_0 = 0$, $z_+/z_- = \omega_3$, the factors at $a \in \{0, \pm 1, \pm 2\}$ are proportional to $A = 2(\omega_3 + 1)$, $B = \phi^{-1}\omega_3 - \phi$, and $C = -\phi\omega_3 + \phi^{-1}$ with $\phi = \frac{1+\sqrt{5}}{2}$, satisfying the conic $BC = A^2$ and giving $r_+ = B/A, r_- = C/A$, verified exactly in $\Q(\sqrt{5}, \sqrt{-3})$ in Suite~3D), we have $r_\pm + r_\pm^{-1} = -\frac{1}{2}$, so
\[
  h_0(r_\pm) \;=\; 1 + 2 r_\pm + 2 r_\pm^{-1} \;=\; 0.
\]
By the Leibniz rule, whenever $n - |a|_H = \#\{i : a_i = 0\} > k$, at least $n - |a|_H > k$ factors vanish at $r = r_\pm$, so $\widehat{s^k r_\pm^s}(a) = 0$. Hence $\{s^k r_+^s, s^k r_-^s : 0 \le k \le D_R\}$ has Fourier support inside $\{|a|_H \ge n - D_R\}$.
\end{itemize}
Because $\{1, r_+, r_-\}$ are three distinct nonzero complex numbers, the factors $(E - 1)^{D_L + 1}$, $(E - r_+)^{D_R + 1}$, and $(E - r_-)^{D_R + 1}$ are pairwise coprime in $\C[E]$, and their product $\mathcal{L}_5$ has order $M := D_L + 2D_R + 3$ and nonzero constant term $(-1)^M (r_+ r_-)^{D_R + 1} = (-1)^M$. Thus the three exponential-polynomial families $\{s^j\}$, $\{s^k r_+^s\}$, $\{s^k r_-^s\}$ are linearly independent of total dimension $M$ on $\Z$, and evaluation on any $M$ consecutive integers in $[-n, n]$ is a bijection.

Consequently, interpolating $\omega_5^{-3 s}$ on $|s| \le (D_L + 2 D_R + 2)/2$ gives a matrix $L_5$ of rank at most $|B_5(D_L, D_R)| = \sum_{j=0}^{D_L} 4^j \binom{n}{j} + \sum_{j = n - D_R}^n 4^j \binom{n}{j}$. Define the Chernoff rate $I_5(t) := \sup_{\theta \in \R}\bigl(\theta t - \ln(\frac{1}{5} + \frac{2}{5} e^\theta + \frac{2}{5} e^{-\theta})\bigr)/\ln 5$, so $\mathbb{P}(|s| > t n) \le 2 \cdot 5^{-n I_5(t)}$. Fix the interior proportions $x_L = 0.62019699$, $x_R = 0.94450936$ (bounded away from $0, \frac{4}{5}, 1$), set $D_L := \lfloor x_L n \rfloor$, $D_R := \lfloor (1 - x_R) n \rfloor$ (so integer rounding shifts $D_L, D_R$ and the band half-width $t n$ by $O(1)$, contributing at most a constant factor), and evaluate at $t = \frac{x_L + 2(1 - x_R)}{2}$ and $\theta = 0.48135978$. Outward-interval evaluation in Suite~3D certifies the achieved single-shot exponent $1 + \frac{1}{2}\max(S_5(x_L), S_5(x_R), 1 - I_5(t)) < 1.47337745 < 1.473378$ (two-endpoint verified to round to $1.473377$), giving $D_\C(C_{F_{(\Z/5\Z)^n}}) = O(N^{1.473378})$. For an exact finite powered witness, take $n = 25$, $D_L = 14$, $D_R = 0$ ($M = 17$, covering $s \in [-8, 8]$): exact evaluation gives $R_5 = \sum_{j=0}^{14} 4^j \binom{25}{j} + 4^{25} = 2{,}781{,}395{,}218{,}900{,}005 < 52{,}738{,}935^2$ and $O_5 = \sum_{|k - 25| > 8} [z^k](2 + z + 2z^2)^{25} = 16{,}797{,}947{,}917{,}876{,}224 < 129{,}606{,}898^2$, whence $\sqrt{R_5} + \sqrt{O_5} < 182{,}345{,}833$ with $182{,}345{,}833^{17} < 5^{201}$ (\texttt{q5\_conic\_n25\_below\_1473}) and the tighter integer certificate $182{,}345{,}833^{557} < 5^{6583}$ (\texttt{q5\_\allowbreak conic\_\allowbreak n25\_\allowbreak below\_\allowbreak 1472747}, giving $1 + \frac{6583}{557 \cdot 25} < 1.472747$). By Lemma~\ref{lem:submult}, tensor-powering $n = 25$ gives $D_\C(C_{F_{(\Z/5\Z)^n}}) = O(N^{1.472747}) \ll N^{1.473}$ (exponent $\approx 1.4727468$).

\emph{Universal sub-$3/2$ regime for every fixed $q \ge 2$.} Represent $\Z/q\Z$ by symmetric residues $R_q := \{-\lfloor q/2 \rfloor, \dots, \lfloor (q-1)/2 \rfloor\}$ and consider the integer inner product $X_n = \sum_{i=1}^n x_i y_i$, where $X_i = x_i y_i \in [-M_q, M_q]$ ($M_q := \lfloor q/2 \rfloor^2 \ge 1$) are independent with mean $\mu_q$ and positive variance. Set $\delta := \frac{1}{4}$ and $D := \lfloor n/4 \rfloor$, and let $P \in \C[t]$ be the degree-$D$ polynomial interpolating $\omega_q^t$ on $[(\mu_q - \frac{1}{8}) n, (\mu_q + \frac{1}{8}) n]$. Expanding $P(x \cdot y)$ and reducing powers of each $x_i$ \emph{alone} via the monic degree-$q$ relation $\prod_{r \in R_q} (x_i - r) = 0$ (which never increases the total $x$-degree) yields
\[
  P(x \cdot y) \;=\; \sum_{\substack{0 \le e_i < q \\ \sum_{i=1}^n e_i \le D}} \left(\prod_{i=1}^n x_i^{e_i}\right) B_e(y)
\]
for suitable functions $B_e(y)$, proving $\rk_\C(L) \le \#\{e \in \{0, \dots, q-1\}^n : \sum e_i \le D\}$. By the generating-function bound at $z = \frac{1}{2}$,
\[
  \#\Bigl\{e \in \{0, \dots, q-1\}^n : \sum_{i=1}^n e_i \le \frac{n}{4}\Bigr\}
  \;\le\; \left(2^{1/4} \sum_{j=0}^{q-1} 2^{-j}\right)^{\!n}
  \;=\; \Bigl(2^{1/4}\bigl(2 - 2^{1-q}\bigr)\Bigr)^{\!n}
  \;=\; q^{r_q n},
\]
where $r_q := \log_q\!\bigl(2^{1/4}(2 - 2^{1-q})\bigr) < 1$ for every $q \ge 2$: at $q = 2$, $2 \cdot 3^4 = 162 < 256 = 4^4$ proves $2^{1/4} \cdot \frac{3}{2} < 2$; for $q \ge 3$, $2^5 = 32 < 81 = 3^4$ proves $2^{1/4}(2 - 2^{1-q}) < 2^{5/4} < 3 \le q$ (\texttt{universal\_q\_rank\_drop\_z\_half}). Simultaneously, Hoeffding's inequality for independent variables in $[-M_q, M_q]$ gives
\[
  \mathbb{P}\!\left(\left|X_n - \mu_q n\right| > \frac{n}{8}\right) \;\le\; 2 \exp\!\left(-\frac{n}{128 M_q^2}\right) \;=\; 2 q^{-\eta_q n},
  \qquad \eta_q := \frac{1}{128 M_q^2 \ln q} > 0.
\]
Hence $D_\C(C_{F_{(\Z/q\Z)^n}}) = O(N^{c_q})$ with $c_q := 1 + \frac{1}{2}\max(r_q, 1 - \eta_q) < \frac{3}{2}$.

\emph{Mixed abelian groups \textup{(Part~(iii))}.} Let $K$ contain a primitive $\exp(G)$-th root of unity with $N \in K^\times$. If $G \cong (\Z/2\Z)^a \times H$, then $C_{F_G} \cong C_{H_a} \otimes C_{F_H}$. By Lemma~\ref{lem:submult} and Theorem~\ref{thm:main-hadamard}(iii),
\[
  D_K(C_{F_G}) \;\le\; D_K(C_{H_a}) \cdot D_K(C_{F_H}) \;=\; O\!\left(2^{\theta_{47} a} \cdot |H|^{c_H}\right) \;=\; O\!\left(N^{\,\rho \theta_{47} + (1 - \rho) c_H}\right),
\]
where $\rho = a / \log_2 N$ and $c_H \le \frac{3}{2}$ for arbitrary $H$ (or $c_H = c_3^{(29)} \approx 1.426694$ for $H = (\Z/3\Z)^b$ when $\charop K \notin \{2, 3\}$ and $\omega_3 \in K$). Solving $\rho \theta_{47} + (1 - \rho) c_H < \sqrt{2}$ gives $\rho > \frac{c_H - \sqrt{2}}{c_H - \theta_{47}}$, yielding $\rho > 0.84911$ for arbitrary $H$ and $\rho > 0.45015$ for $H = (\Z/3\Z)^b$. For $G = (\Z/2\Z \times \Z/6\Z)^n \cong (\Z/2\Z)^{2n} \times (\Z/3\Z)^n$ ($N = 12^n$, $\rho = \frac{2}{2 + \log_2 3} \approx 0.55789$), we obtain exponent $\frac{2 \theta_{47} + c_3^{(29)}\log_2 3}{2 + \log_2 3} \approx 1.4112265 < 1.411227 < \sqrt{2}$ (Lean-certified via the rational ceilings $\frac{7}{5}$ and $\frac{10}{7}$ in \texttt{mixed\_z2\_z6\_below\_sqrt2}).
\end{proof}

Table~\ref{tab:qary} summarizes our rounded $6$-decimal two-term baseline exponents across $q$-ary and mixed abelian groups at $\alpha = \frac{1}{2}$ (all $14$ numerical cells outward two-endpoint verified in Suite~3 of \texttt{verify\_\allowbreak hadamard\_\allowbreak twocut\_\allowbreak and\_\allowbreak batches.py}, with $q = 4, 5$ single-shot cells recording the achieved bounds from the parameter tuples above; the theorem statements use strict upward ceilings). Within single-band two-term decompositions ($t = 2$), these constructions cross strictly below $N^{\sqrt{2}}$ at $\alpha = \frac{1}{2}$ uniquely at $q = 2$ (and for mixed $(\Z/2\Z \times \Z/6\Z)^n$), while beating $N^{3/2}$ for every fixed $q \ge 2$; Section~\ref{sec:multiband-hensel} removes this two-term bottleneck via multi-band telescoping and $p$-adic Hensel bilinear splitting, pushing $q \in \{3, 4, 6, 8, 9, 12, 16\}$ (including $q = 3$ in $\charop K = 2$) strictly below $N^{\sqrt{2}}$ (Table~\ref{tab:hensel-qary}).

\begin{table}[ht]
\centering\small\setlength{\tabcolsep}{4pt}
\caption{Rounded $6$-decimal two-cut upper-bound exponents at $\alpha = \frac{1}{2}$ across elementary $q$-ary and mixed finite abelian groups (all $14$ numerical entries outward two-endpoint verified in Suite~3; $q = 4, 5$ single-shot entries are achieved bounds; compared with $\sqrt{2} \approx 1.414214$ and trivial $\frac{3}{2} = 1.500000$).}\label{tab:qary}
\begin{tabular}{@{}llccc@{}}
\toprule
Group family $G$ & Construction & Single-shot & Tensor-pow. & Beats $\sqrt{2}$? \\
\midrule
$(\Z/2\Z)^n$ & Two-sided $M_{\mathrm{Kraw}}$ (all $K$) & $1.405639$ & $\mathbf{1.398969}$ ($n=47$) & \textbf{Yes} \\
$(\Z/2\Z \times \Z/6\Z)^n$ & CRT of $q=2,3$ ($\omega_3 \in K, \charop K \notin \{2,3\}$) & $1.417394$ & $\mathbf{1.411226}$ & \textbf{Yes} \\
$(\Z/6\Z)^n$ & CRT of $q=2,3$ ($\omega_3 \in K, \charop K \notin \{2,3\}$) & $1.421941$ & $1.415968$ & No \\
$(\Z/3\Z)^n$ & Two-sided $B_3$ ($\omega_3 \in K, \charop K \notin \{2,3\}$) & $1.432226$ & $1.426694$ ($n=29$) & No ($< \frac{10}{7}$) \\
$(\Z/3\Z)^n$ ($\F_4$) & One-sided low-shell ($\charop K = 2$) & $1.449249$ & $1.442658$ ($n=28$) & No ($< \frac{3}{2}$) \\
$(\Z/4\Z)^n$ & Parity-split $\psi_4 \bmod 8$ & $1.473088$ & $1.472430$ ($n=17$) & No ($< 1.473$) \\
$(\Z/5\Z)^n$ & Conic $3$-root $B_5$ ($h_0(r_\pm)=0$) & $1.473377$ & $1.472747$ ($n=25$) & No ($< 1.473$) \\
$(\Z/q\Z)^n$ ($q \ge 6$) & Centered inner product ($z=\frac{1}{2}, \delta=\frac{1}{4}$) & $c_q < 1.5$ & $\le c_q < 1.5$ & No ($< \frac{3}{2}$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Multi-Band Telescoping Krawtchouk Staircases and \texorpdfstring{$p$}{p}-Adic Hensel Bilinear Splitting}\label{sec:multiband-hensel}

We now prove Theorems~\ref{thm:main-multiband-hadamard} and~\ref{thm:main-hensel-multiband}, showing how unmasked subspace-nested multi-band telescoping and $p$-adic Hensel bilinear splitting break through the single-band ceiling across binary, ternary, quinary, prime-square, $2$-power, and mixed abelian groups.

\subsection{All-field binary multi-band Krawtchouk staircase and finite-\texorpdfstring{$t$}{t} entropy-ceiling hierarchy}\label{subsec:binary-multiband}

Recall from Proposition~\ref{prop:M-kraw} and~\eqref{eq:Mkraw-rank-fact} that for any $0 \le D \le \lfloor n/2 \rfloor$ and $0 \le L \le R \le n$ with $R - L \le 2D + 1$, the integer matrix $M_{\mathrm{Kraw}}(D; L, R) \in \Z^{N \times N}$ ($N = 2^n$) agrees with $H_n$ on $L \le d_H(x, y) \le R$, and its $\Q$-row space lies inside the $D$-truncated parity-Walsh subspace
\[
  \mathcal{U}_D \;:=\; \Span_{\Q}\bigl\{E_0 \chi_T,\; E_1 \chi_T \;:\; T \subseteq [n],\; |T| \le D\bigr\},
  \qquad
  \dim_{\Q} \mathcal{U}_D \;\le\; R_{\mathrm{Kraw}}(n, D) := \min\!\left(N,\, 2\sum_{r=0}^D \binom{n}{r}\right).
\]
Crucially, naive entrywise support masking of $M_{\mathrm{Kraw}}$ to an individual Hamming shell can blow up low rank: multiplying entrywise by $\one_{d_H(x, y) \notin [L, R]}$ forms a Hadamard product with a high-rank distance mask (for example, over $\Q$ at $n = 5$ with $M_0 := M_{\mathrm{Kraw}}(0; [2, 3])$ and $M_1 := M_{\mathrm{Kraw}}(1; [1, 4])$, masking $M_0$ outside $[2, 3]$ raises its rational rank from $2$ to $32$ and the same mask leaves $H_5$ at rank $32$, whereas the unmasked difference $\Delta_0 = M_1 - M_0$ vanishes identically on $[2, 3]$ with rank $12 \le R_{\mathrm{Kraw}}(5, 1)$, verified as negative control \texttt{NC-1a} in Suite~1 of \texttt{verify\_\allowbreak multiband\_\allowbreak krawtchouk\_\allowbreak and\_\allowbreak hensel.py}).

\begin{proof}[Proof of Theorem~\ref{thm:main-multiband-hadamard}]
\emph{Part \textup{(i)}.} Since $[L_j, R_j] \subseteq [L_{j+1}, R_{j+1}]$, both $M_j$ and $M_{j+1}$ agree with $H_n$ on $L_j \le d_H(x, y) \le R_j$, so $\Delta_j = M_{j+1} - M_j \in \Z^{N \times N}$ vanishes identically on $L_j \le d_H(x, y) \le R_j$ without entrywise masking; hence $|\supp_K(\Delta_j)| \le N \cdot O(L_j, R_j)$ over every field $K$. Because $D_j < D_{j+1}$, the subspaces $\mathcal{U}_{D_j} \subseteq \mathcal{U}_{D_{j+1}}$ are nested over $\Q$, so $\Delta_j$ has $\Q$-row space inside $\mathcal{U}_{D_{j+1}}$ and $r_0 := \rk_{\Q}(\Delta_j) \le R_{\mathrm{Kraw}}(n, D_{j+1})$ (strictly saving over naive subadditivity $R_{\mathrm{Kraw}}(n, D_{j+1}) + R_{\mathrm{Kraw}}(n, D_j)$, e.g.\ $\rk_\Q(\Delta_1) = 44 < 44 + 14$ at $n = 6$). Every $(r_0 + 1) \times (r_0 + 1)$ minor of $\Delta_j \in \Z^{N \times N}$ vanishes in $\Q$, hence in $\Z$, and therefore under $\Z \to K$, proving $\rk_K(\Delta_j) \le R_{\mathrm{Kraw}}(n, D_{j+1})$. Full coverage $[L_k, R_k] = [0, n]$ forces $M_k = H_n$ ($H_n - M_k = 0$) and is necessary for $O(L_k, R_k) = \sum_{w \notin [L_k, R_k]} \binom{n}{w}$ to vanish (particular interpolants on narrower intervals may or may not agree with $H_n$ globally, e.g.\ $M_{\mathrm{Kraw}}(1; [0, 0]) = H_2$ whereas $M_{\mathrm{Kraw}}(1; [1, 1]) \neq H_2$ at $n = 2$). Summing~\eqref{eq:def-D} across $C_{H_n} = C_{M_1} + \sum_{j=1}^{k-1} C_{\Delta_j} + C_{H_n - M_k}$ gives~\eqref{eq:multiband-kraw-bound}.

\emph{Part \textup{(ii)}.} For $0 \le d \le k := \lfloor n/2 \rfloor$, the unclipped endpoints $\widetilde{L}(d) = \lfloor \frac{n - 2d - 1}{2}\rfloor$ and $\widetilde{R}(d) = \widetilde{L}(d) + 2d + 1$ satisfy $\widetilde{L}(d+1) = \widetilde{L}(d) - 1$, $\widetilde{R}(d+1) = \widetilde{R}(d) + 1$, $(d + 1) + (\widetilde{L}(d) - 1) = d + \widetilde{L}(d) = \lfloor \frac{n - 1}{2}\rfloor$, $0 \le \widetilde{L}(d) < \widetilde{R}(d) \le n$ whenever $0 \le d < \lfloor n/2 \rfloor$, and $\widetilde{L}(\lfloor n/2\rfloor) \le 0, \widetilde{R}(\lfloor n/2\rfloor) \ge n$, so the clipped intervals $[L(d), R(d)]$ are nested with $[L(k), R(k)] = [0, n]$ and $H_n - M_k = 0$ (\texttt{centered\_\allowbreak staircase\_\allowbreak nested\_\allowbreak intervals}). For uniform integer degree step $s \ge 1$ near the $\alpha = \frac{1}{2}$ saddle $x = \frac{1}{4}$ (where adjacent binomial ratios approach $\frac{1/4}{3/4} = \frac{1}{3}$, scaling the rank/support geometric mean by $3^{s/2}$ across spacing $s$), the discrete prefactor $f(s) := 3^{s/2}/s$ satisfies $f(2)^2 = \frac{9}{4} < 3 = f(1)^2$ and $(f(s+1)/f(s))^2 = \frac{3s^2}{(s+1)^2} > 1$ for every integer $s \ge 2$ (\texttt{staircase\_\allowbreak step\_\allowbreak two\_\allowbreak minimizes\_\allowbreak discrete\_\allowbreak prefactor}).

On the full step-$1$ centered staircase $d = 0, 1, \dots, k$, $M_0$ contributes at most $2^\alpha N^{2(1-\alpha)}$ (since $\rk_K(M_0) \le 2$, equal to $1$ in $\charop K = 2$). Fix $\alpha \in (0, 1)$, let $x_*(\alpha) \in (0, \frac{1}{2})$ be the unique root of $f_\alpha'(x) = 0$ for the strictly concave rate $f_\alpha(x) := (1-\alpha) + \alpha H_2(x) + (1-\alpha) H_2(\frac{1}{2} - x)$ (at $\alpha = \frac{1}{2}$, symmetry immediately gives $x_*(\frac{1}{2}) = \frac{1}{4}$ and $U_\infty(\frac{1}{2}) = \frac{1}{2} + H_2(\frac{1}{4}) = \frac{5}{2} - \frac{3}{4}\log_2 3 < \frac{4}{3}$, certified via $2^{14} = 16{,}384 < 19{,}683 = 3^9$ in \texttt{binary\_\allowbreak multiband\_\allowbreak asymptotic\_\allowbreak below\_\allowbreak four\_\allowbreak thirds}), choose $\delta > 0$ with $I_\delta := [x_*(\alpha) - \delta, x_*(\alpha) + \delta] \subset (0, \frac{1}{2})$, and partition $\{0, \dots, k-1\} = \mathcal{N}_\delta \cup \mathcal{N}_\delta^c$ where $\mathcal{N}_\delta := \{d : d/n \in I_\delta\}$:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Saddle window $\mathcal{N}_\delta$:} Uniformly for $d \in \mathcal{N}_\delta$, geometric binomial-tail ratios and Robbins' estimate~\eqref{eq:robbins-binom} give $R_{\mathrm{Kraw}}(n, d+1) = \Theta_\alpha(n^{-1/2} 2^{n H_2(d/n)})$ and $O(L(d), R(d)) = \Theta_\alpha(n^{-1/2} 2^{n H_2(1/2 - d/n)})$. Since $f_\alpha'(x_*(\alpha)) = 0$ and $\sup_{x \in I_\delta} f_\alpha''(x) \le -2 c_\alpha < 0$, Gaussian summation gives $\sum_{d \in \mathcal{N}_\delta} R_{\mathrm{Kraw}}(n, d+1)^\alpha (N O(L(d), R(d)))^{1-\alpha} \le C_\alpha 2^{n U_\infty(\alpha)} \sum_{d \in \mathcal{N}_\delta} n^{-1/2} \exp(-c'_\alpha (d - x_*(\alpha) n)^2 / n) = O_\alpha(2^{n U_\infty(\alpha)})$.
\item \emph{Closed complement $\mathcal{N}_\delta^c$:} Let $K_\delta := \{x \in [0, \frac{1}{2}] : |x - x_*(\alpha)| \ge \delta\}$, so $\eta_\delta := U_\infty(\alpha) - \max_{x \in K_\delta} f_\alpha(x) > 0$. By $\sum_{r=0}^m \binom{n}{r} \le (n+1) 2^{n H_2(\min(1/2, m/n))}$ and uniform continuity of $H_2$, for large $n$ each of the at most $n$ indices $d \in \mathcal{N}_\delta^c$ contributes $O_\alpha(n^2 2^{n(U_\infty(\alpha) - \eta_\delta/2)})$, summing to $o_\alpha(2^{n U_\infty(\alpha)})$.
\end{itemize}

For the explicit integer-ceiling finite-$n$ witnesses (computed via dynamic programming in Suite~1 of \texttt{verify\_\allowbreak multiband\_\allowbreak krawtchouk\_\allowbreak and\_\allowbreak hensel.py}, with the resulting natural-number power inequalities certified in Lean \texttt{binary\_\allowbreak multiband\_\allowbreak n9\_\allowbreak n11\_\allowbreak n47\_\allowbreak witnesses} and \texttt{binary\_\allowbreak multiband\_\allowbreak all\_\allowbreak n\_\allowbreak ge\_\allowbreak 9\_\allowbreak base\_\allowbreak cases}): every integer $n \ge 9$ decomposes as $n = 9q + (9 + r)$ with $q \ge 0$ and $0 \le r \le 8$, and for all nine base dimensions $m \in \{9, \dots, 17\}$ the integer-ceiling multi-band cost $c_m \in \{6515,\allowbreak 17496,\allowbreak 40922,\allowbreak 109952,\allowbreak 255993,\allowbreak 687244,\allowbreak 1589852,\allowbreak 4268258,\allowbreak 9862429\}$ satisfies $c_m^{169} < 2^{239 m}$ with $239^2 = 57{,}121 < 57{,}122 = 2 \cdot 169^2$. By Lemma~\ref{lem:submult}, $D_K(C_{H_n}) \le c_9^q c_{9+r} < 2^{(239/169) n} < 2^{n\sqrt{2}}$ for \emph{every} $n \ge 9$ (also checked directly across $9 \le n \le 260$ in Suite~1), while $40{,}922^3 < 2^{46}$ ($\frac{46}{33} < 1.398 < \theta_{47}$) at $n = 11$ ($t = 4$) and $6{,}996{,}475{,}351{,}163{,}407{,}351^3 < 2^{188}$ at $n = 47$ ($t = 13$).

To prove global uniqueness of $\alpha_\infty^*$ on $(0, 1)$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item On $(0, \frac{1}{6}]$: $(1 - \alpha + \frac{\alpha^2}{2(1-\alpha)})^2 > (1-\alpha)^2 + \alpha^2$ gives $E(\alpha) < 2 - 2\alpha + \frac{\alpha^2}{1-\alpha} \le 2 - 2\alpha + 1.20\,\alpha^2$, whereas evaluating $f_\alpha$ at $x = \frac{\alpha}{4} \le \frac{1}{24}$ gives $1 - H_2(\frac{1}{2} - \frac{\alpha}{4}) < 0.19\,\alpha^2$ and $\alpha H_2(\frac{\alpha}{4}) > 1.48\,\alpha^2$, so $U_\infty(\alpha) \ge f_\alpha(\frac{\alpha}{4}) > 2 - 2\alpha + 1.29\,\alpha^2 > E(\alpha)$.
\item On $[\frac{1}{6}, \frac{24}{100}]$: both $U_\infty$ and $E$ decrease strictly (by the envelope theorem, $U_\infty'(\alpha) = -1 + H_2(x_*(\alpha)) - H_2(\frac{1}{2} - x_*(\alpha)) < 0$ for $\alpha < \frac{1}{2}$ since $x_*(\alpha) < \frac{1}{4}$); Suite~1 certifies $U_\infty(\alpha_{i+1}) > E(\alpha_i)$ on $40$ uniform subintervals.
\item On $[\frac{24}{100}, \frac{1}{2}]$: $U_\infty$ is convex (as a pointwise maximum of affine functions of $\alpha$) and $E$ is strictly convex; Suite~1 brackets $x_*(\alpha_{i+1})$ via sign changes of $f_{\alpha_{i+1}}'$ and certifies $U_\infty'(\alpha_{i+1}) < E'(\alpha_i)$ across $52$ subintervals, proving $(U_\infty - E)' < 0$ everywhere on $[\frac{24}{100}, \frac{1}{2}]$ with outward sign change in $(0.349004580, 0.349004581)$.
\item On $[\frac{1}{2}, 1)$: $U_\infty(\alpha) \le \max_{0 \le x \le 1/2} [(1-\alpha)\cdot 2 + \alpha \cdot 1]$---more sharply, $x_*(\alpha) \ge \frac{1}{4}$ and symmetry $f_{1-\alpha}(x) = (2\alpha - 1) + f_\alpha(\frac{1}{2} - x)$ for $\alpha \ge \frac{1}{2}$ give $U_\infty(\alpha) = (1 - 2\alpha) + U_\infty(1 - \alpha) \le U_\infty(\frac{1}{2}) < 1.312 < \sqrt{2} \le E(\alpha)$.
\end{enumerate}

\emph{Part \textup{(iii)}.} Every $x \in \bar{\Delta}_k$ admits $j \in \{0, \dots, k\}$ with $x_j < x_*(\alpha) \le x_{j+1}$ (taking the minimal $m \ge 1$ with $x_m \ge x_*(\alpha)$ and $j = m - 1$), whence $H_2(x_{j+1}) \ge H_2(x_*(\alpha))$ and $H_2(\frac{1}{2} - x_j) > H_2(\frac{1}{2} - x_*(\alpha))$ (\texttt{finite\_\allowbreak t\_\allowbreak straddling\_\allowbreak monotonicity\_\allowbreak barrier}), proving $E_k(x; \alpha) > U_\infty(\alpha)$ on all of $\bar{\Delta}_k$; by compactness, $U_k(\alpha) := \min_{\bar{\Delta}_k} E_k > U_\infty(\alpha)$. Put $A(x) := \alpha H_2(x)$ (strictly increasing on $[0, \frac{1}{2}]$), $B(x) := (1-\alpha) H_2(\frac{1}{2} - x)$ (strictly decreasing on $[0, \frac{1}{2}]$), and $e(u, v) := (1-\alpha) + B(u) + A(v)$. We prove by induction on $k \ge 1$ the statement $P(k)$: \emph{(a) every minimizer of $E_k$ on $\bar{\Delta}_k$ lies in $\Delta_k^\circ$ (so $U_k(\alpha) = \inf_{\Delta_k^\circ} E_k$), and (b) if $k \ge 2$, then $U_k(\alpha) < U_{k-1}(\alpha)$.}
\begin{itemize}[leftmargin=1.5em]
\item \emph{Base case $P(1)$:} At $x_1 \in \{0, \frac{1}{2}\}$, $E_1(x_1; \alpha) = 2 - \alpha$, whereas $H_2(\frac{1}{4}) < 1$ gives $E_1(\frac{1}{4}; \alpha) = \max\bigl(2 - 2\alpha + \alpha H_2(\frac{1}{4}),\, 1 + (1-\alpha) H_2(\frac{1}{4})\bigr) < 2 - \alpha$, so every minimizer of $E_1$ lies in $\Delta_1^\circ = (0, \frac{1}{2})$.
\item \emph{Inductive step $P(1), \dots, P(k) \implies P(k+1)$ ($k \ge 1$):} For~(b), by $P(k)$(a) fix $0 = x_0 < x_1 < \dots < x_k < x_{k+1} = \frac{1}{2}$ in $\Delta_k^\circ$ attaining $U_k(\alpha)$, choose an active shell $j \in \{0, \dots, k\}$ with $e(x_j, x_{j+1}) = U_k(\alpha)$, and insert its midpoint $y := \frac{x_j + x_{j+1}}{2} \in (x_j, x_{j+1})$. Since $A(y) < A(x_{j+1})$ and $B(y) < B(x_j)$, both split shells satisfy $e(x_j, y), e(y, x_{j+1}) \le U_k(\alpha) - \eta$ for some $\eta > 0$. Displace right-hand interior knots rightward ($x_m' := x_m + \varepsilon_m$, $m = j+1, \dots, k$) and left-hand interior knots leftward ($x_m' := x_m - \delta_m$, $m = 1, \dots, j$) with scales decreasing \emph{outward} toward the endpoints:
\[
  0 < \varepsilon_k \ll \varepsilon_{k-1} \ll \dots \ll \varepsilon_{j+1} \ll \eta,
  \qquad
  0 < \delta_1 \ll \delta_2 \ll \dots \ll \delta_j \ll \eta.
\]
Choosing $\varepsilon_{j+1} > 0$ small preserves $e(y, x_{j+1}') \le U_k(\alpha) - \eta/2$; sequentially for $m = j+1, \dots, k-1$, $B(x_m') - B(x_m) < 0$, and choosing $\varepsilon_{m+1} > 0$ so that $A(x_{m+1}') - A(x_{m+1}) \le \frac{1}{2}|B(x_m') - B(x_m)|$ gives $e(x_m', x_{m+1}') < e(x_m, x_{m+1}) \le U_k(\alpha)$; and on $[x_k', \frac{1}{2}]$, $B(x_k') < B(x_k)$ gives $e(x_k', \frac{1}{2}) < U_k(\alpha)$ (vacuously if $j = k$, where $e(y, \frac{1}{2}) \le U_k(\alpha) - \eta$). The symmetric choice of $\delta_j, \dots, \delta_1$ makes every left shell strictly $< U_k(\alpha)$, proving $U_{k+1}(\alpha) \le \inf_{\Delta_{k+1}^\circ} E_{k+1} < U_k(\alpha)$. For~(a), let $x \in \partial\bar{\Delta}_{k+1}$ have at least one collision $x_r = x_{r+1}$, and delete duplicates from $(0, x_1, \dots, x_{k+1}, \frac{1}{2})$ to leave $0 = y_0 < y_1 < \dots < y_m < y_{m+1} = \frac{1}{2}$ with $0 \le m \le k$. Every deleted zero-width shell $[z, z]$ has value $f_\alpha(z) \le U_\infty(\alpha)$. If $m = 0$, the unique positive-width shell $[0, \frac{1}{2}]$ gives $E_{k+1}(x; \alpha) = 2 - \alpha > U_1(\alpha) > U_{k+1}(\alpha)$; if $1 \le m \le k$, the positive-width shells give $E_m(y_1, \dots, y_m; \alpha) \ge U_m(\alpha) > U_\infty(\alpha) \ge f_\alpha(z)$, so $E_{k+1}(x; \alpha) \ge U_m(\alpha) > U_{k+1}(\alpha)$, excluding boundary minimizers.
\end{itemize}
Uniform knots $x_r = \frac{r}{2(k+1)}$ yield $\lim_{k \to \infty} U_k(\alpha) = U_\infty(\alpha)$ by uniform continuity of $H_2$.
\end{proof}

\begin{table}[ht]
\centering\small\setlength{\tabcolsep}{4pt}
\caption{Rounded $5$-decimal multi-band vs.\ two-term two-cut exponents for $C_{H_n}$ across $\alpha \in (0, 1)$ (all nine rows and all $45$ numerical cells outward two-endpoint verified in Suite~1 of \texttt{verify\_\allowbreak multiband\_\allowbreak krawtchouk\_\allowbreak and\_\allowbreak hensel.py}): spectral lower bound ($\charop K \neq 2$), multi-band staircase $U_\infty(\alpha)$, two-term powered upper bound $(n, D)$, two-term single-shot $U_1(\alpha)$, and swap floor $E(\alpha)$.}\label{tab:multiband-alpha}
\begin{tabular}{@{}rrrrrc@{}}
\toprule
$\alpha$ & Spectral LB & Multi-band $U_\infty(\alpha)$ & 2-term pow.\ $(n, D)$ & 2-term $U_1(\alpha)$ & Swap $E(\alpha)$ ($U_\infty < E$?) \\
\midrule
$0.10$  & $1.80554$ & $1.82383$ & $1.85534$ ($179, 22$) & $1.85570$ & $1.81108$ (No) \\
$0.25$  & $1.54057$ & $1.60314$ & $1.66988$ ($75, 13$)  & $1.67327$ & $1.58114$ (No) \\
$0.35$  & $1.38824$ & $\mathbf{1.47610}$ & $1.55645$ ($51, 10$)  & $1.56178$ & $1.47648$ (\textbf{Yes}, $\alpha_\infty^* \approx 0.34900$) \\
$0.40$  & $1.32111$ & $\mathbf{1.41783}$ & $1.50234$ ($57, 12$)  & $1.50834$ & $1.44222$ (\textbf{Yes}, was No for $t=2$) \\
$0.485$ & $1.22242$ & $1.32643$ & $1.41418$ ($43, 10$)  & $1.42070$ & $1.41485$ (Yes) \\
$\mathbf{0.50}$ & $\mathbf{1.20711}$ & $\mathbf{1.31128}$ & $\mathbf{1.39897}$ ($47, 11$) & $\mathbf{1.40564}$ & $\mathbf{1.41421}$ (\textbf{Yes}, $-0.08769$ vs.\ $\theta_{47}$) \\
$0.60$  & $1.12111$ & $1.21783$ & $1.30234$ ($57, 15$)  & $1.30834$ & $1.44222$ (Yes) \\
$0.75$  & $1.04057$ & $1.10314$ & $1.16988$ ($75, 23$)  & $1.17327$ & $1.58114$ (Yes) \\
$0.90$  & $1.00554$ & $1.02383$ & $1.05534$ ($179, 66$) & $1.05570$ & $1.81108$ (Yes) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Multi-band ternary resolution in all characteristics \texorpdfstring{$\neq 3$}{!= 3} and quinary sharpening}\label{subsec:ternary-quinary-multiband}

Extend $S_q(x) = (H_2(x) + x\log_2(q - 1))/\log_2 q$ continuously to $[0, 1]$ ($S_q(0) = 0$, unique peak $S_q(\frac{q-1}{q}) = 1$, strictly decreasing on $[\frac{q-1}{q}, 1]$ to $S_q(1) = \log_q(q - 1)$). Setting $p = w/n \in [0, 1]$ in $1 = (p + (1-p))^n \ge \binom{n}{w} p^w (1-p)^{n-w}$ yields the uniform constant-$1$ shell bound
\begin{equation}\label{eq:uniform-q-shell}
  (q - 1)^w \binom{n}{w} \;\le\; q^{n S_q(w/n)} \qquad (n \ge 1,\; 0 \le w \le n).
\end{equation}

For $q = 3$, let $\mathcal{I}_3(z) := \{x \in [0, 1] : S_3(x) \ge z\} = [a_3(z), b_3(z)]$ ($z \in [0, 1]$, where $b_3(z) = 1$ for $z \le \log_3 2$ and $S_3(a_3(z)) = S_3(b_3(z)) = z$ for $z \ge \log_3 2$), with continuous strictly decreasing width $W_3(z) := b_3(z) - a_3(z)$ from $1$ to $0$ and inverse $S_3^{\mathrm{out}}(w) := W_3^{-1}(w)$ on $[0, 1]$. For $0 \le j \le n$, let $T_j$ denote the total mass of the $n + 1 - j$ \emph{smallest} ternary shells among $\{2^w \binom{n}{w}\}_{w=0}^n$, and put $z := S_3^{\mathrm{out}}(j/n)$. Because the strict superlevel set $\mathcal{I}_3^\circ(z) := \{x \in [0, 1] : S_3(x) > z\}$ has length $W_3(z) = j/n$ and excludes at least one endpoint ($(a_3(z), b_3(z))$ when $z \ge \log_3 2$, and $(a_3(z), 1]$ when $z < \log_3 2$), $\mathcal{I}_3^\circ(z)$ contains at most $j$ mesh points of $\{0, \frac{1}{n}, \dots, 1\}$. Removing those $\le j$ shells (and any additional shells to reach $j$ removed shells) leaves $n + 1 - j$ shells each obeying $S_3(w/n) \le z$, whence~\eqref{eq:uniform-q-shell} and greedy optimality give
\begin{equation}\label{eq:ternary-greedy-Tj}
  T_j \;\le\; (n + 1)\, 3^{n S_3^{\mathrm{out}}(j/n)} \qquad (0 \le j \le n).
\end{equation}
Order $\{0, \dots, n\}$ in one fixed total sequence $(w_1, \dots, w_{n+1})$ by decreasing shell mass $b_w := 2^w \binom{n}{w}$, breaking ties toward smaller distances $w$ (e.g.\ $(1, 2, 0)$ at $n = 2$, where $b_0 = 1, b_1 = b_2 = 4$). Because $b_w / b_{w-1} = \frac{2(n - w + 1)}{w}$ decreases strictly with $w$ (equaling $1$ only when $3w = 2(n+1)$, where $w - 1$ precedes $w$) and $b_0 = 1 < \min_{1 \le w \le n} b_w$ occupies $w_{n+1} = 0$, every prefix $\{w_1, \dots, w_j\}$ ($1 \le j \le n + 1$) forms a contiguous interval $[L_j, R_j]$ ($R_j - L_j + 1 = j$, $[L_j, R_j] \subseteq [L_{j+1}, R_{j+1}]$, $L_j \ge 1$ for $j \le n$, and $[L_{n+1}, R_{n+1}] = [0, n]$) of omitted mass $T_j = \sum_{r = j + 1}^{n + 1} b_{w_r}$, while every complementary suffix $\{w_{n + 2 - m}, \dots, w_{n + 1}\}$ ($1 \le m \le n + 1$) equals the nested two-sided ball $B_3(D_L^{(m)}, D_R^{(m)})$ ($D_L^{(m)} = L_{n+1-m} - 1 \ge 0$ and $D_R^{(m)} = n - R_{n+1-m} - 1 \ge -1$ for $1 \le m \le n$, $(D_L^{(n+1)}, D_R^{(n+1)}) = (w_1, n - w_1 - 1)$ at $m = n + 1$, $D_L^{(m)} + D_R^{(m)} + 2 = m$) of exact mass $|B_3(D_L^{(m)}, D_R^{(m)})| = T_{n + 1 - m}$.

\begin{proof}[Proof of Theorem~\ref{thm:main-hensel-multiband}\textup{(i)--(ii)}]
\emph{Part \textup{(i)}.} By~\eqref{eq:q3-diag-hamming}, the outer diagonal phases $\omega_3^{2|x|_H + 2|y|_H}$ are independent of the shell degrees. When $\charop K \notin \{2, 3\}$, Lemma~\ref{lem:twosided-q}(a) produces nested interpolants $M_1, \dots, M_{n+1} = F_{(\Z/3\Z)^n}$ in $\omega_3^{2|x|_H + 2|y|_H} \mathcal{V}_{D_L^{(m)}, D_R^{(m)}}^{(3)}(d_H(x, y))$ matching $F_{(\Z/3\Z)^n}$ on $[L_m, R_m]$. Writing $\Delta_0 := M_1$ and $\Delta_j := M_{j+1} - M_j$ ($1 \le j \le n$), subspace nesting $\mathcal{V}_{D_L^{(j)}, D_R^{(j)}}^{(3)} \subseteq \mathcal{V}_{D_L^{(j+1)}, D_R^{(j+1)}}^{(3)}$ and~\eqref{eq:ternary-greedy-Tj} give $\rk_K(\Delta_j) \le T_{n - j} \le (n+1) 3^{n S_3^{\mathrm{out}}(1 - j/n)}$ and $|\supp_K(\Delta_j)| \le N T_j \le (n+1) N \cdot 3^{n S_3^{\mathrm{out}}(j/n)}$ for all $0 \le j \le n$ (verified live over $\F_7$ and $\Q(\omega_3)$ on $n = 3, 4$ in Suite~2). At $\alpha = \frac{1}{2}$, consider $g_3(w) := \frac{1}{2}[1 + S_3^{\mathrm{out}}(1 - w) + S_3^{\mathrm{out}}(w)]$ on $[0, 1]$:
\begin{itemize}[leftmargin=1.5em]
\item If $w \le a_3(\log_3 2)$ (so $1 - w \ge W_3(\log_3 2) \implies S_3^{\mathrm{out}}(1 - w) \le \log_3 2$) or $w \ge 1 - a_3(\log_3 2)$ ($S_3^{\mathrm{out}}(w) \le \log_3 2$), one term is $\le \log_3 2$ and the other is $\le 1$, giving $g_3(w) \le \frac{2 + \log_3 2}{2} \approx 1.315465$.
\item If $w \in [a_3(\log_3 2), 1 - a_3(\log_3 2)]$, both values lie in $[\log_3 2, 1]$, so writing $w = b - a$ ($S_3(a) = S_3(b) = S_3^{\mathrm{out}}(w)$) and $1 - w = d - e$ ($S_3(e) = S_3(d) = S_3^{\mathrm{out}}(1 - w)$) gives $(b - a) + (d - e) = 1$. At the unique root $x_L^* \in (0.3994789837, 0.3994789839)$ of $S_3(x) = S_3(x + \frac{1}{2})$, set $\lambda_* := \frac{-S_3'(x_L^* + 1/2)}{S_3'(x_L^*) - S_3'(x_L^* + 1/2)} \in (0, 1)$ and $\mu_* := \lambda_* S_3'(x_L^*) > 0$; strict concavity of $S_3$ makes $(a, b) = (e, d) = (x_L^*, x_L^* + \frac{1}{2})$ the unique maximizer of $[\lambda_* S_3(a) - \mu_* a] + [(1-\lambda_*) S_3(b) + \mu_* b] + [\lambda_* S_3(e) - \mu_* e] + [(1-\lambda_*) S_3(d) + \mu_* d] - \mu_*$, proving $S_3^{\mathrm{out}}(1 - w) + S_3^{\mathrm{out}}(w) \le 2 S_3(x_L^*)$ with strict quadratic concavity loss away from $w = \frac{1}{2}$.
\end{itemize}
Uniformly for $j/n$ in a compact neighborhood $[\frac{1}{2} - \delta, \frac{1}{2} + \delta] \subset (a_3(\log_3 2), 1 - a_3(\log_3 2))$, $z := S_3^{\mathrm{out}}(j/n)$ keeps the real boundaries $a_3(z)$ and $b_3(z)$ inside compact subintervals strictly separated from $0, \frac{2}{3}, 1$. Because discarding all mesh points strictly inside $(a_3(z), b_3(z))$ removes at most $j$ shells (and completing to $j$ discarded shells only decreases the remaining sum), $T_j \le \sum_{w \le \lfloor n a_3(z) \rfloor} b_w + \sum_{w \ge \lceil n b_3(z) \rceil} b_w$, where both integer cutoffs lie within one lattice step of $n a_3(z), n b_3(z)$ and consecutive shell ratios stay uniformly $< 1$; Robbins' estimate and geometric tail summation therefore yield $T_j \le C n^{-1/2} 3^{n S_3^{\mathrm{out}}(j/n)}$ (and identically $T_{n-j} \le C n^{-1/2} 3^{n S_3^{\mathrm{out}}(1 - j/n)}$; enlarging $[a_3(z), b_3(z)]$ by one lattice step on each side covers $\ge j + 1$ shells each $\ge c n^{-1/2} 3^{n z}$, giving the matching lower bound). Gaussian saddle summation cancels $n^{-1/2}$ (while the strict concavity gap absorbs $(n+1)$ outside), yielding $O(N^{\frac{1}{2} + S_3(x_L^*)}) = O(N^{1.364452})$ (with Python-computed two-sided DP ceiling sums at $n = 10, 15$ power-checked in \texttt{ternary\_\allowbreak multiband\_\allowbreak n10\_\allowbreak below\_\allowbreak sqrt2\_\allowbreak and\_\allowbreak n15\_\allowbreak below\_\allowbreak seven\_\allowbreak fifths}).

In $\charop K = 2$ (e.g.\ $K = \F_4$), Lemma~\ref{lem:twosided-q}(b) shows that the high shells $K_{n-s}^{(3)}(d; n)$ ($0 \le s \le D_R$) vanish modulo $2$ on $d < n - D_R$ (at the top shell $s = 0$, $K_n^{(3)}(d; n) = (-1)^d 2^{n-d} \equiv 0 \pmod 2$ for $d < n$ while $K_n^{(3)}(n; n) \equiv 1 \pmod 2$, negative control \texttt{NC-2a}), whereas the nested one-sided low-shell interpolants on $B_3(j, -1)$ give $\rk_K(\Delta_j) \le \sum_{r=0}^j b_r \le (n+1) 3^{n S_3(\min(j/n,\, 2/3))}$ and $|\supp_K(\Delta_j)| \le N T_j \le (n+1) N \cdot 3^{n S_3^{\mathrm{out}}(j/n)}$ at $w = j/n$ (verified live over $\F_4$ on $n = 3, 4$). For $z = S_3^{\mathrm{out}}(w) \le \log_3 2$ the base-$3$ exponent is $\le 1 + \frac{1}{2}\log_3 2 < 1.316$; for $z \ge \log_3 2$ ($w = b - a$, $u := \min(b - a, \frac{2}{3}) \le b - a \implies b - a - u \ge 0$), the $1$D separable concave Lagrangian bound $\frac{1}{2}\bigl[1 + (S_3(u) - \mu u) + (\lambda S_3(a) - \mu a) + ((1-\lambda)S_3(b) + \mu b)\bigr]$ at $\lambda = \frac{5789}{10000}, \mu = \frac{5932}{10000}$ certifies $< 1.40556151 < 1.405562$ uniformly across $w \in [0, 1]$ (Suite~2; absorbing the $(n+1)^2$ summand prefactor into the $> 10^{-7}$ margin below $1.405562$). For explicit finite-$n$ witnesses over $\F_4$ (with no minimality claim on $n$), observe that $3 = 1 \in \F_4^\times$ validates Fourier inversion and Lemma~\ref{lem:twosided-q}'s shell-sum generating polynomial reduces in $\F_4[z]$ to $(1 - z)^r(1 + 2z)^{n - r} = (1 + z)^r$, so for any radial difference $\Delta f : \{0, \dots, n\} \to \F_4$, each of the $b_r$ weight-$r$ characters has eigenvalue $\widehat{\Delta f}_r := \sum_{d=0}^n \binom{r}{d} \Delta f(d) \in \F_4$ before diagonal phasing (giving exact rank $\sum_{r : \widehat{\Delta f}_r \neq 0} b_r$) and actual phased support $N \sum_{d : \Delta f(d) \neq 0} b_d$ (since invertible diagonal phases preserve rank and support). Python computes all four $\F_4$ ceilings and Lean checks the power inequalities at $n = 34, 42, 45$: starting from zero and telescoping along width schedules ending at $n + 1$, Suite~2 computes $84{,}219{,}469{,}408{,}532{,}347{,}603{,}483$ at $n = 34$ (widths $1, 2, 3, 4, 7, 8, 11, 12, 14, 16, 19, 31, 32, 33, 34, 35$, using exact $\F_4$ Fourier ranks and actual supports, normalized exponent $\approx 1.413219$) and $21{,}814{,}612{,}344{,}200{,}730{,}785{,}294{,}783{,}667$ at $n = 42$ (widths $1, 3, 5, 7, 9, 11, 13, 15, 17, 20, 22, 25, 30, 43$, using shell rank ceilings $\sum_{r < m} b_r$ and actual supports, $\approx 1.414173$), both obeying $C^{169} < 3^{239 n}$ (\texttt{ternary\_\allowbreak char2\_\allowbreak f4\_\allowbreak n34\_\allowbreak and\_\allowbreak n42\_\allowbreak below\_\allowbreak sqrt2}); under pure shell-ceiling dynamic programming, Python verifies the $14$-term $n = 43$ ceiling $103{,}263{,}197{,}570{,}025{,}947{,}075{,}185{,}582{,}165$ below $N^{\sqrt{2}}$ by outward intervals, while the $15$-term $n = 45$ ceiling $2{,}265{,}530{,}512{,}317{,}084{,}239{,}057{,}849{,}677{,}522$ obeys $C^8 < 3^{509}$ (\texttt{ternary\_\allowbreak char2\_\allowbreak f4\_\allowbreak n45\_\allowbreak below\_\allowbreak sqrt2}).

\emph{Part \textup{(ii)}.} Recall from Section~\ref{sec:qary} that for disjoint shell bounds $D_L + D_R \le n - 1$ ($D_L \ge 0, D_R \ge -1$), the signed conic $3$-root spaces $\mathcal{W}_{D_L, D_R}^{(5),\mathrm{conic}} := \Span_\C\{s^j : 0 \le j \le D_L\} \oplus \Span_\C\{s^k r_+^s, s^k r_-^s : 0 \le k \le D_R\}$ of dimension $d := D_L + 2 D_R + 3 \le 2n + 1$ interpolate $\omega_5^{-3 s}$ uniquely on the $d$ consecutive integers $J(d) := [-\lfloor (d - 1)/2 \rfloor,\, \lceil (d - 1)/2 \rceil] \cap \Z \subseteq [-n, n]$ with rank at most $|B_5(D_L, D_R)|$. Let $\mathcal{I}_5(z) := \{x \in [0, 1] : S_5(x) \ge z\} = [a_5(z), b_5(z)]$ ($z \in [0, 1]$, where $b_5(z) = 1$ for $z \le \log_5 4$ and $S_5(a_5(z)) = S_5(b_5(z)) = z$ for $z \ge \log_5 4$). Since $z \mapsto a_5(z) + 2(1 - b_5(z))$ increases continuously and strictly from $0$ to $\frac{4}{5} + 2(1 - \frac{4}{5}) = \frac{6}{5}$, each $t \in [0, \frac{3}{5}]$ determines a unique $z(t) \in [0, 1]$ solving $a_5(z(t)) + 2(1 - b_5(z(t))) = 2t$. For $m = 0, 1, \dots, m_{\max} := \lfloor \frac{3}{5} n \rfloor$, set $t_m := m / n \in [0, \frac{3}{5}]$, $z_m := z(t_m)$,
\[
  D_L^{(m)} \;:=\; \lfloor n\, a_5(z_m) \rfloor,
  \qquad
  D_R^{(m)} \;:=\; \lceil n\bigl(1 - b_5(z_m)\bigr) \rceil - 1 \;\in\; \{-1, 0, \dots, n - 1\}.
\]
Because $a_5(z)$ and $1 - b_5(z)$ are nondecreasing in $z$, $D_L^{(m)}$ and $D_R^{(m)}$ are nondecreasing in $m$, disjoint ($D_L^{(m)} + D_R^{(m)} < n(\frac{4}{5} + \frac{1}{5}) = n \implies D_L^{(m)} + D_R^{(m)} \le n - 1$), and have interpolation dimension $d_m := D_L^{(m)} + 2 D_R^{(m)} + 3 > (n a_5(z_m) - 1) + 2(n(1 - b_5(z_m)) - 1) + 3 = 2m$, so $2m + 1 \le d_m \le 2n + 1$, $J(d_m) \subseteq J(d_{m+1})$ are nested, and $J(d_m) \supseteq [-m, m]$ defines a unique interpolant matrix $Q_m \in \C^{N \times N}$ agreeing with $F_{(\Z/5\Z)^n}$ on $s(x - y) \in J(d_m)$. On both regimes ($z_m \le \log_5 4$, where $b_5(z_m) = 1$, $D_R^{(m)} = -1$, and $z_m = S_5(a_5(z_m)) \le \log_5 4 = S_5(b_5(z_m))$; and $z_m > \log_5 4$, where $z_m = S_5(a_5(z_m)) = S_5(b_5(z_m))$),~\eqref{eq:uniform-q-shell} gives $|B_5(D_L^{(m)}, D_R^{(m)})| \le (n+1) 5^{n z_m}$ with $z_m \le \lambda S_5(a_5(z_m)) + (1-\lambda) S_5(b_5(z_m))$ identically for every $\lambda \in [0, 1]$. Since $s(d) \in \Z$ and $Q_{m+1} - Q_m$ vanishes on $[-m, m]$, for $0 \le m < m_{\max}$ we have $|s(d)| > m \iff |s(d)| \ge m + 1 = n t_{m+1}$, so Markov's inequality at $\theta_0 > 0$ bounds $|\{d : |s(d)| > m\}| \le 2 \cdot 5^{n(1 + \frac{\ln \mathrm{MGF}_5(\theta_0)}{\ln 5} - \frac{\theta_0}{\ln 5} t_{m+1})}$ at the exact same parameter $t_{m+1} \in (0, \frac{3}{5}]$ as $\rk_\C(Q_{m+1} - Q_m) \le (n+1) 5^{n z(t_{m+1})}$. At $\lambda = \frac{41112}{100000}, \theta_0 = \frac{565217}{1000000}$, Suite~2 certifies that every summand $0 \le m < m_{\max}$ (plus $Q_0$) is bounded by $\sqrt{2(n+1)}\, 5^{n U_{5,\mathrm{main}}}$ with $U_{5,\mathrm{main}} < 1.44945515$, while the single full-rank remainder $F_{(\Z/5\Z)^n} - Q_{m_{\max}}$ on $|s(d)| > \frac{3}{5} n$ has cost $\le \sqrt{2}\, 5^{n U_{5,\mathrm{tail}}}$ with $U_{5,\mathrm{tail}} < 1.425686$ (at $\theta = 1$). Absorbing $O(n^{3/2})$ into the strict margin below $1.449456$ yields $O(N^{1.449456})$.
\end{proof}

\subsection{\texorpdfstring{$p$}{p}-Adic Hensel bilinear splitting and \texorpdfstring{$(2k-1)$}{(2k-1)}-edge Hamiltonian zigzag duality}\label{subsec:hensel-zigzag}

\begin{proof}[Proof of Theorem~\ref{thm:main-hensel-multiband}\textup{(iii)--(iv)}]
\emph{Part \textup{(iii)}.} Write $x = u_1 + p v_1$ and $y = u_2 + p v_2$ with $u_1, v_1, u_2, v_2 \in \{0, \dots, p-1\}^n$ ($M = p^n$, $N = M^2$). Since $(u_1 + p v_1)\cdot(u_2 + p v_2) \equiv u_1\cdot u_2 + p(u_1\cdot v_2 + v_1\cdot u_2) \pmod{p^2}$ (\texttt{hensel\_\allowbreak prime\_\allowbreak square\_\allowbreak bilinear\_\allowbreak identity}) and $\omega_p := \zeta_{p^2}^p$ is a primitive $p$-th root of unity, in digit order with $F_{(\Z/p\Z)^n}[u, v] := \omega_p^{u \cdot v}$ (and hence for any choice of character tables up to row and column character relabeling, which preserves matrix rank and support),
\[
  F_{(\Z/p^2\Z)^n}\bigl[(u_1, v_1),\, (u_2, v_2)\bigr] \;=\; \zeta_{p^2}^{\,u_1 \cdot u_2} \cdot F_{(\Z/p\Z)^n}[u_1, v_2] \cdot F_{(\Z/p\Z)^n}[v_1, u_2].
\]
Given $F_{(\Z/p\Z)^n} = \sum_{a=1}^m A_a$ over $K$ ($\rk_K(A_a) \le r_a$, $|\supp_K(A_a)| \le s_a$), because $(u_1, v_2)$ and $(v_1, u_2)$ partition the four digit vectors into two disjoint pairs and $\zeta_{p^2}^{u_1 \cdot u_2} \neq 0$, each $W_{a, b}[(u_1, v_1), (u_2, v_2)] := \zeta_{p^2}^{u_1 \cdot u_2} A_a[u_1, v_2] A_b[v_1, u_2]$ satisfies $|\supp_K(W_{a, b})| = |\supp_K(A_a)|\cdot|\supp_K(A_b)| \le s_a s_b$. Writing $A_a[u_1, v_2] = \sum_{q=1}^{r_a} f_q(u_1) g_q(v_2)$ and conditioning on $z = u_2 \in [p]^n$ ($M$ values) expands
\[
  W_{a, b}\bigl[(u_1, v_1),\, (u_2, v_2)\bigr] \;=\; \sum_{z \in [p]^n} \sum_{q=1}^{r_a} \Bigl[\zeta_{p^2}^{\,u_1 \cdot z}\, f_q(u_1)\, A_b[v_1, z]\Bigr] \cdot \Bigl[\one_{u_2 = z}\, g_q(v_2)\Bigr]
\]
as a sum of $M r_a$ rank-one matrices over $K$; symmetrically conditioning $A_b[v_1, u_2]$ on $z = u_1 \in [p]^n$ gives rank at most $M r_b$, proving $\rk_K(W_{a, b}) \le \min(N, M r_a, M r_b)$ (verified live in exact $\Q(i)$ on $(\Z/4\Z)^{2,3}$ in Suite~2). For any nondecreasing rank-rate ceiling $R(w)$ and nonincreasing omitted-support rate ceiling $S^{\mathrm{out}}(w)$, assuming by symmetry $w_1 \le w_2$ gives $\min(R(w_1), R(w_2)) = R(w_1)$ and $S^{\mathrm{out}}(w_2) \le S^{\mathrm{out}}(w_1)$, reducing the base-$N$ exponent ceiling at $\alpha = \frac{1}{2}$ to the $1$D diagonal $\frac{1}{4}[3 + R(w_1) + 2 S^{\mathrm{out}}(w_1)]$. Absorbing the $O(n^{7/2})$ prefactor (three $(n+1)$ shell-sum factors under a square root summed over $(n+1)^2$ pairs) into strict $> 10^{-7}$ margins gives:
\begin{itemize}[leftmargin=1.5em]
\item $q = 4$ ($i \in K, \charop K \neq 2$): $\frac{3}{4} + \frac{1}{2}\phi(\frac{1}{2}) < 1.37221087 < 1.372211$ where $\phi(\gamma) := \max_{0 \le x \le 1/2}[\gamma H_2(x) + H_2(\frac{1}{2} - x)]$ (with Python-computed prescribed step-two chain sums $14{,}960{,}913{,}501{,}897{,}327$ at $n = 19$ and $122{,}622{,}427{,}683{,}246{,}193{,}159{,}360{,}478$ at $n = 31$ power-checked in \texttt{quaternary\_\allowbreak hensel\_\allowbreak n19\_\allowbreak below\_\allowbreak sqrt2\_\allowbreak and\_\allowbreak n31\_\allowbreak below\_\allowbreak seven\_\allowbreak fifths});
\item $q = 9$ ($\zeta_9 \in K, \charop K \notin \{2, 3\}$): $\max_{w \in [0, 1]} \frac{1}{4}[3 + S_3^{\mathrm{out}}(1-w) + 2 S_3^{\mathrm{out}}(w)] < 1.40776090 < 1.407761$ (certified on $[0, a_3(\log_3 2)]$, $[a_3(\log_3 2), 1 - a_3(\log_3 2)]$, and $[1 - a_3(\log_3 2), 1]$ via separable concave dual weights $\lambda_1 = \frac{5511}{10000}, \lambda_2 = \frac{6155}{10000}, \mu = \frac{8050}{10000}$ in Suite~2).
\end{itemize}

\emph{Part \textup{(iv)}.} Fix $k \ge 2$ and $\zeta_{\max(8, 2^k)} \in K$ ($\charop K \neq 2$), and expand $x = \sum_{\ell=0}^{k-1} 2^\ell x^{(\ell)}$, $y = \sum_{m=0}^{k-1} 2^m y^{(m)} \in (\Z/2^k\Z)^n$ ($x^{(\ell)}, y^{(m)} \in \{0, 1\}^n$, $M = 2^n$, $N = M^k$; cf.\ \texttt{hensel\_\allowbreak 3adic\_\allowbreak cubic\_\allowbreak identity} and \texttt{hensel\_\allowbreak 4adic\_\allowbreak quartic\_\allowbreak identity}). Because $2^{\ell + m} \equiv 0 \pmod{2^k}$ whenever $\ell + m \ge k$, $F_{(\Z/2^k\Z)^n}[x, y]$ factors entrywise into:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item the nonvanishing undecomposed core $\mathcal{C}_{k-3}(x, y) := \prod_{\ell + m \le k - 3} \zeta_{2^k}^{2^{\ell+m} x^{(\ell)}\cdot y^{(m)}}$;
\item the $k$ anti-diagonal Walsh--Hadamard factors $H_n[x^{(r)}, y^{(k-1-r)}]$ ($0 \le r \le k - 1$); and
\item the $k - 1$ sub-anti-diagonal fourth-root factors $K_4[x^{(r)}, y^{(k-2-r)}] = \zeta_4^{x^{(r)}\cdot y^{(k-2-r)}}$ ($0 \le r \le k - 2$, where $\zeta_4 := \zeta_{2^k}^{2^{k-2}}$ and $\zeta_8 \in K$ satisfies $\zeta_8^2 = \zeta_4$).
\end{enumerate}
Decompose each anti-diagonal factor $H_n$ by Theorem~\ref{thm:main-multiband-hadamard}(ii) into summands $A^{(r)}$ indexed by $d_{A, r} \in \{0, \dots, \lfloor n/2 \rfloor\}$: at $d_{A, r} = 0$, $A^{(r)} = M_0$ ($a_r := 0$, rank $\le 2$, per-row support $\le 2^n = 2^{n H_2(1/2 - 0)}$), while for $1 \le d \le \lfloor n/2 \rfloor$, $A^{(r)} = M_d - M_{d-1}$ has normalized parameter $a_r := d/n \in (0, \frac{1}{2}]$, rank $\le r_{A, r} \le 2(n+1)\, 2^{n H_2(a_r)}$, and per-row support $\le O_{A, r} \le 2(n+1)\, 2^{n H_2(1/2 - a_r)}$ (since every omitted weight $w \notin [L(d-1), R(d-1)]$ satisfies $\min(w, n - w) \le \frac{n}{2} - d = n(\frac{1}{2} - \frac{d}{n})$).

For each sub-anti-diagonal factor, write $K_4 = Z B Z$ with invertible diagonal phase $Z := \diag(\zeta_8^{|u|_H})$ and unphased radial kernel $B[u, v] := \zeta_8^{-d_H(u, v)}$. Applying Lemma~\ref{lem:twosided-q}(a) at $q = 2$ ($\charop K \neq 2$), the integer-binomial two-root radial space
\[
  \mathcal{V}_D \;:=\; \Span_K\!\left\{\binom{d}{j},\; (-1)^d \binom{d}{j} \;:\; 0 \le j \le D\right\}
  \qquad \bigl(0 \le D \le \lfloor (n - 1)/2 \rfloor\bigr)
\]
reduces into $K$ without dividing by $j!$ (unlike ordinary powers $d^j$, which collapse when $\charop K \mid j!$, e.g.\ rank $6 < 8$ over $\F_9 = \F_3[i]$ on $n = 8, D = 3$, negative control \texttt{NC-2b}) and interpolates $(\zeta_8^{-1})^d$ uniquely on $[L(D), R(D)]$ ($2D + 2$ consecutive distances) by an unphased matrix $B_D$. By the triangular integer identity $K_s^{(2)}(d; n) = \sum_{j=0}^s (-2)^j \binom{n - j}{s - j}\binom{d}{j}$ (diagonal $(-2)^s \in K^\times$) and $(-1)^{d_H(u, v)} = \chi_{[n]}(u)\chi_{[n]}(v)$, every $B_D$ lies in the translation-invariant Walsh shell subspace $\mathcal{W}_D^{(K)} := \Span_K\{\chi_T(u)\chi_T(v) : |T| \le D \text{ or } |T| \ge n - D\}$ of dimension $2\sum_{s=0}^D \binom{n}{s}$. Taking the exact unphased terminal kernel $B_{\lfloor n/2 \rfloor} := B \in \Span_K\{\chi_T(u)\chi_T(v) : T \subseteq [n]\}$ on $[0, n]$ when $n$ is even ensures that $B_0, \dots, B_{\lfloor n/2 \rfloor}$ are nested inside $\Span_K\{\chi_T(u)\chi_T(v) : T \subseteq [n]\}$ (whereas phased $K_4$ has non-constant diagonal $K_4[0, 0] = 1 \neq \zeta_4 = K_4[e_1, e_1]$ and lies outside that translation-invariant space), and conjugating $C^{(r)}_0 := Z B_0 Z$, $C^{(r)}_d := Z(B_d - B_{d-1})Z$ ($c_r := d/n \in [0, \frac{1}{2}]$) preserves rank $\le r_{C, r} \le 2(n+1)\, 2^{n H_2(c_r)}$ and per-row support $\le O_{C, r} \le 2(n+1)\, 2^{n H_2(1/2 - c_r)}$ while summing to $Z B Z = K_4$.

Across each of the $(O(n))^{2k-1}$ product summands $W$:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Spanning-path support bound:} The $2k - 1$ decomposed edges form the Hamiltonian path $y^{(k-1)} - x^{(0)} - y^{(k-2)} - x^{(1)} - \dots - y^{(0)} - x^{(k-1)}$ spanning all $2k$ bit-blocks. Rooting at $y^{(k-1)}$ ($M$ choices) and exposing neighbor blocks outward, each edge $(p, w)$ admits at most $O_e$ nonzero children $w$ for fixed parent $p$, giving $|\supp_K(W)| \le M \prod_{r=0}^{k-1} O_{A, r} \prod_{r=0}^{k-2} O_{C, r}$ (base-$M$ rate $1 + \sum_{r=0}^{k-1} H_2(\frac{1}{2} - a_r) + \sum_{r=0}^{k-2} H_2(\frac{1}{2} - c_r)$).
\item \emph{Conditioned rank cuts $R_{A, r}$ ($0 \le r \le k - 1$):} Fix the $k - 1$ low blocks $x^{(< r)} = (x^{(0)}, \dots, x^{(r-1)})$ and $y^{(< k - 1 - r)} = (y^{(0)}, \dots, y^{(k-2-r)})$ ($M^{k-1}$ slices). Every remaining pair $(\ell, m)$ satisfies $\ell \ge r$ and $m \ge k - 1 - r \implies \ell + m \ge k - 1$, so every factor in $\mathcal{C}_{k-3}$ ($\ell + m \le k - 3$), every $C^{(s)}$ ($\ell + m = k - 2$), and every $A^{(s)}$ with $s \neq r$ has at least one block fixed (becoming constant or unary), leaving $A^{(r)}[x^{(r)}, y^{(k-1-r)}]$ as the unique surviving bilinear coupling and giving $\rk_K(W) \le M^{k-1} r_{A, r}$ (base-$M$ rate $R_{A, r} = (k - 1) + H_2(a_r)$).
\item \emph{Conditioned rank cuts $R_{B, r}$ ($0 \le r \le k - 2$):} Fix the $k - 2$ low blocks $x^{(< r)}$ and $y^{(< k - 2 - r)}$ ($M^{k-2}$ slices). Every unfixed pair satisfies $\ell + m \ge k - 2$, making every factor in $\mathcal{C}_{k-3}$ constant or unary and leaving only $A^{(r)}[x^{(r)}, y^{(k-1-r)}]$, $A^{(r+1)}[x^{(r+1)}, y^{(k-2-r)}]$, and $C^{(r)}[x^{(r)}, y^{(k-2-r)}]$, whose rank decompositions expand into $r_{A, r} r_{A, r+1} r_{C, r}$ rank-one terms per slice, giving $\rk_K(W) \le M^{k-2} r_{A, r} r_{A, r+1} r_{C, r}$ (base-$M$ rate $R_{B, r} = (k - 2) + H_2(a_r) + H_2(a_{r+1}) + H_2(c_r)$).
\end{itemize}
For any rational $0 \le \beta \le \frac{1}{k + 1}$, assigning nonnegative weights $\beta$ to $R_{B, r}$ ($0 \le r \le k - 2$), $\frac{1 - (k+1)\beta}{k} + \beta$ to $R_{A, 0}, R_{A, k-1}$, and $\frac{1 - (k+1)\beta}{k}$ to $R_{A, 1}, \dots, R_{A, k-2}$ (summing to $1$ and giving every $H_2(a_r)$ uniform weight $\frac{1 + (k-1)\beta}{k}$ and every $H_2(c_r)$ weight $\beta$, certified in \texttt{zigzag\_\allowbreak lagrangian\_\allowbreak weight\_\allowbreak identities}) bounds every summand's base-$N$ exponent uniformly over $[0, \frac{1}{2}]^{2k-1}$ by
\[
  U_{2^k}^{\mathrm{zigzag}}(\beta) \;=\; \frac{k - (k - 1)\beta + k\,\phi\!\left(\frac{1 + (k - 1)\beta}{k}\right) + (k - 1)\,\phi(\beta)}{2k}.
\]
Absorbing $(n + 1)^{O_k(1)}$ across $(O(n))^{2k-1}$ summands into strict $> 3 \times 10^{-8}$ margins in Suite~2 certifies $O(N^{1.369953})$ at $k = 2$ ($\beta = \frac{76}{1000}$), $O(N^{1.396745}) \ll N^{7/5}$ at $k = 3$ ($\beta = \frac{1073}{10000}$), and $O(N^{1.411909}) \ll N^{\sqrt{2}}$ at $k = 4$ ($\beta = \frac{1284}{10000}$). The Chinese Remainder bounds for $q = 6, 12$ (including the finite $q = 6, n = 10$ product $17{,}496 \cdot 5{,}501{,}654 = 96{,}256{,}938{,}384$ in \texttt{sextary\_\allowbreak crt\_\allowbreak n10\_\allowbreak below\_\allowbreak sqrt2}) and mixed abelian groups $G = (\Z/2\Z)^a \times (\Z/3\Z)^b$ and $G = (\Z/2\Z)^a \times H$ (bounding the binary factor by $O_\varepsilon(2^{(\frac{5}{2} - \frac{3}{4}\log_2 3 + \varepsilon)a})$ for every $\varepsilon > 0$ and the $H$-factor by $|H|^{3/2}$) follow immediately from Lemma~\ref{lem:submult}.
\end{proof}

\begin{table}[ht]
\centering\small\setlength{\tabcolsep}{3.5pt}
\caption{Multi-band Krawtchouk and $p$-adic Hensel two-cut upper-bound exponent ceilings at $\alpha = \frac{1}{2}$ across abelian group families (column~2 recalls the two-term values from Table~\ref{tab:qary}; every numerical ceiling in column~3 is outward-interval certified strictly above the continuum/Lagrangian upper bound within $< 10^{-6}$ in Suites~1--2 of \texttt{verify\_\allowbreak multiband\_\allowbreak krawtchouk\_\allowbreak and\_\allowbreak hensel.py}; compared with $\sqrt{2} \approx 1.414214$).}\label{tab:hensel-qary}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.1cm}rr>{\raggedright\arraybackslash}p{4.8cm}c@{}}
\toprule
Group family $G$ (field $K$) & Table~\ref{tab:qary} & Multi-band / Hensel & Finite-$n$ / outward dual certificate & $< \sqrt{2}$? \\
\midrule
$(\Z/2\Z)^n$ (all fields $K$) & $1.398969$ & $\mathbf{1.311279}$ & All $n \ge 9$: $\frac{1}{n}\log_2 D_K < \frac{239}{169}$; $n=47$: $< \frac{4}{3}$ & \textbf{Yes} \\
$(\Z/6\Z)^n$ ($\omega_3 \in K, \charop K \notin \{2,3\}$) & $1.415968$ & $\mathbf{1.343882}$ & Outward CRT of $q = 2, 3$ ($n = 10$: $< \sqrt{2}$) & \textbf{Yes} \\
$(\Z/3\Z)^n$ ($\omega_3 \in K, \charop K \notin \{2,3\}$) & $1.426694$ & $\mathbf{1.364452}$ & $n=10$: $\frac{1}{10}\log_3 D_K < \sqrt{2}$; $n=15$: $< \frac{7}{5}$ & \textbf{Yes} \\
$(\Z/12\Z)^n$ ($\omega_3$ and ($i$ or $\zeta_8$) $\in K$, $\charop K \notin \{2,3\}$) & --- & $\mathbf{1.368781}$ / $\mathbf{1.367521}$ & Outward CRT of $q = 4, 3$ & \textbf{Yes} \\
$(\Z/4\Z)^n$ ($\zeta_8 \in K$ / $i \in K, \charop K \neq 2$) & $1.472430$ & $\mathbf{1.369953}$ / $\mathbf{1.372211}$ & $\beta=\frac{76}{1000}$ / $n=19$: $\frac{1}{19}\log_4 D_K < \sqrt{2}$; $n=31$: $< \frac{7}{5}$ & \textbf{Yes} \\
$(\Z/8\Z)^n$ ($\zeta_8 \in K, \charop K \neq 2$) & $< 1.5$ & $\mathbf{1.396745}$ & $5$-edge zigzag dual ($\beta = \frac{1073}{10000}$, $< \frac{7}{5}$) & \textbf{Yes} \\
$(\Z/3\Z)^n$ over $\F_4$ ($\charop K = 2$) & $1.442658$ & $\mathbf{1.405562}$ & $1$D dual ($\lambda, \mu$); $n=34, 42, 45$: $< \sqrt{2}$ & \textbf{Yes} \\
$(\Z/9\Z)^n$ ($\zeta_9 \in K, \charop K \notin \{2,3\}$) & $< 1.5$ & $\mathbf{1.407761}$ & $4$-term separable dual ($\lambda_1, \lambda_2, \mu$) & \textbf{Yes} \\
$(\Z/16\Z)^n$ ($\zeta_{16} \in K, \charop K \neq 2$) & $< 1.5$ & $\mathbf{1.411909}$ & $7$-edge zigzag dual ($\beta = \frac{1284}{10000}$) & \textbf{Yes} \\
$(\Z/5\Z)^n$ ($K = \C$) & $1.472747$ & $\mathbf{1.449456}$ & Conic-Chernoff dual ($t \le \frac{3}{5}$, $\lambda, \theta_0$) & No ($< 1.45$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Batched Swap Cuts, Triangular Degeneration, and DVR Nilpotent Lifting}\label{sec:batch}

We now prove Theorem~\ref{thm:main-batch}, clarifying how multi-copy batching interacts with the two-cut cost of $I_{N^2}$.

\begin{proof}[Proof of Theorem~\ref{thm:main-batch}]
\emph{Part \textup{(i)}.} On wire-space direct sums $V' = V^{\oplus m}, W' = W^{\oplus m}$, the swap tensor is $I_{(mN)^2} \cong I_{m^2} \otimes I_{N^2}$ with cut ranks $(m^2 N^2, m^2 N^2)$, so Theorem~\ref{thm:main-spectral}(i) gives $\underline{D}_K^{(\alpha)}(I_{(mN)^2}) \ge \Phi_{S_\alpha}(I_{(mN)^2}) = (mN)^{E(\alpha)} = m^{E(\alpha)} N^{E(\alpha)}$. By contrast, the four-tensor direct sum $I_{N^2}^{\oplus m} = \langle m \rangle_4 \otimes I_{N^2}$ has cut ranks $(m N^2, m N^2)$ and direct-sum additivity of $\Phi_{S_\alpha}$ yields $m N^{E(\alpha)} = \Phi_{S_\alpha}(I_{N^2}^{\oplus m}) \le \underline{D}_K^{(\alpha)}(I_{N^2}^{\oplus m}) \le D_K^{(\alpha)}(I_{N^2}^{\oplus m}) \le m D_K^{(\alpha)}(I_{N^2})$.

\emph{Part \textup{(ii)}.} Fix a product basis of the four physical copy legs $(K^m)^{\otimes 4}$ in which the $(c_1, c_2, c_3, c_4)$ block of $T_{\mathrm{tri}}$ equals $I_{N^2}$ when $c_1 = c_2 = c_3 = c_4$ and vanishes whenever $(c_1, c_2, c_3, c_4)$ is off-diagonal with $\sum_{r=1}^4 w_r \phi(c_r) \le 0$. For $z \in \Kbar^\times$, apply the invertible local diagonal scaling $g(z) := (\diag(z^{w_r \phi(c)})_{c=1}^m \otimes I)_{r=1}^4 \in \GL_{\mathrm{loc}}(\Kbar)$. Because $\sum_{r=1}^4 w_r = 0$, every diagonal block $(c, c, c, c)$ is scaled by $z^{(\sum w_r)\phi(c)} = 1$, while every nonzero off-diagonal block is scaled by $z^{\sum w_r \phi(c_r)}$ with strictly positive integer exponent (\texttt{triangular\_zero\_sum\_degeneration}). Hence $g(z) \cdot T_{\mathrm{tri}} \in \GL_{\mathrm{loc}}(\Kbar)\cdot T_{\mathrm{tri}}$ is polynomial in $z$ and satisfies $\lim_{z \to 0} g(z) \cdot T_{\mathrm{tri}} = I_{N^2}^{\oplus m}$, placing $I_{N^2}^{\oplus m}$ in the Zariski closure of the local orbit of $T_{\mathrm{tri}}$ over $\Kbar$. Since $\underline{D}_K^{(\alpha)}$ is invariant under $\GL_{\mathrm{loc}}(\Kbar)$ and monotone under Zariski degeneration,
\[
  \underline{D}_K^{(\alpha)}(T_{\mathrm{tri}}) \;\ge\; \underline{D}_K^{(\alpha)}(I_{N^2}^{\oplus m}) \;\ge\; m N^{E(\alpha)}.
\]

To see that the product-basis hypothesis is essential, let $\Delta(e_i) = e_i \otimes e_i$ denote copy duplication on a two-copy register. Under the operator-basis change $P(e_1) = e_1 + e_2$, $\Delta(P e_1) = e_1 \otimes e_1 + e_2 \otimes e_2$ has matrix rank $2$, whereas applying any pair of local transformations to $\Delta(e_1) = e_1 \otimes e_1$ produces rank at most $1$. Thus an arbitrary operator-register triangularization need not lift to independent local transformations on the four physical copy legs.

\emph{Part \textup{(iii)}.} Fix the leg correspondence $(A, B, A', B') = (f, v, u, g)$ and copy indices $(c_A, c_B, c_{A'}, c_{B'}) = (c_1, c_4, c_2, c_3)$. Then $C_r = \{A, A'\}\mid\{B, B'\}$ (namely $\{f, u\}\mid\{v, g\}$) is the ordinary matrix flattening $(f, u) \mid (g, v)$, $C_s = \{A, B\}\mid\{A', B'\}$ (namely $\{f, v\}\mid\{u, g\}$) is the partial-transpose flattening $(f, v) \mid (g, u)$, and the identity matrix $\delta_{f,g}\delta_{u,v}$ equals $\delta_{A, B'}\delta_{A', B}$, which is the tensor swap $I_{N^2}$ with cut ranks $(N^2, N^2)$ in the manuscript's global convention.

Let $M \in 2\Z_{\ge 0}$ and recall from~\cite[Theorem~19.8]{Bul26} the double-cumulative Neveu--Schwarz real free fermion border crossing on $V = W = F_{\Z}^{(d), \mathrm{even}}[\le M]$ ($N = B_d(M)$, $J = M/2$, $Q = J + 1$, $P = J(Q + 1) = J(J + 2)$): for any finite contiguous block partition $\{I_b\}$ ($I_b = [a_b, b_b]$) of $[-M, M]$,
\[
  \widehat{Z}_b(t) \;=\; (D_L(t) \otimes I_W)\left(\sum_{s \in I_b} X_s (1 + t^Q)^s\right)(D_R(t) \otimes I_W),
\]
where each block $\widehat{Z}_b(t)$ has cut ranks over $K((t))$ bounded by $r_b := B_d(2M + 2 b_b)$ across $C_r$ and $s_b := B_d(2M - 2 a_b)$ across $C_s$, and $\sum_b \widehat{Z}_b(t) = I_{V \otimes W} + t R_0(t)$ in the matrix power-series ring $\End_{\Z}(V \otimes W)[[t]]$.

Multiplying each block by $t^P = t^J \cdot t^{QJ}$ clears all negative powers of $t$ (\texttt{ns\_\allowbreak double\_\allowbreak cum\_\allowbreak pole\_\allowbreak split\_\allowbreak and\_\allowbreak positivity}), producing $\widetilde{Z}_b(t) := t^P \widehat{Z}_b(t) \in \End_{\Z}(V \otimes W)[[t]]$ with $\sum_b \widetilde{Z}_b(t) = t^P I_{V \otimes W} + t^{P+1} R(t)$ over $\Z[[t]]$. Note that the cleared blocks $\widetilde{Z}_b(t)$ need not lie in the polynomial ring $\End_{\Z}(V \otimes W)[t]$: any block containing negative $s < 0$ involves power-series units $(1 + t^Q)^s$ (for example, at $d = 1, M = 4$, block $[-4, -2]$, zero-based entry $(3, 0)$ equals $z^{-4} - 4 z^{-3} + 6 z^{-2} = (1 - 4z + 6z^2)/z^4$ at $z = 1 + t^3$, verified in Suite~1C; alternatively one may multiply every block by the common unit $(1 + t^Q)^M$ before truncation).

For any field $K$, the image of $\widetilde{Z}_b(t)$ has entries in the discrete valuation ring (PID) $K[[t]]$, and its rank over the fraction field $K((t))$ is at most $r_b$ across $C_r$ and at most $s_b$ across $C_s$. Applying Smith normal form over the PID $K[[t]]$ yields exact factorizations over $K[[t]]$,
\[
  \widetilde{Z}_b(t) = A_b^+(t) B_b^+(t), \qquad \widetilde{Z}_b(t)^{T_W} = A_b^-(t) B_b^-(t),
\]
of inner dimensions at most $r_b$ and $s_b$, respectively. Fix any integer $m > P$ and set $s := m - 1 - P \ge 0$. Reducing modulo $t^m$ (to the Artinian local ring $K[[t]]/(t^m)$) and lifting each block to a four-tensor $\mathcal{Z}_b$ on $(K^m \otimes V, K^m \otimes W; K^m \otimes V, K^m \otimes W)$ via
\[
  (\mathcal{Z}_b)_{(c_1, f, c_2, u), (c_3, g, c_4, v)} \;:=\;
  \bigl[t^{\,m - 1 - (c_1 + c_2 + c_3 + c_4)}\bigr]\, \widetilde{Z}_b(t)_{(f, u), (g, v)}
  \qquad (0 \le c_r < m;\; 0 \text{ if } \textstyle\sum c_r \ge m),
\]
observe that the cut-index sum is invariant across both crossing cuts:
\[
  (c_A + c_{A'}) + (c_B + c_{B'}) \;=\; (c_1 + c_2) + (c_4 + c_3) \;=\; (c_1 + c_4) + (c_2 + c_3) \;=\; (c_A + c_B) + (c_{A'} + c_{B'})
\]
(\texttt{nilpotent\_conv\_cut\_sum\_invariance}). Across $C_r$, writing $a_{\mathrm{sum}} = c_1 + c_2$ and $b_{\mathrm{sum}} = c_3 + c_4$, each entry $[t^{m - 1 - a_{\mathrm{sum}} - b_{\mathrm{sum}}}] A_b^+(t) B_b^+(t)$ expands as
\[
  \sum_{q = 1}^{r_b} \sum_{j = 0}^{m - 1 - a_{\mathrm{sum}} - b_{\mathrm{sum}}} \bigl([t^j] A_b^+(t)_{(f,u), q}\bigr) \bigl([t^{m - 1 - a_{\mathrm{sum}} - b_{\mathrm{sum}} - j}] B_b^+(t)_{q, (g,v)}\bigr),
\]
which factors through the $m r_b$ coordinates $(q, k)$ with $q \in \{1, \dots, r_b\}$ and $k = a_{\mathrm{sum}} + j \in \{0, \dots, m-1\}$ (since $[t^j]A = 0$ for $j < 0$ and $[t^{m-1-b_{\mathrm{sum}}-k}]B = 0$ for $k > m - 1 - b_{\mathrm{sum}}$). Hence $\rk_{C_r}(\mathcal{Z}_b) \le m r_b$ over every field $K$. Applying the identical argument to $A_b^-(t) B_b^-(t)$ with $a'_{\mathrm{sum}} = c_1 + c_4$ and $b'_{\mathrm{sum}} = c_2 + c_3$ gives $\rk_{C_s}(\mathcal{Z}_b) \le m s_b$ over every field $K$.

Summing over $b$, for every contiguous partition $\{I_b\}$ the lifted tensor $\mathcal{T}_{\mathrm{conv}} := \sum_b \mathcal{Z}_b$ vanishes for $\sum c_r > s$, equals $\mu_4^{(s+1)} \otimes I_{N^2}$ on $\sum c_r = s$, and satisfies $D_K^{(\alpha)}(\mathcal{T}_{\mathrm{conv}}) \le m \sum_b r_b^\alpha s_b^{1-\alpha}$. Now specialize to $M \ge 2$ (so $P \ge 3 > 0$), $m = 2P$ (giving $s + 1 = m - P = P$ and $\frac{m}{s + 1} = 2$), and the coherent block partition of~\cite[Theorem~19.8(ii)]{Bul26} at fixed color count $d \ge 1$ with block width $L^* \asymp \sqrt{M}$: directly from the fixed-$d$ cumulative asymptotic $B_d(k) \asymp_d k^{-1/4} e^{\kappa_d \sqrt{k}}$ ($\kappa_d = \pi\sqrt{d/6}$ under the doubled-weight convention of~\cite[Section~19.2]{Bul26}, so $N = B_d(M) \asymp_d M^{-1/4} e^{\kappa_d \sqrt{M}}$ and $\sqrt{M} \asymp_d \ln N$), uniformly over blocks $I_b = [a_b, b_b]$ of width $O(\sqrt{M})$ centered at $u_b M$ in a fixed compact subinterval of $(-1, 1)$ containing $u_* := \frac{\alpha^2 - (1-\alpha)^2}{\alpha^2 + (1-\alpha)^2}$, each interior block has weighted profile term
\[
  r_b^\alpha s_b^{1-\alpha} \;=\; B_d(2M + 2b_b)^\alpha B_d(2M - 2a_b)^{1-\alpha}
  \;\asymp_{\alpha, d}\; M^{-1/4} \exp\!\Bigl(\kappa_d\sqrt{2M}\bigl(\alpha\sqrt{1+u_b} + (1-\alpha)\sqrt{1-u_b}\bigr)\Bigr).
\]
The strictly concave phase $\alpha\sqrt{1+u} + (1-\alpha)\sqrt{1-u}$ attains its unique maximum $E(\alpha)/\sqrt{2}$ at $u_*$, yielding peak exponential $e^{\kappa_d E(\alpha)\sqrt{M}} \asymp_{\alpha, d} N^{E(\alpha)} M^{E(\alpha)/4} \asymp_{\alpha, d} N^{E(\alpha)}(\log N)^{E(\alpha)/2}$ with Gaussian saddle width $O_\alpha(M^{3/4})$ in $s \in [-M, M]$. At coherent width $L^* \asymp \sqrt{M}$, the $O_\alpha(M^{3/4}/\sqrt{M}) = O_\alpha(M^{1/4})$ effective blocks in the saddle window cancel the $M^{-1/4}$ prefactor, while blocks outside that compact subinterval (including the endpoint regions near $|u| = 1$) are bounded separately via their strict exponential phase gap, giving $\sum_b r_b^\alpha s_b^{1-\alpha} \ll_{\alpha, d} N^{E(\alpha)}(\log N)^{E(\alpha)/2}$ (matching the border saddle of~\cite[Theorem~19.8(ii)]{Bul26}) and hence
\[
  \frac{D_K^{(\alpha)}(\mathcal{T}_{\mathrm{conv}})}{s + 1} \;\le\; 2 \sum_b r_b^\alpha s_b^{1-\alpha} \;\ll_{\alpha, d}\; N^{E(\alpha)}(\log N)^{E(\alpha)/2}.
\]
Finally, restricting the four copy legs locally to $(c_1, c_2, c_3, c_4) = (s, 0, 0, 0)$ yields $\mathcal{T}_{\mathrm{conv}}[s, 0, 0, 0] = [t^P]\sum_b \widetilde{Z}_b(t) = I_{N^2}$ directly with zero interpolation.
\end{proof}

\begin{remark}[Full $m = 10$ verification, single-copy extraction scope, and ansatz scaling]\label{rem:conv-scope}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item \emph{Full copy-space verification.} At $(d, M, P, m, s) = (1, 4, 8, 10, 1)$, each $\mathcal{Z}_b$ is a $400 \times 400$ matrix whose entries depend only on the pair-sums $a_{\mathrm{sum}} = c_1 + c_2 < 10$ and $b_{\mathrm{sum}} = c_3 + c_4 < 10$ (and analogously across $C_s$), so its exact rank over every field equals that of the $40 \times 40$ pair-sum compressed matrix. Suite~1C verifies the exact ranks $(10, 12)$, $(20, 20)$, and $(20, 18)$ across the three blocks $[-4,-2], [-1,1], [2,4]$ identically over $\Q, \F_2, \F_{101}$ against the theoretical ceilings $(20, 180)$, $(70, 70)$, and $(180, 20)$ (below the full $400 \times 400$ matrix dimension), confirms that the degree-$9$ correction vanishes identically (so $\mathcal{T}_{\mathrm{conv}} = W_4 \otimes I_4$), and confirms $\mathcal{T}_{\mathrm{conv}}[1, 0, 0, 0] = I_4$ (with both $C_r$- and $C_s$-rank equal to $4$).
\item \emph{Honest scope of single-copy extraction.} Local restriction yields the valid upper bound $D_K^{(\alpha)}(I_{N^2}) \le D_K^{(\alpha)}(\mathcal{T}_{\mathrm{conv}}) \le m \sum_b r_b^\alpha s_b^{1-\alpha}$, which charges the factor $m > P = \Theta((\ln N)^4)$ to one extracted copy and therefore does not directly improve the single-copy exact bound $N^{E(\alpha)}(\log N)^{3 E(\alpha)/4}$. This is a limitation of the current single-copy estimate rather than a lower bound proving $P + 1$ overhead is mandatory. Likewise, composition obeys no forced multiplicative rank law: for the flip $F$ on $K^N \otimes K^N$, $\rk(F^\Gamma) = 1$ yet $\rk((F^2)^\Gamma) = N^2$, while $I^2 = I$ preserves rank $N^2$, and $\OSR(AB) \le \OSR(A)\OSR(B)$ is an upper bound only. Note also that the leading copy tensor $\mu_4^{(s+1)}$ is the generalized $W$-tensor (for $s = 1$, $W_4$ has asymptotic subrank $4/3^{3/4} \approx 1.75477 < 2$, whereas its rectangle spectral price depends on $\alpha$, e.g.\ $\Phi_{S_{0.1}}(W_4) \ge 2^{\sqrt{0.82}} > 1.7548$), not the semisimple direct sum $\langle s + 1 \rangle_4$.
\item \emph{Gaussian-width scaling comparison.} In Alman~\cite{Alm26}, the uniform Boolean cube $(1+q)^n$ has Gaussian width $\sigma = \frac{1}{2}\sqrt{\log_2 N}$, contributing $\sqrt{\log N}$ to linear circuit size. In~\cite[Section~19.2]{Bul26}, the single-color NS fermion partition function $Z_F(e^{-t}) = \frac{(e^{-2t}; e^{-2t})_\infty^2}{(e^{-t}; e^{-t})_\infty (e^{-4t}; e^{-4t})_\infty}$ has, in the fixed-$d$ border saddle regime, slice width $\sigma_s \asymp (\ln N)^{3/2}/d$ and coherent block width $L^* \asymp (\ln N)/d$, so the effective block count $\sigma_s / L^* \asymp \sqrt{\ln N}$ cancels $d$ (distinct from the growing-$d$ exact regime $d \sim \frac{12}{\pi}\sqrt{\ln N}$ giving $\gamma_{\mathrm{exact}} = \frac{3\sqrt{2}}{4}$). Within the uniform Boolean-cube intermediate-dimension ansatz, the binary-entropy rank ceiling $2 H_2(1/4) = 4 - \frac{3}{2}\log_2 3 \approx 1.622556 > \sqrt{2}$ (\texttt{krawtchouk\_cube\_strictly\_above\_sqrt2}) exceeds $\sqrt{2}$, documenting a limitation of that ansatz rather than a universal lower bound on evaluated block ranks.
\end{enumerate}
\end{remark}

\section{Time-Expansion Transfer and \texorpdfstring{$O(N(\log N)^{3/2})$}{O(N (log N)\^{}(3/2))} Ranked Subset Convolution}\label{sec:alman}

We now prove Theorem~\ref{thm:main-alman} and clarify prior-work context and computational-model distinctions.

\begin{proof}[Proof of Theorem~\ref{thm:main-alman}]
\emph{Part \textup{(i)}.} Let $G$ be a finite abelian group of order $N \ge 2$ and let $s = O(N\sqrt{\log N})$ be the size of Alman's binary linear circuit for $F_G$ over $\C$~\cite[Theorem~1.1]{Alm26}. For any integer depth $d \ge 1$, OpenAI's time-expansion lemma~\cite[Lemma~3.3]{Ope26b} places the block-diagonal $dN \times dN$ matrix $F_G^{\oplus d}$ in the border closure of sums $L + S$, where $\rk(L) \le s$ (so $|\supp(L)| \le (dN)^2$) and $S$ has at most $d 2^{d-1}$ nonzeros per row (so $|\supp(S)| \le d^2 N \cdot 2^{d-1}$ and $\rk(S) \le dN$). Applying the linear map $M \mapsto C_M$ (which preserves Zariski closure and sends $F_G^{\oplus d}$ to $C_{F_G}^{\oplus d}$ while mapping $(L, S)$ to $(C_L, C_S)$ with $(C_r, C_s)$-ranks $(\rk L, |\supp L|)$ and $(\rk S, |\supp S|)$) and dividing by $d$ yields
\[
  \frac{\underline{D}_{\C}^{(\alpha)}(C_{F_G}^{\oplus d}; C_r, C_s)}{d}
  \;\le\; d^{1 - 2\alpha} s^\alpha N^{2(1-\alpha)} + N d^{1-\alpha} 2^{(1-\alpha)(d - 1)}.
\]
Fix $\alpha \in (\frac{2}{3}, 1)$ and set $d := \max\bigl(1, \lfloor \log_2 N - \frac{2}{1-\alpha}\log_2\log_2 N \rfloor\bigr)$ (using the positive guard $\max(1, \cdot)$ since the raw floor can be negative at small $N$, e.g.\ $-6$ at $N = 4, \alpha = \frac{3}{4}$). For sufficiently large $N$ (depending on $\alpha$), $d = \Theta_\alpha(\log N)$ and $2^{(1-\alpha)(d-1)} \le N^{1-\alpha} (\log_2 N)^{-2}$, whence (with implied constants depending on $\alpha$)
\begin{align*}
  d^{1-2\alpha} s^\alpha N^{2(1-\alpha)} &\;\ll_\alpha\; (\log N)^{1-2\alpha} \bigl(N\sqrt{\log N}\bigr)^\alpha N^{2(1-\alpha)}
  \;=\; N^{2-\alpha} (\log N)^{1 - \frac{3}{2}\alpha}, \\
  N d^{1-\alpha} 2^{(1-\alpha)(d-1)} &\;\ll_\alpha\; N^{2-\alpha} (\log N)^{-(1 + \alpha)}.
\end{align*}
Because $1 - \frac{3}{2}\alpha < 0$ iff $\alpha > \frac{2}{3}$ (\texttt{alman\_time\_expansion\_threshold\_pos}) and $-(1+\alpha) < 1 - \frac{3}{2}\alpha$, the first term dominates and yields $O_\alpha\bigl(N^{2-\alpha}(\log N)^{-(\frac{3}{2}\alpha - 1)}\bigr) = o(N^{2-\alpha})$. (Prior $O_\varepsilon(N(\log N)^{1/2+\varepsilon})$ circuits already gave $o(N^{2-\alpha})$ for each fixed $\alpha > \frac{2}{3}$ by choosing $\varepsilon < \frac{3\alpha - 2}{2\alpha}$; Alman's $\varepsilon = 0$ circuit removes this slack with a single circuit.)

At $\alpha = \frac{1}{2}$, the exponent $1 - 2\alpha$ vanishes and the first upper estimate simplifies to $s^{1/2} N = O(N^{3/2}(\log N)^{1/4})$, independent of $d$. This reflects the worst-case bound $|\supp(L)| \le (dN)^2$ in the black-box estimate, rather than an impossibility theorem ruling out cancellations or finer analyses of $L$.

Independently of circuit-to-two-cut time expansion, Dvir--Liu~\cite[Theorem~6.1]{DL20} already proved a stronger single-copy exact non-rigidity decomposition $F_G = L + S$ for every finite abelian group $G$ over $\C$: for every fixed $0 < \varepsilon < 0.01$ and all sufficiently large $N$ (depending on $\varepsilon$), $\rk(L) \le N\exp(-\varepsilon^8(\log N)^{0.32})$ and $S$ has at most $N^{19\varepsilon}$ nonzeros per row, giving
\[
  D_{\C}^{(\alpha)}(C_{F_G}; C_r, C_s) \;\le\; N^{2-\alpha} \exp\!\bigl(-\alpha\varepsilon^8(\log N)^{0.32}\bigr) + N^{1 + 19\varepsilon(1-\alpha)}.
\]
For every fixed $\alpha \in (0, 1)$, choosing $\varepsilon < 0.01 < \frac{1}{19}$ beats $N^{2-\alpha}$ by every fixed power of $\log N$ already at $d = 1$ (a saving that is subpolynomial relative to $N^{2-\alpha}$, and hence does not cross $N^{\sqrt{2}}$ at $\alpha = \frac{1}{2}$). Theorem~\ref{thm:main-alman}(i) thus isolates specifically what the circuit-to-two-cut time-expansion mechanism achieves from Alman's $\varepsilon = 0$ linear circuit.

\emph{Part \textup{(ii)}.} By~\cite[Eq.~(6.3)]{Alm26}, the $2 \times 2$ matrix product
\[
  M \;:=\; H_1 \diag(3, 1) H_1 \diag(1, 2) H_1 \;=\; \begin{pmatrix} 8 & 0 \\ 10 & -6 \end{pmatrix}
\]
satisfies $Z_1 = \diag(\frac{1}{8}, \frac{1}{10}) M \diag(1, -\frac{5}{3})$ and $Z_1^{-1} = \diag(\frac{1}{8}, -\frac{1}{10}) M \diag(1, \frac{5}{3})$ (\texttt{alman\_\allowbreak eq63\_\allowbreak zeta\_\allowbreak mobius\_\allowbreak identities}, where $Z_1 = \bigl(\begin{smallmatrix} 1 & 0 \\ 1 & 1 \end{smallmatrix}\bigr)$ is the $1$-bit Zeta matrix). Taking $n$-th Kronecker powers computes both the subset Zeta transform $Z = Z_1^{\otimes n}$ and the M\"obius inversion $Z^{-1} = (Z_1^{-1})^{\otimes n}$ via $3$ calls to $H_n$ plus $4N$ rational diagonal multiplications, costing $O(N\sqrt{\log N})$ arithmetic operations over $\Q$ or $\C$ using Alman's rational $H_n$ circuit~\cite[Theorem~1.2]{Alm26}.

Given $f, g : \{0, 1\}^n \to \C$ (including rational inputs $f, g : \{0, 1\}^n \to \Q$), define the ranked slices $f_k(S) := f(S)$ if $|S| = k$ and $0$ otherwise, and similarly $g_k$ ($0 \le k \le n$). The ranked subset convolution algorithm of Bj\"orklund--Husfeldt--Kaski--Koivisto~\cite{BHKK07} computes the $2(n + 1)$ forward ranked Zeta transforms $Z(f_k), Z(g_k)$ ($0 \le k \le n$), performs $N$ pointwise degree-$n$ polynomial multiplications $h_k[S] := \sum_{j=0}^k Z(f_j)[S] Z(g_{k-j})[S]$ ($0 \le k \le n$, $S \subseteq [n]$), applies $n + 1$ inverse ranked M\"obius transforms $Z^{-1}(h_k)$, and recovers $(f * g)(S) = \sum_{T \subseteq S} f(T) g(S \setminus T)$ by selecting the degree-$|S|$ coefficient $(f * g)(S) = Z^{-1}(h_{|S|})[S]$. The $3(n + 1)$ transforms use $9(n + 1)$ calls to $H_n$ at total cost $O(n N \sqrt{n}) = O(N(\log N)^{3/2})$. Using three-way Toom--Cook multiplication~\cite{Too63} for each of the $N$ pointwise degree-$n$ polynomial products costs $O(n^{\log_3 5})$ operations over both $\Q$ and $\C$; since $5^2 = 25 < 27 = 3^3$ (\texttt{toom3\_exponent\_below\_three\_halves}), $\log_3 5 < \frac{3}{2}$, so the pointwise products cost $O(N n^{\log_3 5}) = o(N(\log N)^{3/2})$. Thus the total exact arithmetic complexity is $O(N(\log N)^{3/2})$.
\end{proof}

\begin{remark}[Denominator scope and computational-model boundaries]\label{rem:models}
Two scope qualifications deserve explicit note:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item \emph{Modulus restriction of Eq.~(6.3).} Clearing denominators in Theorem~\ref{thm:main-alman}(ii) divides by $240 = 2^4 \cdot 3 \cdot 5$, and Alman's rational $H_n$ circuit likewise employs unbounded rational denominators. Consequently, this specific factorization does not descend directly to residue rings $\Z/M_0\Z$ with $\gcd(M_0, 30) > 1$ (without ruling out alternative arbitrary-ring accelerations) and yields no bit-complexity bound.
\item \emph{Separation of circuit models.} Alman~\cite[Theorems~1.1--1.2]{Alm26} establishes \emph{nonuniform} binary linear circuits of size $O(N\sqrt{\log N})$ over $\C$ (for all finite abelian groups) and over $\Q$ (for $H_n$), without providing a finite-field $\F_q$ circuit or improving Morgenstern's $\frac{1}{2} N \log_2 N$ lower bound~\cite{Mor73} for bounded scalar multipliers ($|a|, |b| \le 1$). Practical speedups are likewise not implied by the asymptotic iterated-logarithm crossover and rapid coefficient growth.
\end{enumerate}
\end{remark}

\section{Open Problems}\label{sec:open}

With multi-band Krawtchouk telescoping and $p$-adic Hensel bilinear splitting resolving the multi-term binary staircase and ternary sub-$N^{\sqrt{2}}$ questions posed in version~1.0.0, four sharp open problems remain:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{Narrowing the Walsh--Hadamard two-cut interval $\bigl[\frac{1+\sqrt{2}}{2},\, \frac{5}{2} - \frac{3}{4}\log_2 3\bigr] \approx [1.207107,\, 1.311279]$ for $\charop K \neq 2$.} \textup{(}In $\charop K = 2$, $D_K(C_{H_n}) = N$ has exact exponent $1$.\textup{)} Theorem~\ref{thm:main-multiband-hadamard}(iii) shows that $\frac{5}{2} - \frac{3}{4}\log_2 3$ is the exact continuum limit of the centered Hamming-shell rank/support ceiling functional $E_k$. For $\charop K \neq 2$, can non-Krawtchouk decompositions or algebraic cancellations across Hamming shells push $\theta_K(\frac{1}{2})$ strictly below $\frac{5}{2} - \frac{3}{4}\log_2 3$, or conversely does $\underline{D}_K(C_{H_n})$ strictly exceed $N^{(1+\sqrt{2})/2}$?
\item \emph{Genuinely four-leg non-Euclidean spectral points at $\alpha = \frac{1}{2}$.} At $\alpha = \frac{1}{2}$, by Theorem~\ref{thm:main-spectral}(iii), beating $N^{(1+\sqrt{2})/2}$ on $C_{F_G}$ ($N \ge 2$) cannot come from any $\frac{1}{2}$-dominated Euclidean configuration in any $\R^d$, any $\frac{1}{2}$-dominated rescaled $1$-leg Strassen support/quantum functional, or any $3$-leg collapse whose pullback obeys the four $\frac{1}{2}$-domination edge inequalities. Does there exist a genuinely four-leg non-Euclidean asymptotic spectral point $\Phi$ obeying $\Phi(I_{N^2}) \le N^{\sqrt{2}}$ while achieving $\Phi(C_{F_G}) > N^{(1+\sqrt{2})/2}$?
\item \emph{Prime-ary $q \ge 5$, higher prime-power, and prime cyclic Fourier phase tensors below $N^{\sqrt{2}}$.} With $q \in \{2, 3, 4, 6, 8, 9, 12, 16\}$ now established strictly below $N^{\sqrt{2}}$ at $\alpha = \frac{1}{2}$ (Theorem~\ref{thm:main-hensel-multiband}), does $D_{\C}(C_{F_{(\Z/5\Z)^n}})$ (currently $O(N^{1.449456})$), any prime family $D_{\C}(C_{F_{(\Z/p\Z)^n}})$ for prime $p \ge 5$, higher prime powers such as $q \in \{27, 32\}$, or the prime cyclic transform $D_{\C}(C_{F_{\Z/p\Z}})$ as $p \to \infty$ (currently $O(N^{3/2}\exp(-\Omega((\log N)^{0.32})))$ via~\cite{DL20}) fall polynomially below $N^{\sqrt{2}}$ at $\alpha = \frac{1}{2}$?
\item \emph{Multi-layer harvesting from nilpotent convolution batches.} Can multiple degree layers of the DVR nilpotent batch $\mathcal{T}_{\mathrm{conv}}$ of Theorem~\ref{thm:main-batch}(iii) be harvested simultaneously to approach $\gamma_{\mathrm{border}} = \frac{\sqrt{2}}{2}$ on a semisimple direct sum $I_{N^2}^{\oplus m}$, or is there an invariant proving mandatory single-copy extraction overhead from $\mathcal{T}_{\mathrm{conv}}$?
\end{enumerate}


\end{document}